\documentclass[10pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{array,amsmath,amssymb,amsthm,booktabs,enumitem,graphicx,microtype,placeins}
\usepackage[margin=1in]{geometry}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,patterns}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}

\hypersetup{
  pdftitle={The Real Exponential Field Expanded by Semialgebraic Integrals and Restricted Periods Is Decidable},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheoremstyle{breakdef}%
  {8pt plus 2pt minus 2pt}{8pt plus 2pt minus 2pt}{\normalfont}{}{\bfseries}{.}{\newline}{}
\theoremstyle{breakdef}
\newtheorem{openquestion}[theorem]{Open Question}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\DeclareMathOperator{\Vol}{Vol}
\DeclareMathOperator{\Conv}{Conv}
\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Mat}{Mat}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\Id}{Id}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\trdeg}{trdeg}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\adj}{adj}
\DeclareMathOperator{\Li}{Li}
\DeclareMathOperator{\Bfun}{B}
\DeclareMathOperator{\interior}{int}
\DeclareMathOperator{\RePart}{Re}
\DeclareMathOperator{\ImPart}{Im}
\renewcommand{\Re}{\RePart}
\renewcommand{\Im}{\ImPart}

\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\NN}{\mathbb{N}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\AAsp}{\mathbb{A}}
\newcommand{\TT}{\mathbb{T}}
\newcommand{\VV}{\mathbb{V}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\LL}{\mathcal{L}}
\newcommand{\SSfam}{\mathcal{S}}
\newcommand{\VVbun}{\mathcal{V}}
\newcommand{\DD}{\mathcal{D}}
\newcommand{\FF}{\mathcal{F}}

\title[Real Exponential Field with Integrals and Periods]{The Real Exponential Field Expanded by Semialgebraic Integrals and Restricted Periods Is Decidable}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize First version: December 13, 2026. This version: December 13, 2026.
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
We prove that the first-order theory of the ordered real field expanded simultaneously by unrestricted exponentiation and all absolutely convergent parametric Kontsevich--Zagier semialgebraic integrals is decidable and effectively model complete, and establish uniform decidability and a complete recursive axiomatization for valid restricted period structures with exponentiation. The integral language includes the absolute convergence predicate over possibly unbounded domains, unrestricted real quantification over polynomial parameters, and arbitrary nesting of integral and exponential values as parameters; every formula in the integral or finite-volume language reduces effectively to an existential formula. Combining Miller's decidability criterion with effective comparison theory for variations of mixed Hodge structures, Mumford--Tate transversality, normal-crossings boundary regularization, and exponential transfer, we also decide the theory of the real exponential field expanded by elliptic integrals, uniform Weierstrass and modular functions on vertical strips up to the cusp, principal branches and polygonal continuations of all rational nonconfluent hypergeometric functions (including resonances) and polylogarithms, and convergent rational-exponent Feynman integrals.
\end{abstract}

\section{Introduction and Main Results}\label{sec:intro}

Alfred Tarski's decision procedure for the real ordered field $(\RR; +, \cdot, <)$ \cite{Tar51} established the algorithmic solvability of first-order elementary algebra and geometry, and prompted Tarski's celebrated question of whether decidability persists upon adjoining the real exponential function $\exp$. Macintyre and Wilkie \cite{MW96} reduced the decidability of $\mathrm{Th}(\RR; +, \cdot, <, \exp)$ to the real Schanuel conjecture, and Berarducci and Gallinaro \cite{BG26} gave a direct complete recursive axiomatization from the same input, which is supplied by the proof of Schanuel's conjecture \cite{OAI-S}. Beyond exponentiation, however, classical analysis, algebraic geometry, and mathematical physics constantly ask first-order questions involving variable-parameter transcendental functions: Kontsevich--Zagier periods \cite{KZ01}, elliptic integrals, Weierstrass $\wp$- and $\zeta$-functions, modular functions such as $j(\tau)$ and $E_4(\tau)$ up to the cusp, hypergeometric functions ${}_p F_{p-1}$, polylogarithms, periods of algebraic families of varieties, and volumes of parametric semialgebraic sets.

\begin{figure}[!t]
\centering
\begin{tikzpicture}[x=1cm, y=1cm, >=Stealth, font=\small]
  \colorlet{priorFill}{blue!15}
  \colorlet{priorDraw}{blue!55!black}
  \colorlet{newFill}{green!55!black}
  \colorlet{newDark}{green!38!black}
  \colorlet{openFill}{black!8}
  \colorlet{exclFill}{red!10}
  \colorlet{exclPill}{red!5}
  \colorlet{exclBold}{red!72!black}
  \colorlet{frameGray}{black!40}

  \draw[rounded corners=3.5pt, draw=frameGray, line width=0.55pt]
    (0.0, 0.00) rectangle (16.20, 4.90);

  \fill[priorFill, draw=priorDraw, line width=0.45pt] (0.35, 4.44) rectangle (0.65, 4.68);
  \node[anchor=west, font=\scriptsize] at (0.72, 4.56) {Prior decidable};

  \fill[newFill, draw=newDark, line width=0.45pt] (3.30, 4.44) rectangle (3.60, 4.68);
  \node[anchor=west, font=\scriptsize] at (3.67, 4.56) {Proved decidable (\textbf{this paper})};

  \fill[openFill, draw=black!45, line width=0.45pt] (8.15, 4.44) rectangle (8.45, 4.68);
  \node[anchor=west, font=\scriptsize] at (8.52, 4.56) {Open (irregular / confluent)};

  \fill[exclFill] (12.30, 4.44) rectangle (12.60, 4.68);
  \fill[pattern=north east lines, pattern color=exclBold!35] (12.30, 4.44) rectangle (12.60, 4.68);
  \draw[exclBold, line width=0.45pt] (12.30, 4.44) rectangle (12.60, 4.68);
  \node[anchor=west, font=\scriptsize] at (12.67, 4.56) {Undecidable (excluded)};

  \def\xA{3.95}
  \def\xB{5.30}
  \def\xC{6.65}
  \def\xD{8.00}
  \def\xE{12.30}
  \def\xF{13.70}
  \def\xG{15.98}

  \node[anchor=east, align=right, font=\scriptsize] at (3.82, 3.84)
    {\textbf{Tarski (1948/51)} \cite{Tar51}\\[0.5pt]{\scriptsize $(\RR;+,\cdot,<)$}};
  \fill[priorFill] (\xA, 3.54) rectangle (\xB, 4.14);
  \fill[openFill]  (\xB, 3.54) rectangle (\xF, 4.14);
  \fill[exclFill]  (\xF, 3.54) rectangle (\xG, 4.14);
  \fill[pattern=north east lines, pattern color=exclBold!24] (\xF, 3.54) rectangle (\xG, 4.14);
  \draw[black!70, line width=0.5pt] (\xA, 3.54) rectangle (\xG, 4.14);
  \draw[priorDraw, line width=0.6pt] (\xB, 3.54) -- (\xB, 4.14);
  \draw[exclBold, line width=0.6pt]  (\xF, 3.54) -- (\xF, 4.14);
  \node[font=\scriptsize, text=priorDraw] at (4.625, 3.84) {Semialg.};
  \node[font=\scriptsize, text=black!70] at (9.59, 3.84) {All transcendental expansions open};
  \node[font=\scriptsize, text=exclBold, fill=exclPill, fill opacity=0.84, text opacity=1, rounded corners=1.5pt, inner sep=1.2pt]
    at (14.84, 3.84) {$\pi\ZZ$ / G\"odel};

  \node[anchor=east, align=right, font=\scriptsize] at (3.82, 2.98)
    {\textbf{$\RR_{\exp}$} \cite{BG26,MW96,OAI-S}\\[0.5pt]{\scriptsize via Schanuel}};
  \fill[priorFill] (\xA, 2.68) rectangle (\xC, 3.28);
  \fill[openFill]  (\xC, 2.68) rectangle (\xF, 3.28);
  \fill[exclFill]  (\xF, 2.68) rectangle (\xG, 3.28);
  \fill[pattern=north east lines, pattern color=exclBold!24] (\xF, 2.68) rectangle (\xG, 3.28);
  \draw[black!70, line width=0.5pt] (\xA, 2.68) rectangle (\xG, 3.28);
  \draw[priorDraw, line width=0.6pt] (\xC, 2.68) -- (\xC, 3.28);
  \draw[exclBold, line width=0.6pt]  (\xF, 2.68) -- (\xF, 3.28);
  \node[font=\scriptsize, text=priorDraw] at (5.30, 2.98) {$(\RR;+,\cdot,<,\exp)$};
  \node[font=\scriptsize, text=black!70] at (10.265, 2.98) {Trig., parametric integrals, and periods open};
  \node[font=\scriptsize, text=exclBold, fill=exclPill, fill opacity=0.84, text opacity=1, rounded corners=1.5pt, inner sep=1.2pt]
    at (14.84, 2.98) {Undecidable};

  \node[anchor=east, align=right, font=\scriptsize] at (3.82, 2.12)
    {\textbf{Macintyre (2016)} \cite{Mac16}\\[0.5pt]{\scriptsize $+\,\sin|_{[0,M]},\,\cos|_{[0,M]}$}};
  \fill[priorFill] (\xA, 1.82) rectangle (\xD, 2.42);
  \fill[openFill]  (\xD, 1.82) rectangle (\xF, 2.42);
  \fill[exclFill]  (\xF, 1.82) rectangle (\xG, 2.42);
  \fill[pattern=north east lines, pattern color=exclBold!24] (\xF, 1.82) rectangle (\xG, 2.42);
  \draw[black!70, line width=0.5pt] (\xA, 1.82) rectangle (\xG, 2.42);
  \draw[priorDraw, line width=0.6pt] (\xD, 1.82) -- (\xD, 2.42);
  \draw[exclBold, line width=0.6pt]  (\xF, 1.82) -- (\xF, 2.42);
  \node[font=\scriptsize, text=priorDraw] at (5.975, 2.12) {$\RR_{\exp},\;\sin|_{[0,M]},\;\cos|_{[0,M]}$};
  \node[font=\scriptsize, text=black!70] at (10.94, 2.12) {Parametric KZ integrals \& periods open};
  \node[font=\scriptsize, text=exclBold, fill=exclPill, fill opacity=0.84, text opacity=1, rounded corners=1.5pt, inner sep=1.2pt]
    at (14.84, 2.12) {Undecidable};

  \node[anchor=east, align=right, font=\scriptsize] at (3.82, 1.15)
    {\textbf{This paper} (Thms.~\ref{thm:restricted}--\ref{thm:special})\\[0.5pt]{\scriptsize $\RR_{\mathrm{KZ},\exp},\;\RR_{\mathrm{per},\exp}$}};
  \fill[priorFill] (\xA, 0.76) rectangle (\xD, 1.54);
  \fill[newFill]   (\xD, 0.76) rectangle (\xE, 1.54);
  \fill[openFill]  (\xE, 0.76) rectangle (\xF, 1.54);
  \fill[exclFill]  (\xF, 0.76) rectangle (\xG, 1.54);
  \fill[pattern=north east lines, pattern color=exclBold!28] (\xF, 0.76) rectangle (\xG, 1.54);
  \draw[black!85, line width=0.65pt] (\xA, 0.76) rectangle (\xG, 1.54);
  \draw[newDark, line width=0.9pt] (\xD, 0.76) -- (\xD, 1.54);
  \draw[newDark, line width=0.9pt] (\xE, 0.76) -- (\xE, 1.54);
  \draw[exclBold, line width=0.75pt] (\xF, 0.76) -- (\xF, 1.54);
  \node[font=\scriptsize, text=priorDraw] at (5.975, 1.15) {prior results (recovered)};
  \node[font=\tiny\bfseries, text=white, align=center] at (10.15, 1.15)
    {KZ integrals, volumes, modular,\\[0.5pt]hypergeom., polylogs, periods};
  \node[font=\scriptsize, text=black!85, align=center] at (13.00, 1.15) {${}_1 F_1,\,\Gamma$,\\[0.5pt]$\zeta(s)$};
  \node[font=\tiny\bfseries, text=exclBold, fill=exclPill, fill opacity=0.86, text opacity=1, rounded corners=1.5pt, inner sep=1.0pt, scale=0.84, align=center]
    at (14.84, 1.15) {$\sin$ on $\RR$,\\[0.5pt]arbitrary real const.};

  \node[font=\tiny, text=black!75] at (4.625, 0.36) {Algebraic};
  \node[font=\tiny, text=black!75] at (5.975, 0.36) {Global $\exp$};
  \node[font=\tiny, text=black!75] at (7.325, 0.36) {Restr.\ trig};
  \node[font=\tiny\bfseries, text=newDark] at (10.15, 0.36) {KZ integrals \& periods};
  \node[font=\tiny, text=black!75] at (13.00, 0.36) {Irreg.\ / confl.};
  \node[font=\tiny, text=exclBold] at (14.84, 0.36) {Undecidable};
\end{tikzpicture}
\caption{Chronological progression of first-order decidability over the real ordered field, from Tarski \cite{Tar51} through $\RR_{\exp}$ \cite{BG26,MW96,OAI-S} and restricted trigonometry \cite{Mac16} to Theorems~\ref{thm:restricted}--\ref{thm:special} (green), contrasting the open irregular/confluent frontier (grey) and undecidable global-periodic or arbitrary-real-constant regimes (hatched red).}
\label{fig:overview}
\end{figure}

On the geometric side, the theory of o-minimal structures has shown that all of these functions are topologically tame. Denef and van den Dries \cite{DvD88} proved quantifier elimination for the restricted subanalytic structure $\RR_{\mathrm{an}}$; van den Dries, Macintyre, and Marker \cite{DMM94} proved model completeness and o-minimality for $\RR_{\mathrm{an}, \exp}$; van den Dries and Speissegger \cite{vDS00} established a general exponential-transfer theorem for polynomially bounded o-minimal expansions; Cluckers and Miller \cite{CM11} proved that parametric Lebesgue integrals of globally subanalytic functions are definable in $\RR_{\mathrm{an}, \exp}$; and Bakker, Klingler, and Tsimerman \cite{BKT20} proved definability of period maps of variations of Hodge structures in $\RR_{\mathrm{an}, \exp}$. Yet tameness alone gives no decision algorithm: Daniel J.~Miller \cite{Mil10} proved that for any computably indexed family $\SSfam$ of real-analytic functions on compact rational boxes, the first-order theory $\mathrm{Th}(\RR_{\SSfam})$ is decidable if and only if two effective procedures exist---an approximation oracle certifying rational interval enclosures of partial derivatives, and a precision oracle deciding whether a specified coordinate vanishes identically on a nonsingular implicit real-analytic graph defined over $\SSfam$. Supplying the precision oracle for families of period functions has remained open because it requires simultaneously resolving polynomial relations among variable-parameter periods, their derivatives, and transcendental parameter points.

\begin{table}[!t]
\centering
\caption{Comparison of prior decidability and definability results over $\RR$ with the theorems proved in this paper.}
\label{tab:comparison}
\renewcommand{\arraystretch}{1.20}
\small
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{0.23\textwidth} >{\raggedright\arraybackslash}p{0.35\textwidth} >{\raggedright\arraybackslash}p{0.37\textwidth} @{}}
\toprule
\textbf{Expansion / Problem} & \textbf{Best result before this paper} & \textbf{New result (this paper)} \\
\midrule
Real exponential field $\RR_{\exp}$ &
Tarski \cite{Tar51} decided $(\RR;+,\cdot,<)$; Macintyre--Wilkie \cite{MW96} and Berarducci--Gallinaro \cite{BG26} reduced $\mathrm{Th}(\RR_{\exp})$ to Schanuel \cite{OAI-S}; Macintyre \cite{Mac16} added $\sin|_{[0,M]}, \cos|_{[0,M]}$ (from complex Schanuel). &
\textbf{Independent recovery and extension} (Theorems~\ref{thm:restricted}--\ref{thm:exp}): decides $\mathrm{Th}(\RR_{\SSfam,\exp})$ (with $\log|_{[1/4,4]} \in \SSfam$) and gives a complete recursive axiomatization over a definitional expansion; recovers $\mathrm{Th}(\RR_{\exp})$ directly from \cite{ZP,LL26} and decides mixed exponential-period equations. \\
\addlinespace[4pt]
Parametric Kontsevich--Zagier integrals \& volumes &
Cluckers--Miller \cite{CM11} proved definability of subanalytic integrals in $\RR_{\mathrm{an},\exp}$ without decidability; Kontsevich--Zagier Problem~1 \cite{KZ01} asked for constant-period equality. &
\textbf{Full decidability \& effective model completeness} (Theorems~\ref{thm:kz}--\ref{thm:mc}): decides $\mathrm{Th}(\RR;+,\cdot,<,\exp,\{I_\Phi\}_\Phi)$ with unbounded domains, convergence predicate, and arbitrary nesting of values as parameters; effective reduction to existential formulas in the integral, exponential-integral, and finite-volume languages. \\
\addlinespace[4pt]
Restricted period maps \& precision oracle &
Bakker--Klingler--Tsimerman \cite{BKT20} proved o-minimal definability in $\RR_{\mathrm{an},\exp}$; Miller \cite{Mil10} reduced decidability to approximation and precision oracles (open for periods). &
\textbf{Uniform precision \& $C^\infty$ approximation oracles} (Theorems~\ref{thm:restricted} and~\ref{thm:approx}, Prop.~\ref{prop:euler-sylvester}): decides $\mathrm{Th}(\RR_{\SSfam})$ uniformly for all valid regular and boundary-regularized path-geometric period charts via Transversality (Lemma~\ref{lem:transversality}) and Euler--Sylvester Neumann recursion. \\
\addlinespace[4pt]
Elliptic \& classical modular functions &
Jones--Kirby--Servi \cite{JKS16} and Jones--Schmidt \cite{JS21} gave local interdefinability and Pfaffian definitions without decidability; Scanlon \cite{Sca25} treated $\CC(t)$-definable structures. &
\textbf{Uniform decidability up to the cusp} (Theorem~\ref{thm:special}(2)--(3)): decides $\mathrm{Th}(\RR_{\exp})$ expanded by $K, E, \Pi, F$, multivariable $\wp_{\Lambda_\tau}, \wp'_{\Lambda_\tau}, \zeta_{\Lambda_\tau}$, and $g_2, g_3, \lambda, j, E_2, E_4, E_6, \Delta, q$ uniformly on unbounded strips $D_{B,\epsilon}$ ($\Im\tau \to +\infty$). \\
\addlinespace[4pt]
Hypergeometric ${}_p F_{p-1}$, polylogs \& Feynman integrals &
O-minimal definability in $\RR_{\mathrm{an},\exp}$ \cite{DvD88,DMM94,CM11}; no decision procedure for general rational ${}_p F_{p-1}$, multiple polylogarithms, or parametric Feynman integrals. &
\textbf{Global slit plane \& polygonal continuations} (Theorem~\ref{thm:special}(4)--(5)): decides $\mathrm{Th}(\RR_{\exp})$ expanded by principal branches and regular polygonal continuations of all rational nonconfluent ${}_p F_{p-1}$ (incl.\ resonances) and polylogarithms $\Li_{s_1,\dots,s_r}$, and convergent rational-exponent parametric Feynman integrals. \\
\bottomrule
\end{tabular}
\end{table}

In this paper we resolve this problem in full generality. Using the effective comparison and path-geometric variation framework of \cite{ZP}, the generic Mumford--Tate discrepancy surjectivity of Long and Le~Blanc \cite{LL26}, Miller's characterization \cite{Mil10}, and the exponential-transfer theorem of van den Dries and Speissegger \cite{vDS00}, we prove the full first-order decidability and effective model completeness of the real exponential field expanded simultaneously by all parametric absolutely convergent Kontsevich--Zagier semialgebraic integrals---including unbounded integration domains, the absolute convergence predicate, unrestricted real-variable quantification over defining coefficients, and arbitrary nesting of prior integral values as parameters inside further templates and exponentials---as well as uniform decidability for any finite collection of valid restricted regular or boundary-regularized Gauss--Manin period charts. Figure~\ref{fig:overview} and Table~\ref{tab:comparison} summarize the advance over prior work.

\subsection{Formal definitions and notation}\label{sec:defs}

Throughout the paper, write $k := \overline{\QQ} \subset \CC$, $k_0 := k \cap \RR$, and $\theta := 2\pi i$. All algebraic varieties, morphisms, differentials, and number fields below are given effectively with fixed complex embeddings.

\begin{definition}[Parametric semialgebraic integral templates and graph relations]\label{def:template}
A \emph{parametric semialgebraic integral template} $\Phi = (m, n; \DD, \FF)$ consists of integers $m \ge 0$, $n \ge 1$, a quantifier-free $k_0$-semialgebraic set $\DD \subset \RR^m \times \RR^n$ defining the integration domain $D_\Phi(\mathbf{a}) := \{\mathbf{x} \in \RR^n : (\mathbf{a}, \mathbf{x}) \in \DD\}$ (with no compactness restriction on $D_\Phi(\mathbf{a})$), and a quantifier-free $k_0$-semialgebraic set $\FF \subset \RR^m \times \RR^n \times \RR$ specifying a candidate integrand graph. Every defining polynomial in $\DD$ and $\FF$ has coefficients in the real algebraic field $k_0$; arbitrary real numbers enter exclusively as quantified variable parameters $\mathbf{a} \in \RR^m$ rather than fixed non-algebraic constants. No prior assumption of single-valuedness or convergence is imposed on the input template $\Phi$. The associated $(m+1)$-ary \emph{integral graph relation} $I_\Phi(\mathbf{a}, y)$ on $\RR^m \times \RR$ holds if and only if:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item for every $\mathbf{x} \in D_\Phi(\mathbf{a})$ there exists a unique $t = f_\Phi(\mathbf{a}, \mathbf{x}) \in \RR$ with $(\mathbf{a}, \mathbf{x}, t) \in \FF$;
\item the Lebesgue integral converges absolutely: $\int_{D_\Phi(\mathbf{a})} |f_\Phi(\mathbf{a}, \mathbf{x})|\,d\mathbf{x} < \infty$; and
\item $y = \int_{D_\Phi(\mathbf{a})} f_\Phi(\mathbf{a}, \mathbf{x})\,d\mathbf{x}$.
\end{enumerate}
\end{definition}

In particular, the \emph{absolute convergence predicate} $\Conv_\Phi(\mathbf{a}) \iff \exists y\, I_\Phi(\mathbf{a}, y)$ is definable from $I_\Phi$, and taking $\FF = \RR^m \times \RR^n \times \{1\}$ yields the \emph{parametric semialgebraic volume relation} $\Vol_\Phi(\mathbf{a}, y) \iff \Vol_n(D_\Phi(\mathbf{a})) = y < \infty$. Let $\LL_{\mathrm{KZ}}$ denote the effective countable language $\{+, \cdot, <, 0, 1\} \cup \{I_\Phi\}_{\Phi}$ over all templates $\Phi$, let $\LL_{\mathrm{Vol}}$ denote its sublanguage $\{+, \cdot, <, 0, 1\} \cup \{\Vol_\Phi\}_{\Phi}$ using only finite-volume relations in all dimensions, and let $\LL_{\mathrm{KZ}, \exp} := \LL_{\mathrm{KZ}} \cup \{\exp\}$. Define
\[
\RR_{\mathrm{KZ}} \;:=\; \bigl(\RR;\, +, \cdot, <, 0, 1, \{I_\Phi\}_\Phi\bigr),
\qquad
\RR_{\mathrm{KZ}, \exp} \;:=\; \bigl(\RR;\, +, \cdot, <, 0, 1, \exp, \{I_\Phi\}_\Phi\bigr).
\]

To state our uniform decidability theorem for restricted period maps, we recall briefly that a \emph{path-geometric variation of mixed Hodge structures} in the sense of \cite{ZP} is an algebraic variation built from fiber cohomology of smooth affine families over $k$ (see Remark~\ref{rem:inputs} for the exact definitions). A \emph{marking} fixes an integral Betti basis at a basepoint; passing to a \emph{level-$4$} finite \'etale cover trivializes the monodromy modulo~$4$ and forces unipotent local monodromy around boundary divisors, so that after stripping the logarithmic monodromy factor the regularized comparison matrix $C_{\mathrm{reg}}(z)$ extends holomorphically across the boundary (Section~\ref{sec:snc-charts}); and \emph{realification} pairs each complex family with its conjugate so that real and imaginary parts of comparison entries are handled algebraically over $k_0$ (Section~\ref{sec:local-charts}).

\begin{definition}[Valid restricted period charts and the computably indexed family $\SSfam_{\mathrm{per}}$]\label{def:charts}
A \emph{valid restricted period chart} consists of:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item a finite presentation record in the sense of \cite[Definitions~6.4--6.7 and \S\S6.3, 7.3]{ZP} for a path-geometric variation of mixed Hodge structures over a smooth irreducible quasi-projective variety $S/k$ (built from top cohomology $H^r(A/S, \QQ)(i)$ of smooth affine families with relative good compactification, Tate lines, direct sums, tensor products, duals, subquotients, smooth pullbacks, and iterated tangential limits as in \cite[Theorem~10.4]{ZP}), paired with its complex-conjugate partner family, together with a marked basepoint and semialgebraic marking path, canonical-extension frame and logarithmic connection matrices $A_j, A_l$, commuting nilpotent monodromy logarithms $N_j$ and recorded $\log z_j$-branches, and a unipotent-monodromy simple normal crossings (SNC) algebraic \'etale chart $\varphi \colon U \to \AAsp^d$ with coordinates $(z_1, \dots, z_d)$ over $k$ on a smooth projective compactification $\overline{\widetilde{S}}$ of a level-$4$ finite \'etale cover $\widetilde{S} \to S$ with SNC boundary $\partial \widetilde{S} = \overline{\widetilde{S}} \setminus \widetilde{S}$ (treating $d = 0$ as a constant function on $[-1, 1]$ via a dummy variable);
\item writing $z_j = u_j + i v_j$, outer rational radii $\mathbf{R} \in \QQ_{>0}^d$, a certified semialgebraic inverse-branch graph $\Gamma^{\mathrm{inv}}$ for $\varphi^{-1}$ over $\overline{\Delta}(\mathbf{0}, \mathbf{R})$, and a compact rational box $B = \prod_{j=1}^d [a_j - r_j, a_j + r_j] \times [b_j - s_j, b_j + s_j] \subset \RR^{2d}$ ($a_j, b_j \in \QQ$, $r_j, s_j \in \QQ_{>0}$, or a fixed rational coordinate slice thereof) lying strictly inside $\overline{\Delta}(\mathbf{0}, \mathbf{R}) \subset \CC^d$ on which the analytic inverse \'etale chart $\varphi^{-1}$ and the holomorphic regularized comparison matrix $C_{\mathrm{reg}}(z)$ of \cite[(6.1)]{ZP} extend holomorphically and invertibly (covering both interior regular boxes and boundary-touching boxes meeting strata $z_{j_1} = \dots = z_{j_\ell} = 0$), with the sole elementary exception that the two Kummer charts $\log|_{[1/4, 4]}$ and $\arctan|_{[-1, 1]}$ in $\SSfam_{\mathrm{per}}$ are treated directly on their real intervals as in Section~\ref{sec:snc-charts} (since $\arctan$ has poles at $\pm i$ and does not require a centered complex disk of radius exceeding $1$);
\item the specification of a realified entry $f \colon B \to \RR$ (real or imaginary part of a matrix entry of $C_{\mathrm{reg}}$ or $C_{\mathrm{reg}}^{-1}$ on the real coordinates $(u, v)$, translated by the box center to the centered box $\prod_{j=1}^d [-r_j, r_j] \times [-s_j, s_j]$ and extended by $0$ outside it).
\end{enumerate}
\end{definition}

To distinguish computably indexed chart lists from valid records given as input (cf.\ Section~\ref{sec:precision-problem}), let $\SSfam_{\mathrm{per}}$ denote the computably indexed family consisting of: (i) the marked Kummer logarithm $\log$ on $[1/4, 4]$ (whose inverse defines restricted $\exp$ on $[-1, 1]$) and the marked Kummer argument $\arctan$ on $[-1, 1]$, together with (ii) all finite lists of valid restricted period charts for untwisted affine cohomology families $H^r(R_\lambda / S_\lambda, \QQ)$ effectively generated from all parametric semialgebraic integral templates $\Phi$ by the stratification and compactification algorithm of Section~\ref{sec:global-kz} (over the recursive index set $\{(\Phi, \kappa) : 1 \le \kappa \le N_\Phi\}$ where $N_\Phi$ is the computed number of charts for $\Phi$). Define
\[
\RR_{\mathrm{per}} \;:=\; \bigl(\RR;\, +, \cdot, <, 0, 1, \{f\}_{f \in \SSfam_{\mathrm{per}}}\bigr),
\qquad
\RR_{\mathrm{per}, \exp} \;:=\; \bigl(\RR;\, +, \cdot, <, 0, 1, \exp, \{f\}_{f \in \SSfam_{\mathrm{per}}}\bigr).
\]
More generally, for any finite collection $\SSfam$ of valid restricted period charts given as input (including arbitrary valid records of \cite[\S\S6.3, 7.3]{ZP} and marked boxes as in Section~\ref{sec:boundary}, together with the Kummer charts above), write $\RR_{\SSfam}$ and $\RR_{\SSfam, \exp}$ for the corresponding expansions.

\subsection{Main theorems}\label{sec:theorems}

\begin{theorem}[Decidability of restricted period structures]\label{thm:restricted}
The first-order theory $\mathrm{Th}(\RR_{\mathrm{per}})$ is decidable. More generally, there is a uniform algorithm that, given any finite collection $\SSfam$ of valid restricted period charts (in the sense of Definition~\ref{def:charts}) and any first-order sentence $\varphi$ in the corresponding language, decides whether $\RR_{\SSfam} \models \varphi$. Every such $\RR_{\SSfam}$ (and $\RR_{\mathrm{per}}$) is an o-minimal, polynomially bounded expansion of the real ordered field with field of definable exponents $\QQ$ and $C^\infty$-uniformization. For every finite $\SSfam$, letting $\Delta(\SSfam)$ denote the closure of $\SSfam$ under all partial derivatives on the boxes (taking the derivatives of their analytic extensions at faces, extended by $0$ outside), the derivative expansion $\RR_{\Delta(\SSfam)}$ is model complete, and the definitional expansion of $\mathrm{Th}(\RR_{\mathrm{per}})$ by all parameter-free definable relations and total functions admits effective quantifier elimination. In particular, given any formula $\psi(x)$ in one free variable, one can decide whether it defines a singleton real number, compare any two such definable constants, and approximate them to any prescribed rational accuracy.
\end{theorem}

The proofs of Theorems~\ref{thm:restricted}--\ref{thm:special} build directly on the path-geometric comparison results of \cite{ZP}, the generic Mumford--Tate discrepancy surjectivity of \cite{LL26}, Miller's characterization \cite{Mil10}, and the exponential-transfer theorem of \cite{vDS00} (summarized in Remark~\ref{rem:inputs}).

\begin{theorem}[Decidability and complete axiomatization of the real exponential-period field]\label{thm:exp}
The first-order theory $\mathrm{Th}(\RR_{\mathrm{per}, \exp})$ is decidable, o-minimal, and exponentially bounded; the same holds uniformly for $\mathrm{Th}(\RR_{\SSfam, \exp})$ for every finite collection $\SSfam$ of valid restricted period charts containing the Kummer logarithm on $[1/4, 4]$. Explicitly, letting $T^{\mathrm{Sk}}$ denote the effective Morleyized and Skolemized definitional expansion of $T = \mathrm{Th}(\RR_{\SSfam})$ (or $\mathrm{Th}(\RR_{\mathrm{per}})$) by all parameter-free definable relations and total functions, the expanded theory with global $\exp$ and $\log$ admits effective quantifier elimination and is completely and recursively axiomatized over $T^{\mathrm{Sk}}$ by the axioms asserting that $\exp \colon (R, +, 0) \to (R_{>0}, \cdot, 1)$ is an order-preserving group isomorphism with inverse $\log$ (extended by $0$ on $R_{\le 0}$), agreeing with the restricted exponential on $[-1, 1]$ obtained by inverting $\log|_{[1/4, 4]}$, and satisfying the growth scheme
\[
x \ge n^2 \;\Longrightarrow\; \exp(x) \ge x^n \qquad (n = 1, 2, \dots).
\]
\end{theorem}

\begin{theorem}[Decidability of quantified parametric semialgebraic integrals and volumes]\label{thm:kz}
For every parametric semialgebraic integral template $\Phi$, the convergence locus $\Conv_\Phi(\mathbf{a})$ is $k_0$-semialgebraic and effectively computable, and the full integral graph relation $I_\Phi(\mathbf{a}, y)$ is effectively first-order definable without parameters in $\RR_{\mathrm{per}, \exp}$. Consequently, the full first-order theory
\[
\mathrm{Th}\bigl(\RR;\, +, \cdot, <, 0, 1, \exp, \{I_\Phi\}_{\Phi}\bigr)
\]
is decidable. In particular, every first-order sentence over $\RR$ with arbitrary quantifier alternation over polynomial coefficients, nested parametric Kontsevich--Zagier integrals (using earlier integral values as real parameters in further semialgebraic templates and exponentials) over possibly unbounded semialgebraic regions, semialgebraic volume comparisons and extremal volume problems, and unrestricted exponentials and logarithms is decidable.
\end{theorem}

Because $\log(t) = \int_1^t \frac{du}{u}$ ($t \ge 1$) and $-\int_t^1 \frac{du}{u}$ ($0 < t < 1$) is itself definable from parametric semialgebraic integral templates, global $\exp$ is already parameter-free definable in $\RR_{\mathrm{KZ}}$ (and in the finite-volume language $\LL_{\mathrm{Vol}}$), so $\RR_{\mathrm{KZ}}$, $\RR_{\mathrm{KZ}, \exp}$, and $(\RR; +, \cdot, <, 0, 1, \{\Vol_\Phi\}_\Phi)$ are effectively interdefinable and all decidable.

\begin{theorem}[Effective model completeness in the integral and finite-volume languages]\label{thm:mc}
In the ordered real field expanded by the relations $I_\Phi$ for all parametric semialgebraic integral templates (in $\LL_{\mathrm{KZ}}$), every first-order formula can be effectively replaced by an existential formula with the same free variables. The same holds with global $\exp$ named ($\LL_{\mathrm{KZ}, \exp}$), and in the finite-volume language $\LL_{\mathrm{Vol}}$ using only the finite-volume relations $\Vol_\Phi$ for semialgebraic families in all dimensions.
\end{theorem}

\begin{theorem}[Decidability with uniform elliptic, modular, nonconfluent hypergeometric, polylogarithmic, and elementary functions]\label{thm:special}
The first-order theory of $(\RR; +, \cdot, <, 0, 1, \exp)$ expanded simultaneously by all of the following functions (split into real and imaginary parts, with partial functions represented by their graphs outside their poles or extended by $0$) is decidable:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item \emph{Restricted elementary functions:} global $\log$ on $(0, \infty)$, global $\arctan$ on $\RR$, $\arcsin$ and $\arccos$ on $[-1, 1]$, and $\sin|_{[-M, M]}, \cos|_{[-M, M]}$ for every rational $M > 0$;
\item \emph{Elliptic integrals and uniform Weierstrass functions (including the cusp):} complete elliptic integrals $K(\mu)$ on $(-1, 1)$, $E(\mu)$ on $[-1, 1]$, and $\Pi(n, \mu)$ on $(-\infty, 1) \times (-1, 1)$; incomplete elliptic integrals $F(\phi, \mu)$ and $E(\phi, \mu)$ on $[-\pi/2, \pi/2] \times (-1, 1)$; and for every $B, \epsilon \in \QQ_{>0}$ the multivariable Weierstrass functions $\wp_{\Lambda_\tau}(z)$, $\wp'_{\Lambda_\tau}(z)$, and $\zeta_{\Lambda_\tau}(z)$ for $\Lambda_\tau = \ZZ + \tau\ZZ$ uniformly across the unbounded strip
\[
D_{B, \epsilon} \;:=\; \bigl\{\tau \in \HH : |\Re\tau| \le B,\; \Im\tau \ge \epsilon\bigr\}
\]
and $z = u + v\tau$ with $|u|, |v| \le B$ and $z \notin \Lambda_\tau$ (in particular covering any compact rational box with $\tau \in \HH$ and bounded $z$, as well as the entire standard fundamental domain of $\SL_2(\ZZ)$ up to the cusp $\Im\tau \to +\infty$);
\item \emph{Uniform classical modular and quasi-modular forms and functions on unbounded strips up to the cusp:} for every $B, \epsilon \in \QQ_{>0}$, the functions $g_2(\Lambda_\tau)$, $g_3(\Lambda_\tau)$, $\lambda(\tau)$, $j(\tau)$, $E_2(\tau)$, $E_4(\tau)$, $E_6(\tau)$, $\Delta(\tau)$, and the nome $q(\tau) = e^{2\pi i \tau}$ uniformly on the unbounded strip $D_{B, \epsilon}$;
\item \emph{All rational nonconfluent hypergeometric functions (including resonances):} for every $p \ge 1$ and every tuple of rational parameters $a_1, \dots, a_p \in \QQ$ and $b_1, \dots, b_{p-1} \in \QQ \setminus \ZZ_{\le 0}$ (allowing arbitrary integer resonances among parameters), the principal branch of ${}_p F_{p-1}(a_1, \dots, a_p; b_1, \dots, b_{p-1}; z)$ on the entire slit plane $\CC \setminus [1, \infty)$, as well as each analytic continuation (named by a separate symbol) along a prescribed polygonal path with vertices in $k$ in $\CC \setminus \{0, 1\}$ onto any compact rational target box $K \subset \CC \setminus \{0, 1\}$ in the ordinary locus;
\item \emph{Polylogarithms, Feynman integrals, and valid path-geometric periods:} all classical polylogarithms $\Li_s(z)$ ($s \ge 1$) on $\CC \setminus [1, \infty)$ and their polygonal continuations with vertices in $k$ in $\CC \setminus \{0, 1\}$ onto compact rational boxes $K \subset \CC \setminus \{0, 1\}$, all multiple polylogarithms $\Li_{s_1, \dots, s_r}(z_1, \dots, z_r)$ ($s_j \ge 1$) on the unit polydisk $|z_j| < 1$ and along regular polygonal continuations with vertices in $k$ avoiding colliding or degenerate punctures throughout the path and target box, all convergent parametric semialgebraic Feynman integrals with specified rational exponents and single-valued semialgebraic branches, and uniformly any finite collection $\SSfam$ of valid restricted period charts (Definition~\ref{def:charts}) supplied with valid \cite[\S\S6.3, 7.3]{ZP} records (jointly with all parametric integral templates).
\end{enumerate}
\end{theorem}

\subsection{Overview of the proof}\label{sec:overview}

The proof proceeds in six self-contained stages:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item \emph{The precision oracle (Sections~\ref{sec:precision}--\ref{sec:witness}):} Using Miller's characterization \cite[Theorem~16.1]{Mil10}, decidability of $\mathrm{Th}(\RR_{\SSfam})$ reduces uniformly to an effective $C^\infty$ approximation oracle and a precision oracle deciding whether $x_i \equiv 0$ on a nonsingular real-analytic implicit graph $M$. At a $k$-generic point $p = (a, c(a))$ of a lifted realified patch, a Transversality Lemma (Section~\ref{sec:transversality})---combining \cite[Lemmas~6.1, 6.3, Theorem~7.6(i)--(ii), Theorem~10.4]{ZP} with Long and Le~Blanc \cite[Lemma~2.1 and Proposition~3.1]{LL26} and the Brosnan--Pearlstein--Schnell Hodge locus theorem \cite[Theorem~1 and Corollary~2]{BPS12}---produces a smooth real algebraic $H$-torsor $E \to S$ over the $k$-Zariski locus $S$ of $a$ with $T_p W + T_p \Gamma = T_p E$. This yields an effective finite algebraic certificate for $x_i|_M \equiv 0$ (Sections~\ref{sec:patch-cert}--\ref{sec:witness}) via a derivation-stable ideal tested at a single real algebraic base sample, without ever needing to recognize which enumerated candidate is the true base locus, Zariski locus, or Mumford--Tate group.
\item \emph{Self-contained algebraic-sample equality (Section~\ref{sec:sample-eq}):} Joint polynomial equality over $k$ at real algebraic samples---including iterated tangential limits at boundary strata---follows directly from \cite[Lemma~7.1, Lemma~10.3, Theorem~7.6(ii), and Theorem~10.4]{ZP} in the effective regime $\mathcal{R}$ (Remark~\ref{rem:inputs}(3)) over a point, without needing an algorithmic nearby-cycle presentation.
\item \emph{Unipotent SNC boundary regularization and certified $C^\infty$ approximation (Section~\ref{sec:boundary}):} On unipotent SNC charts, the holomorphic regularized comparison matrix $C_{\mathrm{reg}}$ satisfies a logarithmic Euler--Sylvester PDE whose nilpotent Sylvester operator admits an explicit finite Neumann-series inverse for every positive normal order, reducing all normal derivatives of $C_{\mathrm{reg}}$ and $C_{\mathrm{reg}}^{-1}$ along boundary strata rationally to tangential limit comparisons, their inverses, and Kummer logarithms, matching Section~\ref{sec:precision} on every stratum. Cauchy's integral formula on an interior boundary torus then yields finite rational box subdivisions with width-$\le \varepsilon$ enclosures, supplying the $C^\infty$ approximation oracle \cite[Definition~11.1]{Mil10}.
\item \emph{Transfer to global exponentiation (Section~\ref{sec:exp-transfer}):} An effective Morleyized and Skolemized definitional expansion $T^{\mathrm{Sk}}$ of $T = \mathrm{Th}(\RR_{\SSfam})$ has quantifier elimination and universal axioms. Applying van den Dries and Speissegger \cite[Theorem~B]{vDS00} (cf.\ \cite[\S1.3]{Kap23}) over $T^{\mathrm{Sk}}$ with the restricted exponential on $[-1, 1]$ obtained by inverting $\log|_{[1/4, 4]}$ yields a complete recursive axiomatization and decidability of $\mathrm{Th}(\RR_{\SSfam, \exp})$.
\item \emph{Global parametric integral stratification, effective record construction, and model completeness (Sections~\ref{sec:global-kz}--\ref{sec:mc} and Appendix~\ref{app:pg-record}):} Given a parametric integral template $\Phi$, hypograph reduction, constructive embedded SNC resolution over smooth affine $k_0$-strata, an exact semialgebraic orthant convergence criterion, sum-of-squares polar removal, and smooth affine circle-collapse suspensions reduce the integral to periods of smooth affine families (Lemma~\ref{lem:snc-strat}, Proposition~\ref{prop:suspension}), for which we effectively construct \cite[\S\S6.3, 7.3]{ZP} records, level-$4$ covers, Deligne canonical extensions, and unipotent charts (Proposition~\ref{prop:pg-record}, proved in Appendix~\ref{app:pg-record}). Orientation-refined Hardt triviality and rotated right-half-plane sector logarithms then translate $I_\Phi(\mathbf{a}, y)$ into an explicit parameter-free formula in the language of $\RR_{\mathrm{per}, \exp}$ (Theorem~\ref{thm:translation}). Conversely, applying Cauchy's formula to $C_{\mathrm{reg}}^{-1}$ with compact Nash cycle deformations and Fubini gives existential $\LL_{\mathrm{KZ}}$-definitions for all restricted functions in $\Delta(\SSfam)$ for any finite subcollection $\SSfam \subset \SSfam_{\mathrm{per}}$, yielding effective model completeness in $\LL_{\mathrm{KZ}}$, $\LL_{\mathrm{KZ}, \exp}$, and $\LL_{\mathrm{Vol}}$ via \cite[Theorem~16.2]{Mil10} and Theorem~\ref{thm:kz} (Section~\ref{sec:mc}).
\item \emph{Applications to special functions (Section~\ref{sec:special}):} Uniform o-minimal basis-change finiteness, bounded Abel-map defects, and shifted Euler-operator contour isotopies yield Theorem~\ref{thm:special}.
\end{enumerate}

\noindent\textbf{Consequences and scope.}
Three specializations illustrate the scope of the main theorems: (i) the parameter-free case ($m = 0$) of Theorem~\ref{thm:kz} decides equality and all algebraic relations among numerical Kontsevich--Zagier periods (Kontsevich--Zagier Problem~1 \cite{KZ01}); (ii) applying Lemma~\ref{lem:transversality} to the Kummer and Tate system on the smooth locus of the $k$-Zariski closure of $a = (e^{x_1}, \dots, e^{x_n})$ in $\mathbb{G}_m^n$ yields $\trdeg_k k(a, x, 2\pi i) \ge n + 1$ for rationally independent $x_1, \dots, x_n$ modulo $2\pi i \QQ$ (for example, at $a = e$, $W$ lies in $\{\log = 1\}$ and $\dim W \ge \dim E - \dim \Gamma = \dim H = 2$ forces algebraic independence of $e$ and $\pi$), so Theorem~\ref{thm:exp} independently recovers the decidability of $\mathrm{Th}(\RR_{\exp})$ from \cite{ZP} without invoking \cite{OAI-S} or \cite{MW96} (consistent with \cite{OAI-S}); and (iii) concrete mixed exponential-period sentences such as $e = P$ or $e^\pi = P$ for any Kontsevich--Zagier period $P$ are decidable within Theorem~\ref{thm:kz}.

All parametric templates $\Phi$ have defining coefficients in $k_0 = \overline{\QQ} \cap \RR$, with arbitrary real numbers entering solely as variable parameters (allowing arbitrary fixed non-algebraic real constants would let constant integrals encode noncomputable reals). Unrestricted periodic $\sin$ on $\RR$ defines $\pi\ZZ$ and is undecidable by G\"odel's incompleteness theorem; general confluent hypergeometric equations (${}_1 F_1$, Bessel ${}_0 F_1$), Euler's $\Gamma(x)$ on $(0, \infty)$, and Riemann's $\zeta(s)$ on $(1, \infty)$ are excluded; arbitrary unmarked Picard--Fuchs solutions allow arbitrary complex scalar multiples and are not claimed; model completeness is proved for $\RR_{\Delta(\SSfam)}$ (for finite $\SSfam$) and effective model completeness for the parametric integral and finite-volume structures in $\LL_{\mathrm{KZ}}, \LL_{\mathrm{KZ}, \exp}, \LL_{\mathrm{Vol}}$ (Theorem~\ref{thm:mc}), while model completeness of an arbitrary proper reduct is not claimed; and our decision algorithms establish Turing decidability rather than elementary or primitive-recursive complexity bounds. In prior literature, Macintyre and Wilkie \cite{MW96} and Berarducci and Gallinaro \cite{BG26} treat $\RR_{\exp}$ alone; Macintyre \cite[Theorem~3.1(4)]{Mac16} treats $\RR_{\exp, \sin|_{[0, M]}, \cos|_{[0, M]}}$ from complex Schanuel; Cluckers and Miller \cite{CM11} prove definability of parametric subanalytic integrals in $\RR_{\mathrm{an}, \exp}$ without decidability; Jones, Kirby, and Servi \cite{JKS16} study local interdefinability of Weierstrass elliptic functions and Jones and Schmidt \cite{JS21} establish Pfaffian definitions for them, without decidability; and Scanlon \cite{Sca25} decides certain structures definable in $\CC(t)$ rather than real-analytic modular or period functions.

\section{From Comparison Maps to Decidability}\label{sec:precision}

\subsection{The precision problem}\label{sec:precision-problem}

Recall $k = \overline{\QQ} \subset \CC$, $k_0 = k \cap \RR$, and $\theta = 2\pi i$, with all algebraic data carrying fixed embeddings into $\CC$. For a finite list $\SSfam$ of real-analytic functions on neighborhoods of compact rational boxes, consider the real ordered field expanded by their restrictions, extended by zero outside the boxes. Translate boxes by rational vectors to center them at the origin. We use D.~J.~Miller's characterization of decidability in a quasianalytic setting \cite[Definitions~3.11, 10.4--10.5, 11.1--11.2, and Theorem~16.1]{Mil10}. The ambient quasianalytic implicit function system can be taken to be the system of all restricted real-analytic functions; the finite list itself need only be contained in it.

The two required procedures are as follows.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item \emph{Approximation.} Given a partial derivative, a compact rational subbox, and an open rational interval, halt exactly when the image of the subbox lies in the interval.
\item \emph{Precision.} On a rational box manifold (some coordinates may be fixed rationally) take a polynomial system $P$ in the coordinates and derivatives of functions of $\SSfam$ evaluated at coordinate projections. On the supplied box $B$ the implicit function test of Miller gives a graph $M$ over an open rational box in $d$ free coordinates, with complementary Jacobian invertible. Certify whether a specified coordinate $x_i$ is identically zero on $M$.
\end{enumerate}

Miller's construction is relative to these two procedures, uniformly in the effective indexing data. At faces the derivatives are those of the analytic extensions before restriction. One may work with each finite input list separately.

\noindent\textbf{Uniformity and the scope of the input.}
Distinguish the theory of a computably indexed family of charts from the use of an individual comparison record in a query. For the former, an algorithm produces valid chart data from the index---for example, all the finite lists constructed in Section~\ref{sec:global-kz} as the semialgebraic template varies, indexed by the template and the chart index in its list, with the elementary Kummer charts adjoined (Definition~\ref{def:charts}). For the latter, one can supply any additional finite collection of valid records of \cite[\S\S6.3, 7.3]{ZP} and marked boxes as in Section~\ref{sec:boundary}. This is a uniform algorithm on valid records; testing arbitrary strings for geometric realizability is outside its specification. In either case one runs Miller's construction on the finite sublanguage needed for the given sentence, where all indexing and arity data are finite. No prior assumption of single-valuedness or convergence is imposed on an input semialgebraic template.

\subsection{Local description of the charts}\label{sec:local-charts}

Here are the hypotheses on the analytic charts used below. Besides approximation, we use the following local descriptions of the functions and derivatives in any one precision query.
\begin{itemize}[leftmargin=1.5em]
\item Locally on an effectively enumerable semialgebraic covering by pieces over $k_0$, all expressions to be tested are rational functions over $k$ of base coordinates and entries of a joint marked Betti-to-de~Rham comparison $c$, including inverse frames and the Tate line. We allow algebraic coordinate lifts which are local isomorphisms onto the chosen base piece. The base is smooth algebraic after stratification. We use the descriptions on relatively open patches of its real locus. In particular, a piece may impose equations saying that certain divisor coordinates vanish.
\item The comparisons are of path-geometric systems in the sense of \cite[Definitions~6.4--6.7]{ZP}. The connection matrices in the chosen frames are algebraic and effectively given, regular on the patches in question. The local determinations and their first derivatives admit arbitrarily sharp interval enclosures on sufficiently small boxes. At real algebraic base samples in these patches, polynomial equality over $k$ in all the comparison entries jointly is decidable.
\item Patches, lifts, and nonvanishing conditions are given so one can enumerate smaller connected semialgebraic charts, with compact closure in the chosen determination, around every relevant point. In the regularized case one uses the pattern of vanishing coordinates first and chooses angular charts for the nonzero coordinates afterwards. A germ of a real-analytic implicit graph at a sufficiently general point of that graph then lies in one piece. Indeed, for the finitely many semialgebraic sign conditions in a local description, each analytic equality on the graph either holds identically or has zero set of empty interior. The same observation applies to any countable list of charts by Baire's theorem.
\end{itemize}

Realification has a specific meaning here. A family at $u + iv$ is paired with the conjugate family at $u - iv$, with compatible choices of Betti bases. The two comparisons on real inputs are complex conjugate, by conjugating the differential forms and the cycles (and using the conjugate basis also for Tate twists). In complexifying, $u, v$ become independent complex variables. A linear change of frame coordinates over $k$ replaces a pair of entries by their real and imaginary parts on the real locus. Extra base variables, including variables on which all systems are constant, are allowed. Redundant Tate factors do no harm. All rational functions needed on the real locus can thus be treated in real coordinates over $k_0$, after clearing denominators on the patches. Finite \'etale lifts can likewise be paired with their conjugates. The map from the lifted real patch to the original coordinates is locally an embedding. We may take level four throughout by \cite[\S6.1]{ZP}, or introduce it just in the proof of existence of certificates below. In the latter case one enumerates all finite \'etale lifts and local branches, pulling back the same connection and the same comparison functions. This uses no effective test of their monodromy.

\begin{theorem}[Precision Theorem]\label{thm:precision}
Under the chart hypotheses above, both the precision test and the first-order theory of the restricted expansion $\RR_{\SSfam}$ are decidable.
\end{theorem}

We prove the geometric and effective assertions needed for Theorem~\ref{thm:precision} in Sections~\ref{sec:transversality} and~\ref{sec:cert}; the geometric assertion is used solely to prove termination.

\begin{remark}[Scope of cited comparison and transfer inputs]\label{rem:inputs}
For convenience in checking scope, we record the exact statements invoked from \cite{ZP}, \cite{LL26}, and \cite{vDS00}:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item \emph{\cite[Definitions~6.4--6.7]{ZP}:} A \emph{triple} on a smooth connected quasi-projective $S/k$ consists of an admissible rational variation of mixed Hodge structure with polarizable weight-graded quotients $\mathrm{Gr}^W$, full invariant lattice, and quasi-unipotent local monodromy, a regular singular algebraic connection with Hodge filtration and comparison $c$, and a compatible lisse $\QQ_2$-system over a number field. A triple is \emph{path-geometric (PG)} if on a dense open after finite \'etale cover it is a subquotient of a finite sum of fiber cohomology generators $H^r(A, L)(i)$ ($i \in \ZZ$) for smooth affine families $A \to S$ of relative dimension $r$ with relative SNC compactification and pure weight-zero anchors $L$ (including the unit anchor).
\item \emph{\cite[Lemma~7.1]{ZP}:} In a finite theory $T$ of true sentences of set theory coding finite strings, if $E(\bar{b}, z, n)$ is provably increasing in $n$ under $A(\bar{b}, z)$ and for every valid standard input $b$ every countably saturated model of $T$ satisfies $\forall z\,(A(\bar{b}, z) \implies \exists^{\mathrm{std}} n\, E(\bar{b}, z, \bar{n}))$, then one can compute $n$ by proof search such that $\forall z\,(A(\bar{b}, z) \implies E(\bar{b}, z, \bar{n}))$ holds.
\item \emph{\cite[Theorem~7.6]{ZP} (Finite-precision comparison):} Fix a PG system with its finite data of \cite[\S7.3]{ZP}, considered either in any countably saturated model of the fixed theory of \cite[\S\S7.1--7.3]{ZP} (the effective regime $\mathcal{R}$) or in an ultrapower over $\NN$ (regime $\mathcal{U}$), equipped with a positive infinite scale $u$ and standard precision $g \ge 0$. In \cite[\S7]{ZP}, a \emph{low} polynomial has degree, defining field degree, and logarithmic height $u^{o(1)}$; a tuple $p = (x, c(x), w)$ on the comparison graph is \emph{moderate} if its chart coordinates and comparison entries (and inverses) have logarithmic modulus $\log^+|\cdot| \le u^{g + o(1)}$ (in particular bounded by $u^{O(1)}$) on an interior chart; its \emph{residue} identifies tuples differing by $o(\exp(-u^{g+o(1)}))$ (at precision $g = 0$, the residue proximity scale is finer than $\exp(-u^{o(1)})$), with \emph{residue low locus} $Y$ and \emph{base low locus} $X$ cut out by all low polynomials vanishing on that residue; and a representative $q$ has \emph{gap} if every low polynomial not vanishing identically at $q$ satisfies $|f(q)| \ge \exp(-u^{g + o(1)})$. Theorem~7.6 of \cite{ZP} asserts (in both regimes $\mathcal{R}$ and $\mathcal{U}$): \textup{(i)} on any low irreducible $X \subset S$, generic Hodge vectors in each fixed tensor construction have rational basis coordinates $\le u^{o(1)}$, and the comparison image of any generic Hodge vector of height $\le u^{O(1)}$ is a low rational section on a low dense open of $X$; \textup{(ii)} for any moderate tuple $p = (x, c(x), w)$ on the graph with residue low locus $Y$ and base low locus $X$, there exists a representative $q$ of the residue of $p$ with gap on the graph itself, and at every such $q$ the discrepancy $\Psi|_Y = c^{-1}\sigma|_Y$ maps a germ into the generic Mumford--Tate group $M_X$ over $X$ submersively, so $\Omega_q(T_q Y) = \Lie(M_X)_{\CC}$ \cite[(7.3)]{ZP} (where $\Omega := \Psi^{-1} d\Psi$).
\item \emph{\cite[Theorem~10.4]{ZP}:} Any pullback of a PG system by a morphism of smooth bases over $k$ is PG; at a smooth SNC boundary hypersurface with algebraic parameter $z$ and unipotent monodromy logarithm $N$, the tangential limit comparison (taking $z \to 0$ of $c \exp(-(\log z)N/\theta)$) is PG with canonical-extension comparison (and likewise for iterated limits at normal crossings); fixed data in $\mathcal{R}$ give fixed presentations of these systems.
\item \emph{\cite[Lemma~2.1 and Proposition~3.1]{LL26}:} Deduces from \cite[Theorem~7.6(ii)]{ZP} and \cite{BPS12} that at a $k$-generic point $p = (a, c(a))$ of a marked PG system over $S$, $\Lie(H)_{\CC} \subseteq \Omega_p(T_p W)$ for the generic Mumford--Tate group $H$ on $S$.
\item \emph{\cite[Theorem~B]{vDS00} (cf.\ \cite[\S1.3]{Kap23}):} If $T = \mathrm{Th}(\mathcal{R})$ is a polynomially bounded o-minimal expansion of $(\RR; +, \cdot, <)$ with field of definable exponents $K$ admitting quantifier elimination and a universal axiomatization in its language and defining $\exp|_{[-1, 1]}$, then $\mathrm{Th}(\mathcal{R}, \exp, \log)$ admits quantifier elimination and is completely axiomatized over $T$ by the ordered-group isomorphism axioms for $\exp$ and $\log$ (with $\log = 0$ on $R_{\le 0}$), agreement with $\exp|_{[-1, 1]}$, the growth scheme $x \ge n^2 \implies \exp(x) \ge x^n$ ($n \ge 1$), and power compatibility $\exp(r \log x) = x^r$ for all $x > 0$ and $r \in K$.
\end{enumerate}
\end{remark}

\section{Transversality on the Algebraic Locus of the Parameters}\label{sec:transversality}

Let $S$ be smooth irreducible over $k$, $a \in S(\CC)$ generic over $k$, and $c$ a marked comparison as above over a complex neighborhood of $a$. Put $p = (a, c(a))$. Passing to a level-$4$ finite \'etale cover (where monodromy is trivial modulo~$4$), work in the product of the frame bundles $\mathrm{Isom}(V_B, V_{\mathrm{dR}})$ of the direct summands, in algebraic trivializations near $a$. Write $\Gamma$ for the local analytic graph of $c$, $W$ for the $k$-Zariski locus of $p$, and $H$ for the generic Mumford--Tate group on $S$ in the marking. The point $p$ is smooth on $W$ by genericity in characteristic zero. The base may have arisen by restricting an earlier system to the smooth locus of an algebraic subvariety, by \cite[Theorem~10.4]{ZP}.

\begin{lemma}[Transversality Lemma]\label{lem:transversality}
There is an algebraic subvariety $E$ over $k$, smooth at $p$, containing $W$ and the graph germ there, such that
\[
T_p W + T_p \Gamma \;=\; T_p E, \qquad \dim E \;=\; \dim S + \dim H.
\]
In realified coordinates at a real point, $E$ may be taken over $k_0$, and the same equality holds on real tangents.
\end{lemma}

\begin{proof}
We spell out the two uses of the comparison theorem. Let $V_B = \bigoplus_\alpha V_{B,\alpha}$ denote the joint rational Betti fiber of the marked direct summands, and let $\sigma$ range over the block-diagonal frame space $\prod_\alpha \mathrm{Isom}(V_{B,\alpha}, V_{\mathrm{dR},\alpha})$ (with $c(y)$ the marked comparison and $A$ the algebraic connection $1$-form matrix in the chosen local trivialization, so $\nabla = d - A$). Define
\[
\Psi(y, \sigma) \;=\; c(y)^{-1}\sigma, \qquad \Omega \;=\; \Psi^{-1} d\Psi \;=\; \sigma^{-1} \nabla \sigma,
\]
where the second equality follows from flatness of $c$ ($\nabla c = dc - Ac = 0 \implies d(c^{-1}) = -c^{-1} A$, hence $\Psi^{-1} d\Psi = \sigma^{-1} c(d(c^{-1})\sigma + c^{-1} d\sigma) = \sigma^{-1}(d\sigma - A\sigma) = \sigma^{-1}\nabla\sigma$). The form $\Omega$ is algebraic over $k$, and its kernel at $p$ is $T_p \Gamma$. We first establish
\begin{equation}\label{eq:mt-incl}
\Lie(H)_{\CC} \;\subseteq\; \Omega_p(T_p W).
\end{equation}
This is the generic-group argument of Long and Le~Blanc \cite[Lemma~2.1 and Proposition~3.1, pp.~5--6]{LL26}. To make clear its scope for the tangential systems here, we give the details of the extension.

Their Lemma~2.1 uses \cite[Theorem~7.6(ii)]{ZP} in the ultrapower at precision $g = 0$ (Remark~\ref{rem:inputs}(3)), working on level~$4$ (where monodromy is trivial modulo~$4$ and connected Mumford--Tate groups stabilize). That theorem applies to every fixed path-geometric system on level~$4$ with the Tate line, including a finite direct sum. The constant tuple $p$ is moderate on an interior chart. By \cite[Theorem~7.6(ii)]{ZP}, there exists a representative $q$ of the residue of $p$ on the comparison graph with gap, so $|f(q)| \ge \exp(-u^{o(1)})$ for every low polynomial $f$ not vanishing at $q$. Every fixed polynomial $f$ over $k$ vanishing on $W$ has standard degree and height, hence is low, and takes value $|f(q)| < \exp(-u^{o(1)})$ because $q$ lies in the residue of $p$ (which identifies points modulo a scale finer than $\exp(-u^{o(1)})$); by gap, $f$ vanishes identically at $q$ and therefore on its exact residue low locus $Y$. For a smooth $k$-open of $W$ at $p$, the rank of $\Omega$ on its tangent is maximal at $p$ by algebraicity and genericity. Thus $\Psi|_W$ has constant rank near $p$. Along the local fiber of the identity its differential image is constant, namely the tangent to its local image at the identity, which is also the image of $\Omega$ there. Because both $p$ and $q$ lie on the comparison graph $\Gamma \subset \Psi^{-1}(\Id)$, $q$ lies in this fiber, so $\Omega_q(T_q W) = \Omega_p(T_p W)$. Since the fixed equations of $W$ vanish on $Y$ and the required open conditions persist at $q$, formula~(7.3) of \cite{ZP} puts the Lie algebra $\Lie(M_X)_{\CC}$ of the generic group of the low base locus $X$ inside the ultrapower of $\Omega_p(T_p W)$. Reading this inclusion componentwise via \L{}o\'s's theorem gives algebraic subvarieties of $S$ defined over $k$ with marked smooth points arbitrarily close to $a$, whose generic groups have Lie algebra in $\Omega_p(T_p W)$. Only standard neighborhoods and the inclusion of linear spaces are read back.

Put $\mathfrak{d} := \Omega_p(T_p W)$ and $R := \mathfrak{d} \cap \End_{\QQ}(V_B)$ on the joint Betti space $V_B$. Each $u \in R$ lifts to a rational vector field $X_u$ on $W$ over $k$ with $\Omega(X_u) = u$, since the linear equations are solvable at the generic point and ranks are preserved by field extension. Because $\Omega = \Psi^{-1} d\Psi$ is the pullback of the Maurer--Cartan form on $\GL(V_B)$, it satisfies $d\Omega + \frac{1}{2}[\Omega, \Omega] = 0$; evaluating on lifts $X_u, X_v$ with constant images $u, v \in R$ gives $\Omega([X_u, X_v]) = [u, v]$, so $R$ is a Lie algebra. There is a largest connected rational algebraic subgroup with Lie algebra in $R$. In fact each such subgroup normalizes $R$ by connectedness and the Lie algebra criterion. The connected group generated by any two still qualifies, by differentiating a dominant finite product of the two subgroups at a general point and translating to the identity; existence of a dominant product follows by stabilization of the dimensions of the irreducible closures of successive products, and generic smoothness holds in characteristic zero. Take a group of maximal dimension.

By Chevalley's theorem this subgroup is the stabilizer of a rational line in a tensor construction. The line is a Hodge line at very general points of the nearby subvarieties since their generic groups are connected and contained in that subgroup; because any $1$-dimensional rational mixed Hodge structure is pure of some weight $w$ and invariant under real conjugation (which swaps $(p, q)$ with $(q, p)$), its Hodge type is necessarily $(m, m)$ with $w = 2m$, determined by the first weight step containing the line (constant in the flat marking). Twist it to weight zero. For a fixed integral generator, the Hodge condition is closed analytic and thus holds on those marked branches. In particular, because the nearby subvarieties are defined over $k$, their $k$-points are dense on their smooth loci, so the Hodge condition holds at $k$-points tending to $a$. As in \cite[Proposition~3.1]{LL26}, the Hodge locus theorem of Brosnan, Pearlstein, and Schnell \cite[Theorem~1 and Corollary~2]{BPS12} for admissible mixed variations places the local components of the marked Hodge locus (for flat translates of the chosen integral class along short paths near $a$) in finitely many global components with algebraic images in $S_{\CC}$ and finite projection. Its hypotheses are precisely the variation properties in \cite[Definition~6.4]{ZP}. If all the images through the germ were proper, a nonzero regular function on an affine open $U_{\CC}$ (for an affine open $U \subset S$ defined over $k$) would vanish on the nearby $k$-points in question. Expanding its coefficients in a basis over $k$ gives a nonzero regular function over $k$ vanishing on these points and hence at $a$, a contradiction. A full-dimensional component gives the Hodge line on an open set, so the generic group $H$ stabilizes it. This proves \eqref{eq:mt-incl}. In particular no assertion that the group at $a$ equals the generic group was required.

For the other inclusion needed in the lemma, choose a finite list of generic rational Hodge vectors with joint stabilizer $H$, by \cite[Lemma~6.1]{ZP}. Each is fixed by monodromy at level~$4$ \cite[Lemma~6.3]{ZP}. Its de~Rham image under the corresponding tensor representation of $c$ is therefore a single-valued horizontal section. It is algebraic over $\CC$ by regular singular Riemann--Hilbert \cite{Del70}, applied to the map from the unit connection. At every $k$-point the vector is Hodge by specialization. Its image there has entries in $k$ by \cite[Theorems~10.4 and~7.6(i)]{ZP} applied over a point: indeed the constant rational vector has bounded coordinates, and on a point the low rational section gives an exact algebraic value in the ultrapower, and a constant complex number belonging to the ultrapower $k^{\mathcal{U}}$ of $k$ belongs to $k$ (since $\CC \cap k^{\mathcal{U}} = k$ by \L{}o\'s's theorem). The section descends to $k$ by density, as one sees on an affine trivializing open by expanding its finitely many coefficients in a basis over $k$ containing $1$.

Define a closed locus in the frame space over this open by asking that $\sigma$ take all the selected vectors to these sections. It contains the graph germ and, being defined over $k$, also the germ of $W$. Analytically the change to $\Psi$ identifies it locally with the product of the base and $H_{\CC}$, as is also seen directly from the stabilizer equations. The group is smooth in characteristic zero. Thus this locus is smooth at $p$, and its tangent has image $\Lie(H)_{\CC}$ under $\Omega_p$. Now \eqref{eq:mt-incl} and the description of the kernel give the claimed sum of tangents.

For the real assertion one may avoid any choice of real Hodge detectors. In the original frame coordinates complex conjugation for the realified space is conjugation followed by a fixed interchange of the paired blocks, with constant basis changes. On the change of variables to $\Psi$ it consequently acts by a fixed antiholomorphic group automorphism on the right multiplier (conjugate the identity $\sigma = c(y)\Psi$). Since $W$ and $\Gamma$ are invariant, the tangent sum just proved implies that the vertical Lie algebra of $H$ is invariant at $p$. The connected subgroup $H_{\CC}$ is determined by this Lie algebra. Thus in the product coordinates the conjugate germ is the same product. Intersect the two algebraic loci and take the reduced structure. It is defined over $k_0$ and has the same smooth complex germ. Taking fixed vectors in the sum formula gives the real tangent equality, by averaging each summand with its conjugate.
\end{proof}

\section{Effective Certification of the Precision Test and Sample Equality}\label{sec:cert}

\subsection{Certifying an identity on a chosen base patch}\label{sec:patch-cert}

We next describe a finite test for an algebraic expression $J$ to vanish on the comparison graph over a connected real base patch in a smooth algebraic $S$. Here $S$ is supplied as part of a candidate certificate, with no genericity assumption. The horizontal differentiation used here is the ideal stabilization argument of \cite[\S17.3]{ZP}.

Work on an affine open admitting \'etale coordinates $t_1, \dots, t_s$, with all connection denominators inverted. We may include inverses of frame determinants. The coordinate derivations on the base lift to regular derivations $\mathcal{D}_j$ of this finite-type coordinate ring by the horizontal equations: for instance if $\partial_j c = A_j c$, the lift sends $\sigma$ to $A_j \sigma$, extended by the product and inverse rules. On the graph, evaluation of $\mathcal{D}_j$ is ordinary differentiation in $t_j$. Clear any other denominators after checking nonvanishing on the test patch.

Start with the ideal $(J)$ and repeatedly adjoin the $\mathcal{D}_j$ of a finite generating list of the current ideal. Gr\"obner basis calculations, using inverse variables for localizations, detect stabilization, which occurs in finite time by the ascending chain condition. The stable ideal is closed under the derivations by the product rule. Because the chosen real base patch is parametrized as a single contractible semialgebraic branch over an open rational box, the marking on the patch is uniquely fixed. Choose a real algebraic sample in the patch by real quantifier elimination and evaluate a finite generating set at its marked comparison. The joint equality test at that sample is available by hypothesis (and proved directly in Section~\ref{sec:sample-eq}). Vanishing of all these numbers is equivalent to vanishing of $J$ on the graph over the patch: necessity follows by differentiation, and for sufficiency every Taylor coefficient at the sample vanishes, while the restricted graph is real-analytic on a connected chart. This argument includes $s = 0$ and uses no algebraic sample on the unknown implicit graph $M$.

\subsection{A finite witness for precision \texorpdfstring{(proof of Theorem~\ref{thm:precision})}{(proof of Theorem 2.1)}}\label{sec:witness}

Fix valid precision data as in Section~\ref{sec:precision}. Denote by $F$ the list consisting of the equations $P$ and $x_i = 0$. We describe a search certifying the existence of a relatively open patch of $M$ satisfying $F = 0$.

Enumerate local descriptions in the hypotheses, and inside their base pieces enumerate smooth locally closed algebraic subvarieties over $k_0$ with relatively open real patches, using affine embeddings, Jacobian minors, localizations, and \'etale coordinates. Include any fixed coordinate conditions and any algebraic lifts, and require that projection to the original box variables be a local embedding. It suffices to use patches parametrized over rational open boxes by one semialgebraic branch of an \'etale coordinate system. The algebraic and semialgebraic conditions here are finite checks by real quantifier elimination and the Jacobian criterion. In particular, one may specify a branch by a semialgebraic graph and verify continuity, the defining equations, the invertible minor, and the local rank of the projection. Shrinking a chart and taking a rational subbox supplies such presentations around every relevant point. The connection and equalities at algebraic samples pull back by substitution.

On such a patch of dimension $s \ge d$, regard $F$ after substitution and clearing denominators as real polynomials in the realified base and frame coordinates over $k_0$. Search for the following data:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item A finite list $J$ of real polynomials in the realified base and frame coordinates over $k_0$ vanishing identically on the marked graph over this patch, verified by the test of Section~\ref{sec:patch-cert}.
\item A list $G$ of $s - d$ real polynomials in the same realified coordinates over $k_0$, together with polynomial membership identities
\[
b_f f \;\in\; (J, G) \qquad (f \in F)
\]
in the coordinate ring of the frame space over the chosen base (checked modulo the equations of the base and the inverse relations), with multipliers $b_f$ nonzero at the solution certified in step~(3).
\item A zero of $G$ on the marked graph lying strictly inside the original open box (in the non-fixed coordinates) with all open conditions, denominators, and multipliers as required, where the restrictions of $G$ to the graph have Jacobian rank $s - d$. Certify this by freezing $d$ of the \'etale base coordinates $t_1, \dots, t_s$ to rational values and finding a nonsingular zero in the remaining $s - d$ coordinates: for a square sliced map $g$, a rational closed box $Q$ inside the open box, and a rational invertible matrix $A$, it suffices that $z \mapsto z - A g(z)$ carry $Q$ into its interior with derivative norm strictly below $1$, checked by a center estimate and derivative bound on a cube (subdividing and increasing interval precision as necessary). Around any nonsingular zero such a witness exists, by taking $A$ close to the inverse derivative and the center sufficiently accurate compared with the radius. If $s = d > 0$, test the open conditions at a rational parameter point directly; if $s = d = 0$, test them directly at the unique real algebraic point $x_0 \in S(k_0)$ of the zero-dimensional patch.
\end{enumerate}

All these searches can be interleaved. A successful certificate gives a real smooth patch $N$ of dimension $d$ strictly inside the original open box by the implicit function theorem and the local embedding condition. Since $J = 0$, $G = 0$, $b_f f \in (J, G)$, and $b_f \neq 0$ on $N$, all equations of $P$ and $x_i = 0$ hold on $N$; by uniqueness of the implicit section solving $P = 0$ in $B$ (Miller's implicit-function property), $N$ lies in $M$. Projection onto the free variables gives a nonempty open set by invariance of domain (including the trivial case $d = 0$). Since the section defining $M$ is analytic on a connected box, $x_i$ vanishes throughout $M$.

Conversely, assume $x_i$ vanishes on $M$. Pass to a nonempty open connected patch of the implicit graph with one of the indicated descriptions. If a level lift is required, first pass to the conjugate-paired fiber product $\widehat{B} := \widetilde{B} \times_{B_{\mathrm{amb}}} \overline{\widetilde{B}}$ equipped with the antiholomorphic involution $(\tilde{x}, y) \mapsto (\tau(y), \tau(\tilde{x}))$, which descends to a finite \'etale cover over $k_0$ with no change of local dimension (for a multi-chart precision query on charts $\kappa_1, \dots, \kappa_K$, take the ambient pullback stratum $L_{I_1, \dots, I_K}$ inside the product of chart bases). Choose a point on its lift such that every polynomial over $k$ in the joint base and comparison coordinates vanishing there vanishes as a germ on this lifted patch; the exceptional zeros form a countable union of nowhere dense sets of a real-analytic manifold (and the same choice works in dimension zero). Take $S$ to be an affine open in the smooth locus of the $k$-Zariski locus of the base point, and $W$ the locus of the full point $p$ as in Lemma~\ref{lem:transversality}. They are defined over $k_0$ in realified coordinates. We can shrink to a patch of $S$ in the selected description because the sign equalities have been included and the strict conditions persist. In particular the lifted $M$ germ lies in $W$, and all the equations $F$ vanish on $W$.

Apply Lemma~\ref{lem:transversality} at $p$, setting $w = \dim W$ and $h = \dim H$. In the smooth ambient $E$, the smooth subvariety $W$ has codimension $r = s + h - w$. Choose $r$ real algebraic equations $G$ for $W$ with independent conormals in $E$ at $p$, from generators of its ideal over $k_0$. By transversality their restrictions to the graph have rank $r$. Together with generators $J$ of the ideal of $E$ they generate the ideal of $W$ locally at $p$: indeed a smooth closed subvariety of a smooth variety is a regular embedding and these generators span its conormal fiber, so Nakayama's lemma applies. Localizing at the prime of the generic point of $W$ over $k_0$ (where the same nonzero minor certifies independence) and clearing denominators outside that prime yields multipliers $b_f$ over $k_0$ with $b_f(p) \neq 0$ and $b_f f \in (J, G)$.

The zero germ of $G$ on the graph has dimension $s - r$. It contains the lifted $M$ germ and, by the identities, projects into $M$ by a local embedding. Therefore $s - r = d$. An invertible Jacobian minor and the implicit function theorem permit freezing the other $d$ parameters at nearby rational values while preserving the zero and all open conditions. Thus the search terminates with a valid certificate, without ever needing to recognize $S$, $W$, or $H$.

Finally, failure of the identity $x_i|_M \equiv 0$ is detected by searching at rational inputs in the free box for a point of the implicit section with nonzero $i$-th coordinate: at each such input the complementary Jacobian is invertible and the solution in the box is unique, certified to any required accuracy by the same interval contraction test applied to $P$, and a nonzero value persists on an open set. Running both searches in parallel decides the precision test and completes the proof of Theorem~\ref{thm:precision} by \cite[Theorem~16.1]{Mil10}. \qed

\subsection{Equality at algebraic samples, including iterated tangential comparisons}\label{sec:sample-eq}

We now prove the joint algebraic-sample equality test required in Sections~\ref{sec:local-charts} and~\ref{sec:patch-cert}, showing how the argument of \cite[Lemma~17.2]{ZP} extends beyond the particular Shimura variation of \cite[Proposition~2.6]{ZP} to arbitrary valid path-geometric records and iterated tangential limits. (Note that the numerical approximation oracle of Theorem~\ref{thm:approx} in Section~\ref{sec:boundary} relies solely on the differential equations and Cauchy bounds, independently of Sections~\ref{sec:transversality}--\ref{sec:cert}, so there is no circularity.)

\begin{proposition}[Algebraic-sample equality including tangential comparisons]\label{prop:sample-eq}
Given finitely many valid \cite[\S\S6.3, 7.3]{ZP} records with algebraic charts, local parameters, markings, an algebraic sample point in the interior or on a boundary stratum $Z_I^\circ$ of a valid SNC chart (Section~\ref{sec:euler-sylvester}), finite instructions for pullbacks, specializations, tangent directions, and Kummer branches, and a polynomial $P$ over $k$ in the entries of the resulting joint comparison matrix $C$ and its inverse, there is an effective algorithm that decides whether $P(C) = 0$.
\end{proposition}

\begin{proof}
At the algebraic sample take the joint comparison $C$ of the ordinary and iterated tangential fibers in the chart description, with their complex conjugates, the Tate line, and the required Kummer systems at nonzero algebraic arguments. Keep the uncorrected comparisons in the coordinates which do not vanish; the extra logarithms of these coordinates are entries in the Kummer blocks with the specified branches \cite[\S10.1, p.~47]{ZP}. Clearing nonzero denominators reduces all tests of rational expressions to testing $P(C) = 0$ for a polynomial $P$ over $k$ in $C$ and $C^{-1}$.

The input to \cite[Lemma~7.1]{ZP} consists of the original finite records, including their algebraic charts, choices of local parameters and markings, the algebraic sample, the finite instructions for pullbacks, specializations, tangent directions, and Kummer branches, and $P$. The realization formula asks for realizations of the records with the compatibility data of \cite[\S\S6.3, 7.3]{ZP} and for the indicated fibers with the induced comparison, computed internally. For a limit this means the value at the specified face of the holomorphic extension after removing the indicated logarithms, in the recorded frame. This is a fixed formula with finite lists as arguments; in particular no numerical answers occur in the input.

In each countably saturated model of the fixed theory of \cite[\S\S7.1--7.3]{ZP} (the effective regime $\mathcal{R}$ of Remark~\ref{rem:inputs}(3)), any such realization gives a path-geometric system over a point with fixed presentation in $\mathcal{R}$. For ordinary fibers and tangential fibers this follows from the final assertion of \cite[Theorem~10.4]{ZP}, applied to the fixed data, and for the elementary additional blocks from \cite[\S\S6.2, 10.1]{ZP}. Theorem~10.4 of \cite{ZP} allows iterated limits and identifies the comparison with the canonical extension in precisely this normalization. We only need existence of a fixed presentation in the model; an algorithm to extract a new nearby-cycle presentation is unnecessary. Take a common direct sum; level over the point is automatic, and the comparison and its inverse have standard bounds by \cite[Lemma~10.3]{ZP}.

If $P(C)$ were nonzero but smaller in modulus than $2^{-n}$ for every standard integer $n > 0$, take the positive infinite scale $u = -\log|P(C)|$ and precision zero. The point is moderate. Theorem~7.6(ii) of \cite{ZP} provides a gap representative on the same marked graph. Over a point there is only the one frame, so this representative is $C$ itself. The polynomial $P$ is low, yet $|P(C)| = e^{-u} < \exp(-u^{o(1)})$, contradicting the gap bound of \cite[Theorem~7.6(ii)]{ZP}. Hence the monotone assertion
\[
P(C) = 0 \quad\text{or}\quad |P(C)| \ge 2^{-n}
\]
holds for some standard integer $n \ge 1$ in each realization. Lemma~7.1 of \cite{ZP} computes a single such $n$ on this input by proof search, as in \cite[\S\S17.1--17.2]{ZP}. Using the certified numerical approximation oracle of Theorem~\ref{thm:approx} to approximate $P(C)$ to absolute error strictly less than $2^{-n-2}$ then decides $P(C) = 0$ by comparison with $2^{-n-1}$.
\end{proof}

\section{Boundary Regularized Charts, Normal-Derivative Recursion, and the Approximation Oracle}\label{sec:boundary}

We construct the restricted real-analytic functions associated to path-geometric (PG) systems over $k = \overline{\QQ} \subset \CC$, verify that both regular interior charts and unipotent SNC boundary charts (together with their holomorphic matrix inverses) satisfy all hypotheses of Section~\ref{sec:local-charts}, and establish the $C^\infty$ approximation oracle required by \cite[Definition~11.1 and Theorem~16.1]{Mil10}. Figure~\ref{fig:transversality-cauchy} illustrates the geometric mechanisms of Sections~\ref{sec:transversality}--\ref{sec:boundary}.

\begin{figure}[!t]
\centering
\begin{tikzpicture}[x=1cm, y=1cm, >=Stealth, font=\small]
  \colorlet{baseFill}{black!6}
  \colorlet{torsorFill}{blue!7}
  \colorlet{gammaCol}{blue!65!black}
  \colorlet{wCol}{green!45!black}
  \colorlet{wTint}{green!16}
  \colorlet{mCol}{violet!75!black}
  \colorlet{mtCol}{red!72!black}
  \colorlet{marginFill}{orange!22}
  \colorlet{frameGray}{black!40}

  \node[anchor=west, font=\bfseries\small] at (0.0, 12.28)
    {(a) Transversality on the Smooth $H$-Torsor $E \to S$ (Lemma~\ref{lem:transversality} \& Precision Witness, \S\S\ref{sec:transversality}--\ref{sec:cert})};

  \draw[rounded corners=3.5pt, draw=frameGray, line width=0.55pt]
    (0.0, 6.55) rectangle (16.20, 12.02);

  \fill[baseFill]
    (0.38, 6.76) .. controls (3.0, 6.96) and (6.8, 6.96) .. (9.65, 6.76)
    -- (10.12, 7.62) .. controls (7.1, 7.82) and (3.3, 7.82) .. (0.85, 7.62) -- cycle;
  \draw[black!75, line width=0.7pt]
    (0.38, 6.76) .. controls (3.0, 6.96) and (6.8, 6.96) .. (9.65, 6.76)
    -- (10.12, 7.62) .. controls (7.1, 7.82) and (3.3, 7.82) .. (0.85, 7.62) -- cycle;
  \node[font=\scriptsize\bfseries, anchor=west] at (0.72, 7.26) {Base $S$ ($\dim S = s$)};

  \fill[gammaCol] (3.62, 7.28) circle (1.9pt);
  \node[font=\scriptsize, text=gammaCol, anchor=west] at (3.72, 7.28) {$x_* \in S(k_0)$};

  \fill[black] (5.70, 7.28) circle (2.1pt);
  \node[font=\scriptsize, anchor=west] at (5.84, 7.28) {$a \in S(\CC)$ ($k$-generic)};

  \draw[black!60, line width=0.75pt, ->] (9.55, 8.38) -- (9.55, 7.70);
  \node[font=\scriptsize, anchor=west] at (9.62, 8.04) {$\pi$};

  \fill[torsorFill, draw=gammaCol!50, line width=0.6pt, rounded corners=4pt]
    (0.50, 8.38) rectangle (9.85, 11.78);
  \node[font=\scriptsize\bfseries, text=gammaCol!85!black, anchor=north west] at (0.70, 11.68)
    {Smooth $H$-torsor $E$};

  \fill[wTint, fill opacity=0.72]
    (3.60, 8.82) -- (4.00, 10.48) -- (8.12, 10.96) -- (7.72, 9.30) -- cycle;
  \draw[wCol, line width=1.35pt]
    (3.60, 8.82) -- (4.00, 10.48) -- (8.12, 10.96) -- (7.72, 9.30) -- cycle;
  \node[font=\scriptsize\bfseries, text=wCol, fill=white, fill opacity=0.90, text opacity=1, inner sep=1pt, anchor=west]
    at (5.92, 8.82) {$k$-Zariski locus $W$};

  \draw[dashed, black!45, line width=0.55pt] (5.70, 7.28) -- (5.70, 8.38);
  \draw[mtCol, line width=1.25pt] (5.70, 8.54) -- (5.70, 11.58);
  \draw[mtCol, line width=1.45pt, ->] (5.70, 9.95) -- (5.70, 11.02);
  \node[font=\scriptsize\bfseries, text=mtCol, fill=white, fill opacity=0.92, text opacity=1, inner sep=1pt, anchor=west]
    at (5.94, 11.50) {Vertical fiber $p \cdot H_{\CC}$};
  \node[font=\scriptsize, text=mtCol, fill=white, fill opacity=0.92, text opacity=1, inner sep=1pt, anchor=west]
    at (5.94, 11.12) {$\Lie(H)_{\CC} \subseteq \Omega_p(T_p W)$};

  \draw[gammaCol, line width=1.5pt]
    plot[domain=0.85:9.45, samples=60] (\x, {9.95 - 0.014*(\x-5.70)*(\x-5.70) + 0.025*(\x-5.70)});
  \draw[gammaCol, line width=0.6pt, dashed]
    plot[domain=0.85:9.45, samples=60] (\x, {9.65 - 0.014*(\x-5.70)*(\x-5.70) + 0.025*(\x-5.70)});
  \node[font=\scriptsize\bfseries, text=gammaCol, fill=white, fill opacity=0.92, text opacity=1, inner sep=1pt, anchor=west]
    at (0.76, 10.30) {Graph $\Gamma$ ($\ker\Omega_p$)};

  \draw[mCol, line width=2.2pt]
    plot[domain=4.35:7.05, samples=30] (\x, {9.95 - 0.014*(\x-5.70)*(\x-5.70) + 0.025*(\x-5.70)});
  \node[font=\scriptsize\bfseries, text=mCol, fill=white, fill opacity=0.92, text opacity=1, inner sep=1pt, anchor=east]
    at (3.52, 8.92) {Lifted $M \subset W \cap \Gamma$};
  \draw[mCol, line width=0.65pt, ->] (3.54, 8.98) -- (4.55, 9.85);

  \fill[black] (5.70, 9.95) circle (2.6pt);
  \node[font=\scriptsize\bfseries, fill=white, fill opacity=0.94, text opacity=1, inner sep=1pt, anchor=south east]
    at (5.56, 10.08) {$p=(a,c(a))$};

  \draw[rounded corners=3pt, draw=black!45, fill=black!3, line width=0.5pt]
    (10.35, 6.80) rectangle (15.92, 11.78);
  \node[anchor=north west, align=left, font=\scriptsize, text width=5.25cm] at (10.52, 11.64)
    {\textbf{Discrepancy \& Transversality:}\\[2pt]
     $\Psi(y,\sigma) = c(y)^{-1}\sigma$,\quad $\Omega = \sigma^{-1}\nabla\sigma$\\[2pt]
     $\Lie(H)_{\CC} \subseteq \Omega_p(T_p W)$ (\cite{BPS12,LL26,ZP})\\[2pt]
     $\Longrightarrow\;\mathbf{T_p W + T_p \Gamma = T_p E}$\\[5pt]
     \textbf{Effective Precision Certificate (\S\ref{sec:witness}):}\\[2pt]
     $\bullet\;$ $J=0$ on $E$: $\mathcal{D}_j$-stable ideal at $x_*$\\[1.5pt]
     $\bullet\;$ $s+h-w$ eqs.\ $G$ cut $W\subset E$\\[1.5pt]
     $\bullet\;$ $b_f f \in (J, G)$ certifies $x_i|_M \equiv 0$ on $N$};

  \node[anchor=west, font=\bfseries\small] at (0.0, 6.12)
    {(b) Unipotent SNC Polydisk, Interior Cauchy Torus $\TT_{\boldsymbol{\rho}}$ \& Rotated Sectors (\S\ref{sec:boundary}, \S\ref{sec:hardt})};

  \draw[rounded corners=3.5pt, draw=frameGray, line width=0.55pt]
    (0.0, 0.00) rectangle (16.20, 5.88);

  \begin{scope}[shift={(4.20, 2.90)}]
    \fill[black!4] (0,0) circle (2.26);
    \draw[dashed, black!55, line width=0.65pt] (0,0) circle (2.26);
    \fill[marginFill] (0,0) circle (1.80);
    \fill[white] (0,0) circle (1.30);
    \draw[dashed, wCol!70, line width=0.55pt] (0,0) circle (1.30);
    \draw[black!30, line width=0.4pt, ->] (-2.55, 0) -- (2.68, 0);
    \draw[black!30, line width=0.4pt, ->] (0, -2.42) -- (0, 2.50);
    \node[font=\scriptsize, text=black!65, anchor=west] at (2.68, 0) {$u_j$};
    \node[font=\scriptsize, text=black!65, anchor=west] at (0.08, 2.46) {$v_j$};
    \fill[wTint, draw=wCol, line width=1.05pt] (-0.92, -0.92) rectangle (0.92, 0.92);
    \draw[gammaCol, line width=1.6pt] (0, -1.80) arc[start angle=-90, end angle=90, radius=1.80];
    \draw[gammaCol, line width=1.4pt, ->] (1.56, 0.90) -- (1.45, 1.06);
    \draw[teal!85!black, line width=1.6pt, dashed] (0, 1.80) arc[start angle=90, end angle=270, radius=1.80];
    \draw[teal!85!black, line width=1.4pt, ->] (-1.56, -0.90) -- (-1.45, -1.06);
    \fill[gammaCol] (1.80, 0) circle (2.2pt);
    \fill[teal!85!black] (-1.80, 0) circle (2.2pt);
    \fill[mtCol] (0, 0) circle (2.7pt);
    \draw[orange!75!black, line width=0.95pt, <->] (0.92, -0.92) -- (1.273, -1.273);
    \node[font=\tiny\bfseries, text=mtCol, fill=white, fill opacity=0.92, text opacity=1, inner sep=1pt, anchor=south]
      at (0.0, 0.16) {SNC $z_j=0$};
    \node[font=\tiny\bfseries, text=wCol, align=center, inner sep=0.5pt]
      at (0.0, -0.50) {$j$-th factor\\[-1pt]$[-r_j,r_j]^2$};
    \node[font=\scriptsize, text=orange!75!black, anchor=west]
      at (1.76, -1.84) {$\underline{\delta}_j < \rho_j - \sqrt{2}\,r_j$};
    \draw[orange!75!black, line width=0.6pt, ->] (1.76, -1.78) -- (1.16, -1.16);
    \node[font=\tiny\bfseries, text=gammaCol, fill=white, fill opacity=0.92, text opacity=1, inner sep=1pt, anchor=west]
      at (1.74, 1.58) {$\gamma_{j,0}$ ($|\zeta_j|=\rho_j$)};
    \node[font=\tiny\bfseries, text=teal!85!black, fill=white, fill opacity=0.92, text opacity=1, inner sep=1pt, anchor=east]
      at (-1.74, 1.58) {$\gamma_{j,1}$ (left arc)};
    \node[font=\scriptsize, text=gammaCol, fill=white, fill opacity=0.92, text opacity=1, inner sep=0.8pt, anchor=south west]
      at (1.88, 0.08) {$\zeta_0$};
    \node[font=\scriptsize, text=teal!85!black, fill=white, fill opacity=0.92, text opacity=1, inner sep=0.8pt, anchor=south east]
      at (-1.88, 0.08) {$\zeta_1$};
    \node[font=\scriptsize, text=black!70, anchor=east]
      at (-1.78, -1.74) {$|z_j| = R_j$};
  \end{scope}

  \draw[frameGray, dashed, line width=0.45pt] (8.75, 0.22) -- (8.75, 5.66);

  \node[font=\scriptsize\bfseries, anchor=west] at (9.05, 5.58)
    {Four Overlapping Rotated Sectors $V_{\kappa,\sigma}$ (\S\ref{sec:hardt})};

  \begin{scope}[shift={(10.75, 4.02)}]
    \fill[wTint] (0, -1.18) rectangle (1.18, 1.18);
    \fill[blue!14, fill opacity=0.55] (-1.18, 0) rectangle (1.18, 1.18);
    \draw[black!75, line width=0.7pt] (-1.18, -1.18) rectangle (1.18, 1.18);
    \draw[black!60, dashed, line width=0.55pt] (-1.18, 0) -- (1.18, 0);
    \draw[black!60, dashed, line width=0.55pt] (0, -1.18) -- (0, 1.18);
    \fill[white, draw=mtCol, line width=1.0pt] (0, 0) circle (2.5pt);
    \node[font=\tiny\bfseries, text=wCol, align=center] at (0.60, -0.58) {$\sigma_j=0$\\[-1pt]$u_j>0$};
    \node[font=\tiny\bfseries, text=gammaCol, align=center] at (-0.60, 0.58) {$\sigma_j=1$\\[-1pt]$v_j>0$};
    \node[font=\tiny, text=black!75, align=center, scale=0.92] at (-0.61, -0.58) {$\sigma_j=2,3$\\[-1pt]$u_j, v_j < 0$};
    \node[font=\tiny\bfseries, text=wCol!80!black, align=center] at (0.60, 0.58) {overlap\\[-1pt]$\tilde{u}_j>0$};
  \end{scope}

  \node[anchor=west, align=left, font=\scriptsize, text width=3.45cm] at (12.25, 4.02)
    {Rotated coordinate:\\[1.5pt]
     $\tilde{z}_j = i^{-\sigma_j}z_j = \tilde{u}_j + i\tilde{v}_j$\\[2pt]
     with $\tilde{u}_j > 0$ so\\
     $\arg_+(\tilde{u}_j,\tilde{v}_j)$ uses\\
     \emph{only} $\arctan|_{[-1,1]}$\\
     all the way to $z_j \to 0$.};

  \draw[rounded corners=3pt, draw=black!45, fill=black!3, line width=0.5pt]
    (9.02, 0.16) rectangle (15.95, 2.58);
  \node[anchor=north west, align=left, font=\scriptsize, text width=6.72cm] at (9.14, 2.44)
    {\textbf{Euler--Sylvester Recursion} (Prop.~\ref{prop:euler-sylvester}, $r=\rank\VV$):\\[3.5pt]
     $z_j\partial_{z_j} C_{\mathrm{reg}} + C_{\mathrm{reg}}(N_j/\theta) = A_j(z) C_{\mathrm{reg}}$\quad ($\mathcal{L}_j^{2r-1}=0$)\\[3.5pt]
     $(q\Id+\mathcal{L}_j)^{-1} = \sum_{t=0}^{2r-2}(-1)^t q^{-t-1}\mathcal{L}_j^t$\quad ($q\ge 1$)\\[3.5pt]
     {\tiny Reduces $\partial_z^\alpha C_{\mathrm{reg}}|_{Z_I^\circ}$ rationally to $c_I$, $\log z_m$, $\theta^{-1}$.}};
\end{tikzpicture}
\caption{Geometric mechanisms of the precision and approximation oracles. Panel~(a): the Transversality Lemma (Lemma~\ref{lem:transversality}) inside the smooth $H$-torsor $E \to S$, where Mumford--Tate surjectivity forces $T_p W + T_p \Gamma = T_p E$ and yields the finite algebraic precision witness of Section~\ref{sec:witness} tested at a single algebraic base sample $x_* \in S(k_0)$. Panel~(b): boundary-touching unipotent SNC polydisk $|z_j| \le R_j$ with $j$-th box factor $[-r_j, r_j]^2$ of $B_\kappa = \prod_j [-r_j, r_j]^2$, positive clearance margin $\underline{\delta}_j$, two-arc stereographic Cauchy circle $|\zeta_j| = \rho_j$, overlapping rotated half-plane sectors $V_{\kappa,\sigma}$ (Section~\ref{sec:hardt}), and the nilpotent Euler--Sylvester finite Neumann inverse (Proposition~\ref{prop:euler-sylvester}).}
\label{fig:transversality-cauchy}
\end{figure}

\subsection{Unipotent SNC charts and realification}\label{sec:snc-charts}

Let $\VV$ be a path-geometric system in the sense of \cite[Definitions~6.4--6.7]{ZP} over a smooth quasi-projective algebraic variety $S$ defined over $k$, presented by a valid finite record as in \cite[\S\S6.3, 7.3]{ZP}. Following \cite[\S6.2]{ZP}, pass to a connected finite \'etale cover $\widetilde{S} \to S$ over $k$ trivializing the Betti local system modulo $4$; by \cite[Lemma~6.3]{ZP}, the local monodromy around every boundary component of a smooth projective compactification $\overline{\widetilde{S}}$ with SNC boundary $\partial \widetilde{S}$ is unipotent. Let $d = \dim_{\CC} S$ and let $r = \rank \VV$.

Fix a finite covering of $\overline{\widetilde{S}}$ by algebraic \'etale coordinate charts $\varphi_\kappa \colon U_\kappa \to \AAsp^d$ over $k$ such that on $U_\kappa$:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item The boundary $\partial \widetilde{S} \cap U_\kappa$ is cut out by $z_1 \cdots z_s = 0$ ($0 \le s \le d$) in the \'etale coordinates $z = (z_1, \dots, z_d)$.
\item The Deligne canonical extension $\VVbun_{\mathrm{can}}$ of the algebraic vector bundle with regular singular connection $(\VVbun, \nabla)$ is trivialized by an algebraic frame $e_1^{\mathrm{can}}, \dots, e_r^{\mathrm{can}}$ over $U_\kappa$ (inverting finitely many nonvanishing denominators on $U_\kappa$), in which the connection takes the logarithmic form
\[
\nabla \;=\; d - \sum_{j=1}^s A_j(z)\,\frac{dz_j}{z_j} - \sum_{l=s+1}^d A_l(z)\,dz_l,
\]
where each $A_j(z), A_l(z) \in \Mat_r(\OO(U_\kappa))$ is algebraic over $k$ and regular on $U_\kappa$.
\item There exist positive rational radii $0 < r_j < \rho_j < R_j$ with $\sqrt{2}\,r_j < \rho_j$ (for example $\rho_j = 2 r_j$ and $R_j = 3 r_j$) such that the analytic inverse chart $\varphi_\kappa^{-1}$ extends holomorphically across the closed polydisk $\overline{\Delta}(\mathbf{0}, \mathbf{R}) = \{z \in \CC^d : |z_j| \le R_j\}$.
\end{enumerate}

On open angular sectors of the punctured polydisk $\Delta^*(\mathbf{0}, \mathbf{R}) = \{z \in \Delta(\mathbf{0}, \mathbf{R}) : z_1 \cdots z_s \neq 0\}$ with recorded angular margins inside slightly larger sectors \cite[\S6.2]{ZP}, choose holomorphic branches of $\log z_1, \dots, \log z_s$ and a flat Betti lattice basis of $\VV_B$. Let $c(z) \in \GL_r(\CC)$ denote the Betti-to-de~Rham comparison matrix in these frames, so that flat sections satisfy
\begin{equation}\label{eq:flat-pde}
z_j \frac{\partial c}{\partial z_j} \;=\; A_j(z) c \quad (1 \le j \le s),
\qquad
\frac{\partial c}{\partial z_l} \;=\; A_l(z) c \quad (s < l \le d).
\end{equation}
Let positive analytic continuation around $z_j = 0$ send $c \mapsto c \exp(N_j)$, where $N_1, \dots, N_s \in \Mat_r(\QQ)$ are pairwise commuting nilpotent matrices. By \cite[(6.1)]{ZP}, the regularized comparison matrix
\begin{equation}\label{eq:creg}
C_{\mathrm{reg}}(z) \;:=\; c(z) \exp\!\left( - \sum_{j=1}^s \frac{\log z_j}{\theta} N_j \right)
\end{equation}
is single-valued and extends holomorphically and invertibly across the entire closed polydisk $\overline{\Delta}(\mathbf{0}, \mathbf{R})$; in particular, its matrix inverse $C_{\mathrm{reg}}(z)^{-1}$ is also holomorphic on $\overline{\Delta}(\mathbf{0}, \mathbf{R})$. Because $N_1, \dots, N_s$ are commuting nilpotent $r \times r$ matrices, they are simultaneously strictly upper triangular over $\CC$ by Engel's theorem; hence every product of $r$ or more matrices drawn from $\{N_1, \dots, N_s\}$ vanishes, and $\exp\bigl(\pm \sum_{j=1}^s \frac{\log z_j}{\theta} N_j\bigr)$ is a polynomial of total degree at most $r - 1$ in the ratios $(\log z_j)/\theta$.

To place the real and imaginary parts of $C_{\mathrm{reg}}$ and $C_{\mathrm{reg}}^{-1}$ on real boxes into $\SSfam_{\mathrm{per}}$ (or $\SSfam$), write each complex coordinate as $z_j = u_j + i v_j$ with $(u_j, v_j) \in [-r_j, r_j]^2$. Since $|u_j + i v_j| \le \sqrt{2}\,r_j < \rho_j < R_j$, the maps $(u, v) \mapsto C_{\mathrm{reg}}(u + iv)$ and $(u, v) \mapsto C_{\mathrm{reg}}(u + iv)^{-1}$ are real-analytic on an open neighborhood of the compact rational box $B_\kappa := \prod_{j=1}^d [-r_j, r_j]^2 \subset \RR^{2d}$. Whenever $U_\kappa$ is defined over $k_0$ and we restrict to a real slice $v_j = 0$, the same applies on $\prod_{j=1}^d [-r_j, r_j] \subset \RR^d$. Its complexification replaces $u_j, v_j$ by independent complex variables $U_j, V_j$, setting $z_j = U_j + i V_j$ and $\bar{z}_j = U_j - i V_j$: this pairs the system $\VV$ at $z$ with its complex-conjugate PG system $\overline{\VV}$ at $\bar{z}$ on $U_\kappa \times \overline{U}_\kappa$, with SNC boundary $\prod_{j=1}^s z_j \bar{z}_j = 0$. On the paired conjugate chart, positive orientation around $\bar{z}_j = 0$ reverses the original loop orientation around $z_j = 0$, so the conjugate nilpotent monodromy logarithm in corresponding Betti bases is $N_j^{\mathrm{conj}} = -N_j$; this is consistent with $\bar{\theta} = -\theta$, since $\frac{\log \bar{z}_j}{\theta} N_j^{\mathrm{conj}} = \frac{\overline{\log z_j}}{\theta}(-N_j) = \frac{\overline{\log z_j}}{-\bar{\theta}}(-N_j) = \overline{\bigl(\frac{\log z_j}{\theta} N_j\bigr)}$ (with unbarred $\theta$ on the left). On the real locus $(u, v) \in B_\kappa$, the realified entries $\Re C_{\mathrm{reg}}$, $\Im C_{\mathrm{reg}}$, $\Re C_{\mathrm{reg}}^{-1}$, and $\Im C_{\mathrm{reg}}^{-1}$ are $k$-linear combinations of the entries of $C_{\mathrm{reg}}(z)$, $\overline{C}_{\mathrm{reg}}(\bar{z})$, and their inverses, and a divisor coordinate $z_j$ vanishes at a real point $(u, v)$ if and only if $u_j = v_j = 0$, which is equivalent on the complexification to $z_j = \bar{z}_j = 0$.

For any supplied off-center box, nonsquare box, or fixed rational coordinate slice $B$ of Definition~\ref{def:charts}, replace $\sqrt{2}\,r_j$ throughout the contour estimates of Section~\ref{sec:cauchy-oracle} by $b_j^* := \max_{z \in B} |z_j|$ (computed at the finitely many corners of $B$), and choose rational radii $\rho_j$ strictly between $b_j^*$ and $R_j$ together with a positive rational margin $\underline{\delta}_j \in \QQ_{>0}$ satisfying $\underline{\delta}_j < \rho_j - b_j^*$; translation to Miller's centered box and restriction to a slice are performed only in the real input coordinates. The real Kummer $\log$ and $\arctan$ charts in $\SSfam_{\mathrm{per}}$ may be treated directly: on $[1/4, 4]$ and $[-1, 1]$ respectively, they have computable interval enclosures by real integration, explicit rational positive-order derivatives, and path-geometric comparison descriptions by $\log x$ and $(2i)^{-1}\log\bigl((1+ix)/(1-ix)\bigr)$ with the branch through $x = 0$ for the latter, using the extension through endpoint collision in \cite[\S10.1]{ZP} (in particular, $\arctan$ on $[-1, 1]$ does not require a centered complex disk of radius exceeding $1$).

\subsection{The Euler--Sylvester PDE and finite Neumann recursion on boundary strata}\label{sec:euler-sylvester}

Fix a subset $I \subseteq \{1, \dots, s\}$ of vanishing boundary indices, and let
\[
Z_I \;:=\; \{z \in U_\kappa : z_j = 0 \text{ for all } j \in I\},
\qquad
Z_I^\circ \;:=\; Z_I \setminus \bigcup_{m \in \{1, \dots, s\} \setminus I} \{z_m = 0\}.
\]
Note that $Z_I^\circ$ is a smooth algebraic variety over $k$ of dimension $d - |I|$, and $Z_\emptyset^\circ = U_\kappa \setminus \partial \widetilde{S}$. On the selected analytic polydisk $\overline{\Delta}(\mathbf{0}, \mathbf{R}) \subset U_\kappa(\CC)$ (where the single holomorphic determination $C_{\mathrm{reg}}$ is defined), let $z'$ denote the lifted point of the algebraic stratum $Z_I^\circ$ (represented in affine coordinates of $U_\kappa$ with the chart localizations included). Define the partial regularized (iterated tangential limit) comparison matrix on $Z_I^\circ \cap \overline{\Delta}(\mathbf{0}, \mathbf{R})$ by removing only the logarithms of the vanishing coordinates $j \in I$:
\begin{equation}\label{eq:cI}
c_I(z') \;:=\; \lim_{z_I \to 0} c(z) \exp\!\left( - \sum_{j \in I} \frac{\log z_j}{\theta} N_j \right)
\qquad \bigl(z' \in Z_I^\circ \cap \overline{\Delta}(\mathbf{0}, \mathbf{R})\bigr).
\end{equation}
Because $N_1, \dots, N_s$ commute, comparing \eqref{eq:creg} and \eqref{eq:cI} gives on $Z_I^\circ \cap \overline{\Delta}(\mathbf{0}, \mathbf{R})$ the exact factorization
\begin{equation}\label{eq:creg-cI}
C_{\mathrm{reg}}\big|_{Z_I^\circ}(z') \;=\; c_I(z') \cdot \exp\!\left( - \sum_{m \in \{1, \dots, s\} \setminus I} \frac{\log z_m}{\theta} N_m \right).
\end{equation}
As noted in Section~\ref{sec:snc-charts}, the exponential factor in \eqref{eq:creg-cI} is a polynomial of total degree at most $r - 1$ in the ratios $(\log z_m)/\theta$ ($m \in \{1, \dots, s\} \setminus I$), with rational coefficients. By \cite[Theorem~10.4]{ZP}, the iterated tangential limit $c_I(z')$ is the marked comparison matrix of a path-geometric system on $Z_I^\circ$, and each $\log z_m$ ($m \in \{1, \dots, s\} \setminus I$) is an entry of the path-geometric Kummer system on $Z_I^\circ$ in the chosen sector branch \cite[\S10.1]{ZP}.

\begin{proposition}[Euler--Sylvester normal-derivative recursion]\label{prop:euler-sylvester}
On the analytic polydisk $\overline{\Delta}(\mathbf{0}, \mathbf{R}) \subset U_\kappa(\CC)$, the holomorphic regularized matrix $C_{\mathrm{reg}}(z)$ satisfies the system of partial differential equations
\begin{equation}\label{eq:euler-sylvester}
z_j \frac{\partial C_{\mathrm{reg}}}{\partial z_j} + C_{\mathrm{reg}} \frac{N_j}{\theta} \;=\; A_j(z) C_{\mathrm{reg}} \quad (1 \le j \le s),
\qquad
\frac{\partial C_{\mathrm{reg}}}{\partial z_l} \;=\; A_l(z) C_{\mathrm{reg}} \quad (s < l \le d).
\end{equation}
For every subset $I \subseteq \{1, \dots, s\}$ and every multi-index $\alpha = (\alpha_1, \dots, \alpha_d) \in \NN^d$, both $\partial_z^\alpha C_{\mathrm{reg}}|_{Z_I^\circ}$ and $\partial_z^\alpha (C_{\mathrm{reg}}^{-1})|_{Z_I^\circ}$ are explicitly computable regular functions on $Z_I^\circ$ (equivalently, rational functions over $k$ of the affine coordinates of the lifted point $z' \in Z_I^\circ$ on the algebraic \'etale chart $U_\kappa$, with denominators dividing powers of $\prod_{m \in \{1, \dots, s\} \setminus I} z_m$ and the chart and connection localizations on $U_\kappa$) together with the entries of $c_I(z')$ and $c_I(z')^{-1}$, the Kummer logarithms $\log z_m$ ($m \in \{1, \dots, s\} \setminus I$), and $\theta^{-1}$.
\end{proposition}

\begin{proof}
Substitute $c(z) = C_{\mathrm{reg}}(z) \exp\bigl(\sum_{a=1}^s \frac{\log z_a}{\theta} N_a\bigr)$ into \eqref{eq:flat-pde}. Since the matrices $N_a$ commute, we have $z_j \partial_{z_j} \exp\bigl(\sum_a \frac{\log z_a}{\theta} N_a\bigr) = \exp\bigl(\sum_a \frac{\log z_a}{\theta} N_a\bigr) \frac{N_j}{\theta}$ for $1 \le j \le s$ and $\partial_{z_l} \exp\bigl(\sum_a \frac{\log z_a}{\theta} N_a\bigr) = 0$ for $s < l \le d$. Canceling the invertible matrix $\exp\bigl(\sum_a \frac{\log z_a}{\theta} N_a\bigr)$ on the right yields \eqref{eq:euler-sylvester}.

Evaluating the $j$-th equation of \eqref{eq:euler-sylvester} on $Z_I$ for any $j \in I$ kills $z_j \partial_{z_j} C_{\mathrm{reg}}$ and gives
\[
A_j\big|_{Z_I} \;=\; \bigl(C_{\mathrm{reg}}\big|_{Z_I}\bigr) \frac{N_j}{\theta} \bigl(C_{\mathrm{reg}}\big|_{Z_I}\bigr)^{-1}.
\]
Because $C_{\mathrm{reg}}$ is invertible on $U_\kappa$ and $N_j^r = 0$, the matrix $A_j|_{Z_I}$ is nilpotent of index at most $r$ at every point of $Z_I$. Define the $\OO(Z_I)[\theta^{-1}]$-linear Sylvester operator on $\Mat_r(\OO(Z_I)[\theta^{-1}])$ by
\[
\mathcal{L}_j(X) \;:=\; X \frac{N_j}{\theta} - A_j\big|_{Z_I} X.
\]
Since left multiplication by $A_j|_{Z_I}$ commutes with right multiplication by $N_j/\theta$, the binomial theorem yields
\[
\mathcal{L}_j^{2r-1}(X) \;=\; \sum_{p=0}^{2r-1} \binom{2r-1}{p} (-1)^p \bigl(A_j\big|_{Z_I}\bigr)^p X \left(\frac{N_j}{\theta}\right)^{2r-1-p} \;=\; 0,
\]
because every summand satisfies either $p \ge r$ or $2r - 1 - p \ge r$. Consequently, for every positive integer $q \ge 1$, the operator $q \Id + \mathcal{L}_j$ is invertible over $\OO(Z_I)[\theta^{-1}]$ with explicit finite Neumann-series inverse
\begin{equation}\label{eq:neumann}
(q \Id + \mathcal{L}_j)^{-1}(Y) \;=\; \sum_{t=0}^{2r-2} \frac{(-1)^t}{q^{t+1}} \mathcal{L}_j^t(Y).
\end{equation}

We induct on $|\alpha| = \alpha_1 + \dots + \alpha_d$ to express $\partial_z^\alpha C_{\mathrm{reg}}|_{Z_I^\circ}$.

\emph{Base case $|\alpha| = 0$:} Equation~\eqref{eq:creg-cI} directly expresses $C_{\mathrm{reg}}|_{Z_I^\circ}$ as a polynomial in $c_I(z')$, $\theta^{-1}$, and $\log z_m$ ($m \in \{1, \dots, s\} \setminus I$).

\emph{Normal step ($\alpha_j \ge 1$ for some $j \in I$):} Apply $\partial_z^\alpha$ to the $j$-th equation of \eqref{eq:euler-sylvester}. By the Leibniz rule,
\[
\partial_z^\alpha\!\left(z_j \frac{\partial C_{\mathrm{reg}}}{\partial z_j}\right) \;=\; z_j \partial_z^{\alpha + e_j} C_{\mathrm{reg}} + \alpha_j \partial_z^\alpha C_{\mathrm{reg}},
\]
and restricting to $Z_I^\circ$ (where $z_j = 0$) gives
\[
\bigl(\alpha_j \Id + \mathcal{L}_j\bigr)\bigl(\partial_z^\alpha C_{\mathrm{reg}}\big|_{Z_I^\circ}\bigr) \;=\; \sum_{\substack{0 \le \gamma \le \alpha \\ \gamma \neq \alpha}} \binom{\alpha}{\gamma} \bigl(\partial_z^{\alpha - \gamma} A_j\big|_{Z_I^\circ}\bigr) \bigl(\partial_z^\gamma C_{\mathrm{reg}}\big|_{Z_I^\circ}\bigr).
\]
Because $\varphi_\kappa \colon U_\kappa \to \AAsp^d$ is \'etale, the coordinate derivations $\partial_{z_l}$ lift uniquely to regular derivations preserving the localized coordinate ring $\OO(U_\kappa)$, so every connection jet $\partial_z^{\alpha - \gamma} A_j|_{Z_I^\circ}$ lies in $\OO(Z_I^\circ)$. Every term on the right-hand side has $|\gamma| < |\alpha|$ and is already expressed in the claimed form by the induction hypothesis. Applying the finite Neumann inverse \eqref{eq:neumann} with $q = \alpha_j \ge 1$ determines $\partial_z^\alpha C_{\mathrm{reg}}|_{Z_I^\circ}$ explicitly without introducing any new nonconstant denominators.

\emph{Tangential step ($\alpha_j = 0$ for all $j \in I$):} Write $\alpha = \beta + e_m$ with $m \notin I$. On $Z_I^\circ$, rewriting \eqref{eq:euler-sylvester} gives
\[
\partial_{z_m} C_{\mathrm{reg}}\big|_{Z_I^\circ} \;=\;
\begin{cases}
z_m^{-1} \bigl(A_m|_{Z_I^\circ} C_{\mathrm{reg}}|_{Z_I^\circ} - C_{\mathrm{reg}}|_{Z_I^\circ} (N_m/\theta)\bigr), & m \in \{1, \dots, s\} \setminus I, \\
A_m|_{Z_I^\circ} C_{\mathrm{reg}}|_{Z_I^\circ}, & s < m \le d.
\end{cases}
\]
Applying $\partial_z^\beta$ (which differentiates only along $Z_I^\circ$) and invoking the Leibniz rule expresses $\partial_z^\alpha C_{\mathrm{reg}}|_{Z_I^\circ}$ rationally in terms of lower-order tangential derivatives of $C_{\mathrm{reg}}|_{Z_I^\circ}$, the algebraic jets of $A_m|_{Z_I^\circ}$, $z_m^{-1}$, $N_m$, and $\theta^{-1}$. This completes the induction for $C_{\mathrm{reg}}$.

Finally, for $C_{\mathrm{reg}}^{-1}$, inverting \eqref{eq:creg-cI} yields $C_{\mathrm{reg}}|_{Z_I^\circ}^{-1} = \exp\bigl(+\sum_{m \in \{1, \dots, s\} \setminus I} \frac{\log z_m}{\theta} N_m\bigr) c_I(z')^{-1}$, and repeated differentiation of the identity $C_{\mathrm{reg}} C_{\mathrm{reg}}^{-1} = I_r$ (starting from $\partial_{z_l}(C_{\mathrm{reg}}^{-1}) = -C_{\mathrm{reg}}^{-1} (\partial_{z_l} C_{\mathrm{reg}}) C_{\mathrm{reg}}^{-1}$) expresses every $\partial_z^\alpha (C_{\mathrm{reg}}^{-1})|_{Z_I^\circ}$ polynomially in $C_{\mathrm{reg}}|_{Z_I^\circ}^{-1}$ and the derivatives $\partial_z^\gamma C_{\mathrm{reg}}|_{Z_I^\circ}$ ($\gamma \le \alpha$).
\end{proof}

\begin{corollary}[Verification of the chart interface for Section~\ref{sec:precision}]\label{cor:chart-interface}
For every valid chart $U_\kappa$ with compact rational box (or rational coordinate slice) $B \subset \RR^{2d}$ satisfying $b_j^* := \max_{(u,v)\in B} \sqrt{u_j^2 + v_j^2} < \rho_j < R_j$ (checked rationally at box corners via $u_j^2 + v_j^2 < (\rho_j - \underline{\delta}_j)^2$) and every pattern $I \subseteq \{1, \dots, s\}$ of vanishing boundary coordinates, the realified entries of $C_{\mathrm{reg}}(u + iv)$ and $C_{\mathrm{reg}}(u + iv)^{-1}$ together with all of their partial derivatives with respect to $(u, v)$ satisfy every hypothesis of the local chart interface in Section~\ref{sec:local-charts} on $Z_I^\circ$.
\end{corollary}

\begin{proof}
On the real box $B_\kappa$, for any real multi-index $\alpha = (\alpha', \alpha'') \in \NN^d \times \NN^d$ in $(u, v)$, the real partial derivatives of $\Re C_{\mathrm{reg}}$, $\Im C_{\mathrm{reg}}$, $\Re C_{\mathrm{reg}}^{-1}$, and $\Im C_{\mathrm{reg}}^{-1}$ are real and imaginary parts of $i^{|\alpha''|} \partial_z^{\alpha' + \alpha''} C_{\mathrm{reg}}(u + iv)$ and $i^{|\alpha''|} \partial_z^{\alpha' + \alpha''} (C_{\mathrm{reg}}^{-1})(u + iv)$. Applying Proposition~\ref{prop:euler-sylvester} to both $C_{\mathrm{reg}}(z)$ and its conjugate $\overline{C}_{\mathrm{reg}}(\bar{z})$ (with $N_j^{\mathrm{conj}} = -N_j$) on $Z_I^\circ \times \overline{Z}_I^\circ$ expresses every such derivative as a computable rational function over $k$ of the lifted algebraic chart point $(z', \bar{z}') \in Z_I^\circ \times \overline{Z}_I^\circ$ (permitted by the algebraic coordinate lifts of Section~\ref{sec:local-charts}), the joint comparison $(c_I, \overline{c}_I, \mathrm{Kum}(z_m), \overline{\mathrm{Kum}}(\bar{z}_m), \theta)$ ($m \in \{1, \dots, s\} \setminus I$), its inverse frames, and $\theta^{-1}$. On $Z_I^\circ$, the tangential connection for $c_I$ is regular and effectively given by
\[
\partial_{z_m} c_I \;=\; z_m^{-1} A_m|_{Z_I^\circ} c_I \quad (m \in \{1, \dots, s\} \setminus I),
\qquad
\partial_{z_l} c_I \;=\; A_l|_{Z_I^\circ} c_I \quad (s < l \le d),
\]
and the Kummer blocks satisfy $\partial_{z_m} \log z_m = z_m^{-1}$. The semialgebraic covering of $B_\kappa$ by patterns $I$ of vanishing $(u_j, v_j)$ and open angular sectors for the remaining nonzero coordinates $(u_m, v_m)$ is finite and effectively enumerable over $k_0$. On any compact subbox inside $Z_I^\circ$ bounded away from the remaining divisors $z_m = 0$ ($m \notin I$), the certified $C^\infty$ approximation oracle of Theorem~\ref{thm:approx} together with \eqref{eq:creg-cI} and the regular tangential connection supplies arbitrarily sharp interval enclosures for $c_I$, $c_I^{-1}$, and their first derivatives on sufficiently small boxes using algebraic chart lifts. Finally, joint polynomial equality over $k$ at real algebraic samples in $Z_I^\circ$ is decidable by Proposition~\ref{prop:sample-eq} together with Theorem~\ref{thm:approx}.
\end{proof}

\subsection{Cauchy-circle integral representation and certified \texorpdfstring{$C^\infty$}{C-infinity} approximation oracle}\label{sec:cauchy-oracle}

We now construct the certified $C^\infty$ approximation oracle \cite[Definition~11.1]{Mil10} for every valid restricted regularized chart $C_{\mathrm{reg}}$ and its holomorphic inverse $C_{\mathrm{reg}}^{-1}$ on $B_\kappa$, uniformly across interior and boundary points alike, without requiring any algorithmic construction of nearby-cycle presentations.

\begin{theorem}[Certified $C^\infty$ approximation oracle]\label{thm:approx}
Given a valid finite record \cite[\S\S6.3, 7.3]{ZP} of a PG system $\VV$, a regularized chart $U_\kappa$ with compact rational box (or rational coordinate slice) $B \subset \RR^{2d}$ and Cauchy radii $b_j^* < \rho_j < R_j$ (in particular $B_\kappa = \prod_{j=1}^d [-r_j, r_j]^2$ with $\sqrt{2}\,r_j < \rho_j < R_j$, verified rationally at box corners via $u_j^2 + v_j^2 < (\rho_j - \underline{\delta}_j)^2$), a multi-index $\alpha \in \NN^{2d}$, a compact rational subbox $Q \subseteq B$, and a rational precision $\varepsilon > 0$, there is an effective algorithm that computes a finite rational box subdivision $Q = \bigcup_a Q_a$ and, on each piece $Q_a$, rational box enclosures of width at most $\varepsilon$ containing $\partial_{(u,v)}^\alpha \Re C_{\mathrm{reg}}(Q_a)$, $\partial_{(u,v)}^\alpha \Im C_{\mathrm{reg}}(Q_a)$, $\partial_{(u,v)}^\alpha \Re C_{\mathrm{reg}}^{-1}(Q_a)$, and $\partial_{(u,v)}^\alpha \Im C_{\mathrm{reg}}^{-1}(Q_a)$. In particular, the approximation oracle of \cite[Definition~11.1]{Mil10} (semideciding strict containment of the derivative image in any open rational interval $I$) is computable for every finite collection $\SSfam$ of valid restricted period charts (and for $\SSfam_{\mathrm{per}}$), and at every algebraic sample $z'_* \in Z_I^\circ(k)$ inside $B$, the iterated tangential limit $c_I(z'_*)$ and its inverse are computable to arbitrary prescribed accuracy $2^{-N}$.
\end{theorem}

\begin{proof}
When $d = 0$, the box $B_\kappa$ is a single point and \cite[\S17.2]{ZP} directly approximates the constant comparison matrix and its inverse to arbitrary accuracy $2^{-N}$. Assume now $d \ge 1$, and let $\TT_{\boldsymbol{\rho}} := \{\zeta \in \CC^d : |\zeta_j| = \rho_j \text{ for } 1 \le j \le d\}$ be the distinguished boundary torus of the polydisk $\Delta(\mathbf{0}, \boldsymbol{\rho})$. Because $\rho_j > \sqrt{2}\,r_j > 0$ for every $j$, the entire compact torus $\TT_{\boldsymbol{\rho}}$ lies strictly inside the smooth interior $\widetilde{S}(\CC) = \overline{\widetilde{S}}(\CC) \setminus \partial \widetilde{S}(\CC)$, at uniform positive distance from the boundary divisor $z_1 \cdots z_s = 0$.

\emph{Step~1: Uniform certified approximation of $C_{\mathrm{reg}}$ and $C_{\mathrm{reg}}^{-1}$ on $\TT_{\boldsymbol{\rho}}$.} Partition each circle $\{|\zeta_j| = \rho_j\}$ into two disjoint (except at endpoints) counterclockwise algebraic half-circle arcs with exact rational endpoints $t \in [-1, 1]$ using the rational stereographic parametrizations
\[
\gamma_{j, 0}(t) \;:=\; \rho_j \frac{1 - t^2 + 2it}{1 + t^2},
\qquad
\gamma_{j, 1}(t) \;:=\; -\gamma_{j, 0}(t) \;=\; \rho_j \frac{t^2 - 1 - 2it}{1 + t^2},
\qquad t \in [-1, 1].
\]
As $t$ runs from $-1$ to $1$, $\gamma_{j, 0}(t)$ traverses the right half-circle $\Re \zeta_j \ge 0$ counterclockwise with argument $2\arctan(t) \in [-\pi/2, \pi/2]$ (inside the open slit plane $(-\pi, \pi)$), and $\gamma_{j, 1}(t)$ traverses the left half-circle $\Re \zeta_j \le 0$ counterclockwise with argument $\pi + 2\arctan(t) \in [\pi/2, 3\pi/2]$ (inside the open slit plane $(0, 2\pi)$). Taking products over $1 \le j \le d$ partitions $\TT_{\boldsymbol{\rho}}$ (up to a boundary set of measure zero) into $2^d$ compact semialgebraic patches $\Gamma_{\boldsymbol{\nu}} \colon [-1, 1]^d \to \TT_{\boldsymbol{\rho}}$ ($\boldsymbol{\nu} \in \{0, 1\}^d$) whose centers $\zeta_{\boldsymbol{\nu}} = \Gamma_{\boldsymbol{\nu}}(0) \in \widetilde{S}(k)$ have algebraic lifts to $U_\kappa(k)$ (since $\varphi_\kappa$ is \'etale over $k$).

On each patch $\Gamma_{\boldsymbol{\nu}}$, continue the marked comparison $c(\zeta)$ and the sector logarithms $\log \zeta_j$ jointly along the same counterclockwise homotopy class from the original marked sector to $\zeta_{\boldsymbol{\nu}}$, so that monodromies cancel identically in \eqref{eq:creg} and the product $C_{\mathrm{reg}}(\zeta) = c(\zeta)\exp\bigl(-\sum_{j=1}^s \frac{\log \zeta_j}{\theta} N_j\bigr)$ agrees identically with the single-valued global regularized matrix $C_{\mathrm{reg}}$ on every patch. The procedure of \cite[\S17.2]{ZP} computes the complex matrix $c(\zeta_{\boldsymbol{\nu}})$ at the algebraic basepoint $\zeta_{\boldsymbol{\nu}}$ to any prescribed rational accuracy $\delta > 0$: one approximates the anchor comparisons along finite chains of semialgebraic segments, integrates the recorded algebraic differential forms against the recorded semialgebraic dual cycles on the generating fibers via certified Riemann sums to approximate the inverse comparison, certifies a positive lower bound on the determinant modulus once at the basepoint, and transports the resulting computable complex matrix along a finite chain of semialgebraic paths to $\zeta_{\boldsymbol{\nu}}$. No matrix inversion is performed over a varying parameter inside a subsequent integral.

From $\zeta_{\boldsymbol{\nu}}$ to an arbitrary point $\zeta = \Gamma_{\boldsymbol{\nu}}(t)$ ($t \in [-1, 1]^d$), connect $0$ to $t$ by the straight radial segment $\tau \mapsto \Gamma_{\boldsymbol{\nu}}(\tau t)$ ($\tau \in [0, 1]$). Pulling back the regular algebraic connection \eqref{eq:flat-pde} along the inverse \'etale chart $\varphi_\kappa^{-1}$ gives an analytic linear ODE $\partial_\tau Y(\tau, t) = \mathcal{B}_{\mathrm{ode}}(\tau, t) Y(\tau, t)$ with $Y(0, t) = I_r$, where the entries of $\mathcal{B}_{\mathrm{ode}}(\tau, t)$ are Nash (semialgebraic analytic) functions of $(\tau, t)$ defined by explicit polynomial equations over $k$ on $[0, 1] \times [-1, 1]^d$ with nonvanishing Jacobian. Real quantifier elimination applied to the semialgebraic graph of $\mathcal{B}_{\mathrm{ode}}$ computes an explicit rational upper bound $b \ge \sup \|\mathcal{B}_{\mathrm{ode}}(\tau, t)\|$ together with explicit Lipschitz bounds for $\mathcal{B}_{\mathrm{ode}}$ and its derivatives in $(\tau, t)$ (and certified interval evaluations of $\mathcal{B}_{\mathrm{ode}}$ on any subbox). Choosing $m$ large enough that both $m + 2 \ge 2b$ and $2 b^{m+1} / (m+1)!$ is strictly smaller than the target tolerance bounds the Picard iterated-integral tail uniformly by $2 b^{m+1} / (m+1)!$ \cite[\S17.2]{ZP}; certified Riemann sums evaluate the remaining finitely many iterated integrals uniformly on $[-1, 1]^d$. Multiplying by the certified approximation to $c(\zeta_{\boldsymbol{\nu}})$ yields a uniform rational approximation to $c(\Gamma_{\boldsymbol{\nu}}(t))$ on $[-1, 1]^d$.

On each half-circle arc $\gamma_{j, \nu}([-1, 1])$, the continued branch $\log \zeta_j = \log \rho_j + i(\nu \pi + 2\arctan t) + 2\pi i \ell_{j, \nu}$ (with fixed winding integer $\ell_{j, \nu} \in \ZZ$ matching the joint continuation from the original marked sector) varies smoothly inside its open slit plane and is computed uniformly to arbitrary accuracy by certified power series or Riemann sums for $\int du/u$ and $\int du/(1+u^2)$ (with $\theta = 2\pi i$ computed to arbitrary accuracy via Machin's series). Multiplying by the degree-$\le (r-1)$ polynomial $\exp\bigl(-\sum_{j=1}^s \frac{\log \zeta_j}{\theta} N_j\bigr)$ gives a piecewise-constant/polynomial rational approximation $\widehat{C}_{\mathrm{reg}}(\zeta)$ on $\TT_{\boldsymbol{\rho}}$ satisfying $\sup_{\zeta \in \TT_{\boldsymbol{\rho}}} \|C_{\mathrm{reg}}(\zeta) - \widehat{C}_{\mathrm{reg}}(\zeta)\| < \eta$ for any prescribed $\eta > 0$, together with an explicit computable rational upper bound $M_0 \ge \sup_{\zeta \in \TT_{\boldsymbol{\rho}}} \|C_{\mathrm{reg}}(\zeta)\|$.

Because $C_{\mathrm{reg}}$ is invertible everywhere on the compact torus $\TT_{\boldsymbol{\rho}}$, we have $\inf_{\zeta \in \TT_{\boldsymbol{\rho}}} |\det C_{\mathrm{reg}}(\zeta)| > 0$. By subdividing $[-1, 1]^d$ and refining $\eta$ using the computable Lipschitz bound on $C_{\mathrm{reg}}$ along $\TT_{\boldsymbol{\rho}}$, the algorithm certifies in finite time an explicit rational lower bound $|\det C_{\mathrm{reg}}(\zeta)| \ge \delta_0 > 0$ uniformly on $\TT_{\boldsymbol{\rho}}$. Applying the adjugate formula $C_{\mathrm{reg}}(\zeta)^{-1} = (\det C_{\mathrm{reg}}(\zeta))^{-1} \adj(C_{\mathrm{reg}}(\zeta))$ then immediately produces a uniform certified rational approximation $\widehat{C}_{\mathrm{reg}}^{-1}(\zeta)$ to the holomorphic inverse $C_{\mathrm{reg}}^{-1}$ on $\TT_{\boldsymbol{\rho}}$ to any prescribed accuracy $\eta > 0$, together with an explicit computable rational upper bound $M_0' \ge \sup_{\zeta \in \TT_{\boldsymbol{\rho}}} \|C_{\mathrm{reg}}(\zeta)^{-1}\|$.

\emph{Step~2: Cauchy integral formula and finite subdivision enclosures.} Let $F(z)$ denote either $C_{\mathrm{reg}}(z)$ or $C_{\mathrm{reg}}(z)^{-1}$, with rational contour bound $M_F \in \{M_0, M_0'\}$. For any complex multi-index $\beta = (\beta_1, \dots, \beta_d) \in \NN^d$ and any $z = u + iv$ with $(u, v) \in B_\kappa$, Cauchy's integral formula on the polydisk $\Delta(\mathbf{0}, \boldsymbol{\rho})$ gives
\begin{equation}\label{eq:cauchy}
\partial_z^\beta F(z) \;=\; \frac{\beta!}{(2\pi i)^d} \int_{\TT_{\boldsymbol{\rho}}} \frac{F(\zeta)}{\prod_{j=1}^d (\zeta_j - z_j)^{\beta_j + 1}} \, d\zeta_1 \cdots d\zeta_d.
\end{equation}
Choose positive rational margins $\underline{\delta}_j \in \QQ_{>0}$ satisfying both $0 < \underline{\delta}_j < \rho_j$ and $2 r_j^2 < (\rho_j - \underline{\delta}_j)^2$ (equivalently $0 < \underline{\delta}_j < \rho_j - \sqrt{2}\,r_j$; for a general box or slice $B$ of Definition~\ref{def:charts}, choose $0 < \underline{\delta}_j < \rho_j - b_j^*$ as in Section~\ref{sec:snc-charts}); then $|\zeta_j - z_j| \ge \underline{\delta}_j > 0$ uniformly on $\TT_{\boldsymbol{\rho}} \times B_\kappa$, so the denominator is bounded strictly away from zero. Replacing $F$ by its certified contour approximation changes \eqref{eq:cauchy} by at most $\eta \, \beta! \prod_{j=1}^d \rho_j / \underline{\delta}_j^{\beta_j + 1}$, and the integrand of \eqref{eq:cauchy} has explicit computable derivatives in both $\zeta$ and $z$, so certified Riemann sums over the $2^d$ disjoint patches $\Gamma_{\boldsymbol{\nu}}$ evaluate $\partial_z^\beta F(z_0)$ at any rational point $z_0 \in B_\kappa$ to arbitrary prescribed accuracy. Applying Cauchy's bound to $\partial_z^{\beta + e_l} F$ gives an explicit rational Lipschitz overestimate
\[
L_{\mathrm{Lip}} \;:=\; 1 + M_F \, \beta! \sum_{l=1}^d \frac{\beta_l + 1}{\underline{\delta}_l} \prod_{j=1}^d \frac{\rho_j}{\underline{\delta}_j^{\beta_j + 1}} \;\in\; \QQ_{\ge 1}
\]
for $\partial_z^\beta F$ on $B_\kappa$.

For any real multi-index $\alpha = (\alpha', \alpha'') \in \NN^d \times \NN^d$ in $(u, v)$, holomorphicity of $F(u + iv)$ gives $\partial_u^{\alpha'} \partial_v^{\alpha''} F(u + iv) = i^{|\alpha''|} \partial_z^{\alpha' + \alpha''} F(u + iv)$, and real/imaginary parts commute with real differentiation. Given any compact rational subbox $Q \subseteq B_\kappa$ (including degenerate or singleton boxes) and rational $\varepsilon > 0$, choose $n \in \NN$ so that $h := 2^{-n}$ satisfies $4 L_{\mathrm{Lip}} h \le \varepsilon$, and subdivide $Q$ into finitely many rational subboxes $Q_a$ each of Euclidean diameter at most $h$. Approximating $\partial_{(u,v)}^\alpha \Re F$ and $\partial_{(u,v)}^\alpha \Im F$ at the rational center of each $Q_a$ to within $L_{\mathrm{Lip}} h$ and taking the closed interval of half-width $2 L_{\mathrm{Lip}} h$ around that rational approximation produces a certified rational box enclosure on each $Q_a$ of width $4 L_{\mathrm{Lip}} h \le \varepsilon$ (since the variation over $Q_a$ is at most $L_{\mathrm{Lip}} h$ and the center approximation error is at most $L_{\mathrm{Lip}} h$).

To implement the approximation oracle \cite[Definition~11.1]{Mil10} for a compact rational subbox $Q \subseteq B_\kappa$ and an open rational interval $I$, run this subdivision enclosure procedure for $\varepsilon = 2^{-1}, 2^{-2}, \dots$ and halt as soon as every subbox enclosure lies strictly inside $I$. By compactness of $Q$ and continuity of the derivative, this procedure semidecides strict containment in $I$ (halting if and only if the true image of $Q$ lies in $I$, as required in Section~\ref{sec:precision-problem}; full two-sided decision follows afterward from Theorem~\ref{thm:restricted}).

Finally, at any algebraic sample $z'_* \in Z_I^\circ(k)$ inside $B_\kappa$, evaluating \eqref{eq:cauchy} with $\beta = 0$ at $z = (0_I, z'_*)$ computes both $C_{\mathrm{reg}}(0_I, z'_*)$ and $C_{\mathrm{reg}}(0_I, z'_*)^{-1}$ to arbitrary certified accuracy, and multiplying by the finite polynomials $\exp\bigl(\pm \sum_{m \in \{1, \dots, s\} \setminus I} \frac{\log z'_{*,m}}{\theta} N_m\bigr)$ via \eqref{eq:creg-cI} computes $c_I(z'_*)$ and $c_I(z'_*)^{-1}$ to accuracy $2^{-N}$ for every $N \ge 1$.
\end{proof}

Combining Theorem~\ref{thm:precision}, Corollary~\ref{cor:chart-interface}, Proposition~\ref{prop:sample-eq}, Theorem~\ref{thm:approx}, and \cite[Theorems~16.1, 16.2, and~16.5]{Mil10} (where \cite[Theorem~16.5]{Mil10} supplies o-minimality, polynomial boundedness, field of definable exponents $\QQ$, and $C^\infty$-uniformization) completes the proof of Theorem~\ref{thm:restricted} (the singleton-decidability, comparison, and rational-bisection approximation of definable constants follow immediately from decidability of $\mathrm{Th}(\RR_{\SSfam})$).

\section{Global Exponentiation, Parametric Semialgebraic Integrals, and Effective Model Completeness}\label{sec:exp-kz}

\subsection{Adjoining full exponentiation \texorpdfstring{(proof of Theorem~\ref{thm:exp})}{(proof of Theorem 1.4)}}\label{sec:exp-transfer}

Include a marked real logarithm on $[1/4, 4]$ in the restricted list $\SSfam$ (translating the interval to center it at zero). This is the path entry of the Kummer comparison, continued through $1$ with both endpoint symbols as in \cite[\S10.1]{ZP}. Thus restricted exponential on $[-1, 1]$ is definable without parameters by inversion (since $e^{-1} > 1/4$ and $e < 4$). The restricted expansion $\RR_{\SSfam}$ is polynomially bounded and o-minimal with field of exponents $\QQ$ (\cite[Theorem~16.5]{Mil10}, and as a reduct of the globally subanalytic structure $\RR_{\mathrm{an}}$), and its complete theory $T = \mathrm{Th}(\RR_{\SSfam})$ is decidable by Theorem~\ref{thm:restricted}.

For the formulation of van den Dries and Speissegger \cite[Theorem~B]{vDS00} (summarized in Remark~\ref{rem:inputs}(6); see also E.~Kaplan \cite[\S1.3]{Kap23} for the explicit statement and growth threshold), one may require a language in which $T$ has quantifier elimination and a universal axiomatization. Here is an effective such choice. Add relation symbols for all parameter-free formulas with free variables, and function symbols for all parameter-free definable total functions, indexing functions by graph formulas whose existence and uniqueness sentences belong to $T$. This indexing is effective by decidability of $T$. Every formula translates effectively back to the original language and is therefore equivalent to an atomic relation in the new language, yielding effective quantifier elimination. The expanded theory $T^{\mathrm{Sk}}$ also has a universal axiomatization: by definable choice in o-minimal expansions of ordered fields, for each relation with a nonempty fiber a parameter-free definable selector exists, extended by zero on empty fibers. Thus any substructure of a model is elementary by the Tarski--Vaught witness criterion; equivalently, one can enumerate the universal consequences and apply the substructure preservation theorem.

By \cite[Theorem~B]{vDS00}, the theory with unrestricted exponential is o-minimal and is completely axiomatized over $T^{\mathrm{Sk}}$ by an order-preserving isomorphism $\exp \colon (R, +, 0) \to (R_{>0}, \cdot, 1)$ agreeing with the restricted exponential on $[-1, 1]$, the growth scheme
\[
x \ge n^2 \;\Longrightarrow\; \exp(x) \ge x^n \qquad (n = 1, 2, \dots),
\]
and compatibility with definable powers (which for rational powers follows from the group law and uniqueness of positive roots). If a logarithm symbol is named, take the inverse on positive elements and zero elsewhere. These are recursive schemes over the decidable theory $T^{\mathrm{Sk}}$, so proof search for either a sentence or its negation decides the theory, including in the original language with full exponential. Quantifier elimination in the expanded definitional language with $\exp$ and $\log$ is effective: enumerate quantifier-free formulas and decide the universally closed equivalences to the input. Decidability descends immediately to reducts with effective translation. Exponential boundedness follows from inclusion in $\RR_{\mathrm{an}, \exp}$ \cite{DMM94}. This proves Theorem~\ref{thm:exp}. \qed

\subsection{Global parametric semialgebraic integrals and first-order translation into \texorpdfstring{$\RR_{\mathrm{per}, \exp}$ (proof of Theorem~\ref{thm:kz})}{R\_per,exp (proof of Theorem 1.5)}}\label{sec:global-kz}

We now prove that every parametric semialgebraic integral relation $I_\Phi(\mathbf{a}, y)$---with variable real parameters $\mathbf{a} \in \RR^m$, possibly unbounded integration domains $D_\Phi(\mathbf{a}) \subset \RR^n$, and the absolute convergence predicate built in---is effectively first-order definable without parameters in $\RR_{\mathrm{per}, \exp}$.

\subsubsection*{Hypograph reduction and parametric embedded SNC stratification}

Let $\Phi = (m, n; \DD, \FF)$ be a parametric semialgebraic integral template defined over $k_0 = \overline{\QQ} \cap \RR$, where $\DD \subset \RR^m_{\mathbf{a}} \times \RR^n_{\mathbf{x}}$ and $\FF \subset \RR^m_{\mathbf{a}} \times \RR^n_{\mathbf{x}} \times \RR_t$ are $k_0$-semialgebraic sets. The predicate that $\FF_{\mathbf{a}}$ is the graph of a single-valued total function $f(\mathbf{a}, \cdot)$ on $D(\mathbf{a}) = \DD_{\mathbf{a}}$,
\[
\chi_{\mathrm{fn}}(\mathbf{a}) \;\equiv\; \forall \mathbf{x} \in \RR^n \Bigl( (\mathbf{a}, \mathbf{x}) \in \DD \longrightarrow \exists t \in \RR\;\bigl( (\mathbf{a}, \mathbf{x}, t) \in \FF \land \forall t' \in \RR\,((\mathbf{a}, \mathbf{x}, t') \in \FF \to t' = t)\bigr)\Bigr),
\]
is first-order semialgebraic over $k_0$ and admits effective quantifier elimination \cite{BCR98}. Splitting $f = f_+ - f_-$ with $f_\pm = \max(\pm f, 0)$, the integral $\int_{D(\mathbf{a})} f(\mathbf{a}, \mathbf{x})\,d\mathbf{x}$ converges absolutely if and only if both $\int_{D(\mathbf{a})} f_+(\mathbf{a}, \mathbf{x})\,d\mathbf{x} < \infty$ and $\int_{D(\mathbf{a})} f_-(\mathbf{a}, \mathbf{x})\,d\mathbf{x} < \infty$, in which case $\int_{D(\mathbf{a})} f = \int_{D(\mathbf{a})} f_+ - \int_{D(\mathbf{a})} f_-$.

By Tonelli's theorem, each nonnegative integral $\int_{D(\mathbf{a})} f_\pm(\mathbf{a}, \mathbf{x})\,d\mathbf{x}$ equals the $(n+1)$-dimensional Lebesgue measure of the strict hypograph
\[
\mathcal{H}_\pm(\mathbf{a}) \;:=\; \bigl\{(\mathbf{x}, t) \in \RR^{n+1} : (\mathbf{a}, \mathbf{x}) \in \DD,\; \exists u \in \RR\,((\mathbf{a}, \mathbf{x}, \pm u) \in \FF \land 0 < t < u)\bigr\}.
\]
Let $G(\mathbf{a}) := \interior_{\RR^{n+1}}(\mathcal{H}_\pm(\mathbf{a}))$ be the open interior of $\mathcal{H}_\pm(\mathbf{a})$. Because the topological boundary $\partial \mathcal{H}_\pm(\mathbf{a})$ is a semialgebraic set of dimension at most $n$, it has $(n+1)$-dimensional Lebesgue measure zero, so $\Vol_{n+1}(\mathcal{H}_\pm(\mathbf{a})) = \Vol_{n+1}(G(\mathbf{a}))$ identically (including $+\infty$). By Tarski quantifier elimination, the family $G(\mathbf{a})$ is effectively $k_0$-semialgebraic. It therefore suffices to show that for every $k_0$-semialgebraic family of open sets $G(\mathbf{a}) \subset \RR^{r_0}$ ($r_0 = n + 1$, with $\mathbf{a} \in \RR^m$), the convergence set $\{\mathbf{a} \in \RR^m : \Vol_{r_0}(G(\mathbf{a})) < \infty\}$ is effectively $k_0$-semialgebraic and the volume graph $\{(\mathbf{a}, y) : \Vol_{r_0}(G(\mathbf{a})) = y < \infty\}$ is effectively first-order definable in $\RR_{\mathrm{per}, \exp}$.

Embed $\RR^{r_0} \hookrightarrow \PP^{r_0}(\RR)$ via $\mathbf{y} = (y_1, \dots, y_{r_0}) \mapsto [1 : y_1 : \dots : y_{r_0}]$, with hyperplane at infinity $H_\infty = \{Z_0 = 0\}$. The Euclidean volume form $\omega_0 = dy_1 \wedge \dots \wedge dy_{r_0}$ extends to a rational $r_0$-form on $\PP^{r_0}$ regular on $\AAsp^{r_0}$ with a pole of order $r_0 + 1$ along $H_\infty$. Let $P_1(\mathbf{a}, \mathbf{y}), \dots, P_L(\mathbf{a}, \mathbf{y}) \in k_0[\mathbf{a}, \mathbf{y}]$ be all polynomials appearing in a quantifier-free presentation of $G(\mathbf{a})$. Before homogenizing, partition $\AAsp^m$ into finitely many locally closed $k_0$-subvarieties according to the exact subset $J \subseteq \{1, \dots, L\}$ of indices $\ell$ for which $P_\ell(\mathbf{a}, \mathbf{y}) \equiv 0$ identically as a polynomial in $\mathbf{y}$ (cut out by the vanishing of all $\mathbf{y}$-coefficients of $P_\ell$, and the nonvanishing of at least one $\mathbf{y}$-coefficient for $\ell \notin J$). On the piece indexed by $J$, substitute the sign $0$ for every $P_\ell$ ($\ell \in J$) in the Boolean definition of $G(\mathbf{a})$, discard those polynomials from the test list, and homogenize only the remaining nonzero polynomials $P_\ell(\mathbf{a}, \mathbf{y})$ ($\ell \notin J$) together with $Z_0$, forming the proper reduced boundary divisor $\mathcal{B}_J(\mathbf{a}) := V\bigl(Z_0 \prod_{\ell \notin J} P_\ell^{\mathrm{hom}}(\mathbf{a}, Z)\bigr)_{\mathrm{red}} \subsetneq \PP^{r_0}$. Dropping any piece where $G(\mathbf{a})$ reduces identically to the empty set (recording its zero graph $y = 0$ on that piece first), every remaining fiber divisor $\mathcal{B}_J(\mathbf{a})$ is a proper hypersurface of $\PP^{r_0}$. More generally, on each algebraic stratum $S_\lambda$ below, the semialgebraic locus $\{\mathbf{a} \in S_\lambda(\RR) : G(\mathbf{a}) = \emptyset\}$ is effectively separated by real quantifier elimination and assigned the zero graph $y = 0$, before processing the remaining nonempty open fibers.

\begin{lemma}[Constructive SNC stratification and exact convergence predicate]\label{lem:snc-strat}
There is an effective finite partition $\AAsp^m = \bigsqcup_{\lambda=1}^\Lambda S_\lambda$ into smooth locally closed affine irreducible $k_0$-subvarieties $S_\lambda$ (dropping strata with $S_\lambda(\RR) = \emptyset$ and strata where $G(\mathbf{a}) = \emptyset$ identically on $S_\lambda(\RR)$) such that over each stratum $S_\lambda$:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item Every test polynomial in the reduced Boolean definition of $G(\mathbf{a})$ on $S_\lambda$ is not identically zero on any fiber, defining a proper hypersurface $\mathcal{B}_\lambda \subsetneq \PP^{r_0}_{S_\lambda}$ containing $H_\infty$.
\item There is an explicitly computed projective birational modification $\pi_\lambda \colon \overline{X}_\lambda \to \PP^{r_0}_{S_\lambda}$ over $S_\lambda$, whose structure morphism $f_\lambda \colon \overline{X}_\lambda \to S_\lambda$ is smooth and projective, together with a relative SNC divisor $\widetilde{\mathcal{B}}_\lambda = \bigcup_{j=1}^{c_\lambda} E_{\lambda, j}$ over $S_\lambda$ such that $\pi_\lambda$ is an isomorphism over $\PP^{r_0}_{S_\lambda} \setminus \mathcal{B}_\lambda$ and $\pi_\lambda^{-1}(\mathcal{B}_\lambda)_{\mathrm{red}} = \widetilde{\mathcal{B}}_\lambda$.
\item The pullback relative $r_0$-form $\widetilde{\omega}_\lambda := \pi_\lambda^* \omega_0$ has constant vanishing/pole order $e_{\lambda, j} \in \ZZ$ along each component $E_{\lambda, j}$ over $S_\lambda$.
\item For every $\mathbf{a} \in S_\lambda(\RR)$, writing $\widetilde{G}(\mathbf{a}) := \pi_{\lambda, \mathbf{a}}^{-1}(G(\mathbf{a}) \setminus \mathcal{B}_\lambda(\mathbf{a}))$ and letting $P_{\lambda, \mathbf{a}} := \bigcup_{e_{\lambda, j} < 0} E_{\lambda, j, \mathbf{a}}$ denote the polar divisor of $\widetilde{\omega}_{\lambda, \mathbf{a}}$,
\begin{equation}\label{eq:conv-crit}
\Vol_{r_0}(G(\mathbf{a})) < \infty \quad\Longleftrightarrow\quad \overline{\widetilde{G}(\mathbf{a})} \cap P_{\lambda, \mathbf{a}}(\RR) \;=\; \emptyset,
\end{equation}
where the closure is taken in the compact real manifold $\overline{X}_{\lambda, \mathbf{a}}(\RR)$. Consequently, the convergent locus $S_\lambda^{\mathrm{conv}} := \{\mathbf{a} \in S_\lambda(\RR) : \Vol_{r_0}(G(\mathbf{a})) < \infty\}$ is an effectively computable $k_0$-semialgebraic subset of $S_\lambda(\RR)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Begin with the finite partition by identically vanishing test polynomials $J \subseteq \{1, \dots, L\}$ above, and refine by effective Noetherian induction on closed $k_0$-subschemes $T$ of each piece. Decompose $T_{\mathrm{red}}$ into $k_0$-irreducible components, and choose pairwise disjoint dense smooth affine opens $S$ in the components (removing any intersections with other components so all chosen opens $S$ are disjoint). Always retain the full closed complement $T \setminus \bigcup S$ for the next recursion step (so that real points lying exclusively in the singular locus of $T$, such as the origin on $V(a^2 + b^2)$, are never dropped); among the selected smooth affine opens $S$, discard from further processing only those opens $S$ themselves satisfying $S(\RR) = \emptyset$ (checked by real quantifier elimination), while still recursing on their closed complement inside $T$. For each remaining smooth affine open $S$ with $S(\RR) \neq \emptyset$, work over the function field $K = k_0(S)$. Over $K$, apply algorithmic canonical embedded resolution of singularities \cite{BM97,Vil89} to the proper pair $(\PP^{r_0}_K, \mathcal{B}_K)$, yielding a finite sequence of blowups at smooth centers over $K$ whose composite $\pi_K \colon \overline{X}_K \to \PP^{r_0}_K$ has SNC total transform $\widetilde{\mathcal{B}}_K = \bigcup_{j=1}^c E_j$. Compute the integer pole/zero orders $e_j = \ord_{E_j}(\pi_K^* \omega_0)$ algebraically over $K$. Clearing denominators of all blowup centers, transition charts, Jacobian minors, and SNC transversality conditions defines an explicit nonempty affine Zariski-open $S_\lambda \subseteq S$ over which the modification $\pi_\lambda$, the smooth projective morphism $f_\lambda \colon \overline{X}_\lambda \to S_\lambda$, the relative SNC divisor $\widetilde{\mathcal{B}}_\lambda$, the polar ideal, and the orders $e_j$ spread flatly and smoothly. Recurse on the strictly smaller closed complement $T \setminus \bigcup S_\lambda$ (including the complements of any discarded opens with empty real locus); termination follows from Noetherianity of $k_0[\mathbf{a}]$.

For \eqref{eq:conv-crit}, fix $\mathbf{a} \in S_\lambda(\RR)$. Since $G(\mathbf{a})$ is open and defined by sign conditions on the non-identically-zero polynomials cutting out $\mathcal{B}_\lambda(\mathbf{a})$, every defining polynomial has constant nonzero sign on each connected component of $\PP^{r_0}(\RR) \setminus \mathcal{B}_\lambda(\mathbf{a})(\RR)$, so $\widetilde{G}(\mathbf{a})$ is a union of connected components of $\overline{X}_{\lambda, \mathbf{a}}(\RR) \setminus \widetilde{\mathcal{B}}_{\lambda, \mathbf{a}}(\RR)$ and $\Vol_{r_0}(G(\mathbf{a})) = \int_{\widetilde{G}(\mathbf{a})} |\widetilde{\omega}_{\lambda, \mathbf{a}}|$. If $\overline{\widetilde{G}(\mathbf{a})} \cap P_{\lambda, \mathbf{a}}(\RR) = \emptyset$, then $\widetilde{\omega}_{\lambda, \mathbf{a}}$ is smooth on a compact neighborhood of $\overline{\widetilde{G}(\mathbf{a})}$, whence the integral is finite. Conversely, if there is a point $q \in \overline{\widetilde{G}(\mathbf{a})} \cap E_{\lambda, j_0, \mathbf{a}}(\RR)$ with $e_{\lambda, j_0} \le -1$, choose local real-analytic coordinates $(w_1, \dots, w_{r_0})$ on $\overline{X}_{\lambda, \mathbf{a}}(\RR)$ centered at $q$ in which $\widetilde{\mathcal{B}}_{\lambda, \mathbf{a}} = \{w_1 \cdots w_p = 0\}$ ($1 \le p \le r_0$, with $w_1 = 0$ cutting out $E_{\lambda, j_0, \mathbf{a}}$) and $\widetilde{\omega}_{\lambda, \mathbf{a}} = g(w) \prod_{l=1}^p w_l^{e_l}\,dw_1 \wedge \dots \wedge dw_{r_0}$ with $g(0) \neq 0$ and $e_1 \le -1$. Because $\widetilde{G}(\mathbf{a})$ is a union of open chambers off $\widetilde{\mathcal{B}}_{\lambda, \mathbf{a}}(\RR)$ whose closure contains $q$, it contains at least one full open orthant $\prod_{l=1}^p (\varepsilon_l w_l \in (0, \delta)) \times (-\delta, \delta)^{r_0 - p}$ on which $|g(w)| \ge c_0 > 0$. Since $e_1 \le -1$, we have $\int_0^\delta w_1^{e_1}\,dw_1 = +\infty$, forcing $\int_{\widetilde{G}(\mathbf{a})} |\widetilde{\omega}_{\lambda, \mathbf{a}}| = +\infty$. Finally, because $\overline{\widetilde{G}(\mathbf{a})}$ and $P_{\lambda, \mathbf{a}}(\RR)$ are uniformly $k_0$-semialgebraic over $S_\lambda(\RR)$, Tarski quantifier elimination computes a quantifier-free $k_0$-semialgebraic description of $S_\lambda^{\mathrm{conv}}$.
\end{proof}

\subsubsection*{Polar removal and smooth affine circle-collapse suspension}

Fix a smooth affine stratum $S_\lambda$ from Lemma~\ref{lem:snc-strat} and a projective embedding $\overline{X}_\lambda \hookrightarrow \PP^N_{S_\lambda}$ over $S_\lambda$ (shrinking $S_\lambda$ to an affine open and recursing on its complement if needed so that the polar subscheme $P_\lambda = \bigcup_{e_{\lambda, j} < 0} E_{\lambda, j}$ is cut out globally on $\overline{X}_\lambda$ by homogeneous polynomials $g_1(\mathbf{a}, Z), \dots, g_t(\mathbf{a}, Z)$ of degrees $d_a \le M_0$ over $\OO(S_\lambda)$, choosing $M_0 \ge 1$ and taking $t = 1$, $g_1 = 1$, $d_1 = 0$ if $P_\lambda = \emptyset$). Define the homogeneous degree-$2M_0$ sum-of-squares polynomial
\begin{equation}\label{eq:sos-polar}
F_\lambda(\mathbf{a}, Z) \;:=\; \sum_{a=1}^t g_a(\mathbf{a}, Z)^2 \left(\sum_{i=0}^N Z_i^2\right)^{M_0 - d_a}.
\end{equation}
For every real parameter $\mathbf{a} \in S_\lambda(\RR)$ and every real point $Z \in \overline{X}_{\lambda, \mathbf{a}}(\RR)$, one has $F_\lambda(\mathbf{a}, Z) = 0$ if and only if $g_1(\mathbf{a}, Z) = \dots = g_t(\mathbf{a}, Z) = 0$, i.e., $Z \in P_{\lambda, \mathbf{a}}(\RR)$ (and $F_\lambda(\mathbf{a}, Z) > 0$ everywhere on $\overline{X}_{\lambda, \mathbf{a}}(\RR)$ when $P_\lambda = \emptyset$). In particular, since $S_\lambda(\RR) \neq \emptyset$ and $P_{\lambda, \mathbf{a}} \subsetneq \overline{X}_{\lambda, \mathbf{a}}$, $F_\lambda$ is not identically zero on the generic fiber; shrinking $S_\lambda$ to an affine open and recursing ensures $F_\lambda$ is not identically zero on any geometric fiber $\overline{X}_{\lambda, \mathbf{a}}$. Let $Y_\lambda := \{F_\lambda = 0\} \cap \overline{X}_\lambda$ and define
\[
X_\lambda \;:=\; \overline{X}_\lambda \setminus Y_\lambda \longrightarrow S_\lambda,
\qquad
D_\lambda \;:=\; \widetilde{\mathcal{B}}_\lambda \cap X_\lambda \;=\; \bigcup_{j=1}^{c'} D_{\lambda, j}.
\]
Because $Y_\lambda$ is an ample relative Cartier divisor containing $P_\lambda$, the family $X_\lambda \to S_\lambda$ is smooth affine of relative dimension $r_0$, the relative $r_0$-form $\widetilde{\omega}_\lambda$ is everywhere regular on $X_\lambda / S_\lambda$, the divisor $D_\lambda = \bigcup_{j=1}^{c'} D_{\lambda, j}$ is relative strict SNC on $X_\lambda / S_\lambda$, and for every $\mathbf{a} \in S_\lambda^{\mathrm{conv}}$ the compact closure $\overline{\widetilde{G}(\mathbf{a})}$ lies entirely inside $X_{\lambda, \mathbf{a}}(\RR)$.

For each $1 \le j \le c'$, let $\mathcal{M}_j := \OO_{X_\lambda}(D_{\lambda, j})$ and let $s_j \in H^0(X_\lambda, \mathcal{M}_j)$ be its canonical section vanishing to order $1$ on $D_{\lambda, j}$. Since $X_\lambda$ is affine over $k_0$, each invertible sheaf $\mathcal{M}_j^\vee$ is globally generated by finitely many sections $w_{j, 1}, \dots, w_{j, L_j} \in H^0(X_\lambda, \mathcal{M}_j^\vee)$ with no common zeros on $X_\lambda$. Following the line-bundle suspension construction \cite[Lemma~4.1]{LL26}, define the closed subscheme $R_\lambda$ of the affine vector bundle $\bigoplus_{j=1}^{c'} (\AAsp^1_{u_j} \oplus \mathcal{M}_j) \to X_\lambda$ by
\begin{equation}\label{eq:suspension}
R_\lambda \;:=\; \bigl\{(x, u_1, \dots, u_{c'}, v_1, \dots, v_{c'}) : u_j \in \AAsp^1,\; v_j \in \mathcal{M}_j|_x,\; u_j v_j = s_j(x) \text{ for } 1 \le j \le c'\bigr\},
\end{equation}
with suspension projection $p_\lambda \colon R_\lambda \to X_\lambda$ and composite structure morphism $g_\lambda \colon R_\lambda \to S_\lambda$ (Figure~\ref{fig:suspension-isotopy}(a)).

\begin{figure}[!t]
\centering
\begin{tikzpicture}[x=1cm, y=1cm, >=Stealth, font=\small]
  \colorlet{baseFill}{black!6}
  \colorlet{chFill}{green!20}
  \colorlet{chDark}{green!45!black}
  \colorlet{suspFill}{blue!13}
  \colorlet{suspDraw}{blue!65!black}
  \colorlet{poleCol}{red!72!black}
  \colorlet{exclFill}{red!14}
  \colorlet{cutFill}{orange!16}
  \colorlet{cutDraw}{orange!75!black}
  \colorlet{frameGray}{black!40}

  \node[anchor=west, font=\bfseries\small] at (0.0, 12.18)
    {(a) Smooth Affine Circle-Collapse Suspension $R_\lambda \to X_\lambda$ (Proposition~\ref{prop:suspension}, \S\ref{sec:global-kz})};

  \draw[rounded corners=3.5pt, draw=frameGray, line width=0.55pt]
    (0.0, 6.66) rectangle (16.20, 11.90);

  \fill[baseFill]
    (0.35, 6.82) -- (10.05, 6.82) -- (10.58, 8.06) -- (0.88, 8.06) -- cycle;
  \draw[black!70, line width=0.65pt]
    (0.35, 6.82) -- (10.05, 6.82) -- (10.58, 8.06) -- (0.88, 8.06) -- cycle;
  \node[font=\tiny] at (5.68, 7.03) {$X_{\lambda,\mathbf{a}}(\RR) = \overline{X}_{\lambda,\mathbf{a}}(\RR) \setminus Y_{\lambda,\mathbf{a}}(\RR)$};

  \fill[exclFill] (1.72, 7.52) ellipse (0.46 and 0.21);
  \fill[pattern=north east lines, pattern color=poleCol!40] (1.72, 7.52) ellipse (0.46 and 0.21);
  \draw[poleCol, line width=0.8pt] (1.72, 7.52) ellipse (0.46 and 0.21);
  \node[font=\scriptsize\bfseries, text=poleCol, anchor=south]
    at (1.72, 8.32) {Excised polar $Y_\lambda$};
  \draw[poleCol, line width=0.65pt, ->] (1.72, 8.32) -- (1.72, 7.77);

  \fill[chFill, draw=chDark, line width=0.95pt]
    (3.50, 7.36) -- (8.70, 7.36) -- (9.02, 7.88) -- (3.82, 7.88) -- cycle;
  \node[font=\scriptsize\bfseries, text=chDark] at (6.26, 7.62) {Real chamber $\widetilde{G}(\mathbf{a})$};

  \draw[poleCol, line width=1.15pt] (3.44, 7.30) -- (3.88, 7.94);
  \draw[poleCol, line width=1.15pt] (8.64, 7.30) -- (9.08, 7.94);
  \node[font=\tiny\bfseries, text=poleCol, anchor=east] at (3.12, 7.03) {$D_{\lambda,j}\;(s_j=0)$};
  \draw[poleCol, line width=0.55pt, ->] (3.10, 7.11) -- (3.46, 7.34);
  \node[font=\tiny\bfseries, text=poleCol, anchor=west] at (7.96, 7.03) {$D_{\lambda,j'}\;(s_{j'}=0)$};
  \draw[poleCol, line width=0.55pt, ->] (8.52, 7.14) -- (8.68, 7.34);

  \draw[dashed, black!45, line width=0.55pt] (3.62, 9.96) -- (3.62, 7.62);
  \draw[dashed, black!45, line width=0.55pt] (8.88, 9.96) -- (8.88, 7.62);
  \draw[black!65, line width=0.7pt, ->] (6.25, 8.76) -- (6.25, 7.96);
  \node[font=\scriptsize, anchor=west] at (6.34, 8.38) {$p_\lambda$};

  \fill[suspFill]
    (3.62, 9.96) .. controls (4.30, 11.24) and (8.20, 11.24) .. (8.88, 9.96)
    .. controls (8.20, 8.68) and (4.30, 8.68) .. (3.62, 9.96) -- cycle;
  \draw[suspDraw, line width=1.3pt]
    (3.62, 9.96) .. controls (4.30, 11.24) and (8.20, 11.24) .. (8.88, 9.96)
    .. controls (8.20, 8.68) and (4.30, 8.68) .. (3.62, 9.96);

  \foreach \cx/\ry in {4.32/0.58, 6.25/0.96, 8.18/0.58} {
    \draw[suspDraw, line width=0.75pt, dashed] (\cx, 9.96+\ry) arc[start angle=90, end angle=270, x radius=0.17, y radius=\ry];
    \draw[suspDraw, line width=0.95pt] (\cx, 9.96-\ry) arc[start angle=-90, end angle=90, x radius=0.17, y radius=\ry];
  }
  \draw[suspDraw, line width=1.1pt, ->] (6.42, 10.02) -- (6.42, 10.22);
  \node[font=\tiny, text=suspDraw, fill=white, fill opacity=0.90, text opacity=1, inner sep=0.7pt, scale=0.94, anchor=west]
    at (6.50, 10.22) {$\vartheta_j \in [0,2\pi)$};

  \draw[chDark, line width=0.8pt, <->] (6.25, 9.96) -- (6.25, 10.92);
  \node[font=\tiny\bfseries, text=chDark, fill=white, fill opacity=0.92, text opacity=1, inner sep=0.7pt, scale=0.94, anchor=east]
    at (6.00, 10.42) {$|u_j|=\|s_j\|_j^{1/2}$};

  \fill[poleCol] (3.62, 9.96) circle (2.6pt);
  \fill[poleCol] (8.88, 9.96) circle (2.6pt);
  \node[font=\scriptsize\bfseries, text=poleCol, anchor=east]
    at (3.44, 10.18) {Pinch $u_j, v_j \to 0$};
  \node[font=\tiny, text=poleCol, anchor=east]
    at (3.44, 9.74) {frontier codim $\ge 2$};

  \node[font=\scriptsize\bfseries, text=suspDraw]
    at (6.25, 11.46) {Closed $r$-cycle $\widetilde{\Gamma}(\mathbf{a}) \subset R_{\lambda,\mathbf{a}}(\CC)$ ($\partial \widetilde{\Gamma}=0$)};

  \draw[rounded corners=3pt, draw=black!45, fill=black!3, line width=0.5pt]
    (10.80, 6.84) rectangle (15.96, 11.68);
  \node[anchor=north west, align=left, font=\scriptsize, text width=4.90cm] at (10.96, 11.52)
    {\textbf{Suspension Identity \eqref{eq:suspension}--\eqref{eq:period-vol}:}\\[3pt]
     $R_\lambda:\; u_j v_j = s_j(x)$\quad ($1\le j\le c'$)\\[3pt]
     $\Omega_\lambda = p_\lambda^*\widetilde{\omega}_\lambda \wedge \bigwedge_{j=1}^{c'} \frac{du_j}{u_j}$\\[1.5pt]
     {\tiny (globally regular on $R_\lambda / S_\lambda$)}\\[4pt]
     Polar-disk closure at $D_{\lambda,j}$:\\[1.5pt]
     $v_j = \varepsilon_j\tilde{\rho}_j(|u_j|^2,y')\,\overline{u_j}$\\[5pt]
     \textbf{Period--Volume Identity:}\\[2pt]
     $\int_{\widetilde{\Gamma}(\mathbf{a})} \Omega_{\lambda,\mathbf{a}} = (2\pi i)^{c'} \Vol_{r_0}(G(\mathbf{a}))$};

  \node[anchor=west, font=\bfseries\small] at (0.0, 6.24)
    {(b) Planar $C^2$ Cutoff Isotopy for Resonant ${}_p F_{p-1}$ \& Polylogs (Props.~\ref{prop:hypergeom}--\ref{prop:polylog})};

  \draw[rounded corners=3.5pt, draw=frameGray, line width=0.55pt]
    (0.0, 0.00) rectangle (16.20, 5.98);

  \node[font=\scriptsize\bfseries, anchor=west] at (0.35, 5.64)
    {Initial Simplex $\Delta_p$ ($t = 0$, Pole $1/z_0 > 1$)};
  \draw[black!75, line width=0.55pt] (0.35, 0.62) rectangle (7.30, 5.38);

  \begin{scope}[shift={(0.35, 0.62)}]
    \clip (0, 0) rectangle (6.95, 4.76);
    \draw[black!28, line width=0.45pt, ->] (0.25, 2.45) -- (6.70, 2.45);

    \fill[cutFill, fill opacity=0.75, draw=cutDraw, dashed, line width=0.6pt] (5.55, 2.45) circle (0.54);
    \fill[cutFill, fill opacity=0.75, draw=cutDraw, dashed, line width=0.6pt] (4.68, 1.52) circle (0.54);
    \fill[cutFill, fill opacity=0.75, draw=cutDraw, dashed, line width=0.6pt] (3.45, 1.38) circle (0.54);
    \fill[cutFill, fill opacity=0.75, draw=cutDraw, dashed, line width=0.6pt] (2.55, 2.25) circle (0.54);

    \draw[poleCol, line width=1.1pt, dashed, ->]
      (5.55, 2.45) .. controls (5.25, 1.55) and (4.20, 1.20) .. (3.45, 1.38)
                   .. controls (2.80, 1.54) and (2.55, 2.00) .. (2.55, 2.82);

    \draw[chDark, line width=1.8pt] (0.90, 2.45) -- (4.10, 2.45);

    \fill[black] (0.90, 2.45) circle (2.5pt);
    \fill[black] (4.10, 2.45) circle (2.5pt);
    \node[font=\scriptsize\bfseries, fill=white, fill opacity=0.92, text opacity=1, inner sep=1pt, anchor=north]
      at (0.90, 2.22) {$0$};
    \node[font=\scriptsize\bfseries, fill=white, fill opacity=0.92, text opacity=1, inner sep=1pt, anchor=south]
      at (4.10, 2.66) {$1$};

    \foreach \sx/\sl in {1.45/$s_p$, 2.02/$\cdots$, 3.30/$s_1$} {
      \fill[chDark] (\sx, 2.45) circle (2.1pt);
      \node[font=\tiny\bfseries, text=chDark, fill=white, fill opacity=0.92, text opacity=1, inner sep=0.9pt, anchor=south]
        at (\sx, 2.62) {\sl};
    }

    \fill[poleCol] (5.55, 2.45) circle (2.6pt);
    \node[font=\scriptsize\bfseries, text=poleCol, anchor=south]
      at (5.55, 3.08) {$1/z_0$};
    \draw[poleCol, line width=0.55pt, ->] (5.55, 3.08) -- (5.55, 2.60);
    \node[font=\tiny, text=poleCol]
      at (4.05, 0.48) {Pole path $1/\gamma(t)$ (avoids $0, 1$)};
    \node[font=\tiny, text=cutDraw]
      at (4.95, 3.84) {$C^2$ cutoff disks $\cap\{0,1\}=\emptyset$};
    \node[font=\tiny, text=chDark]
      at (2.25, 4.24) {Gap truncation: $s_{j-1}-s_j \ge \delta$};
  \end{scope}

  \draw[chDark, line width=1.45pt, ->] (7.44, 3.00) -- (8.74, 3.00);
  \node[font=\tiny\bfseries, text=chDark, align=center, anchor=south] at (8.09, 3.10)
    {$C^2$ isotopy\\[-1pt]fixes $0, 1$};

  \node[font=\scriptsize\bfseries, anchor=west] at (8.90, 5.64)
    {Deformed Simplex ($t = 1$, Pole $1/\gamma(1)$ Passed)};
  \draw[black!75, line width=0.55pt] (8.90, 0.62) rectangle (15.85, 5.38);

  \begin{scope}[shift={(8.90, 0.62)}]
    \clip (0, 0) rectangle (6.95, 4.76);
    \draw[black!28, line width=0.45pt, ->] (0.25, 2.45) -- (6.70, 2.45);
    \draw[black!30, dashed, line width=0.65pt] (0.90, 2.45) -- (4.10, 2.45);

    \draw[chDark, line width=1.9pt]
      (0.90, 2.45) .. controls (1.45, 4.25) and (3.55, 4.25) .. (4.10, 2.45);

    \fill[black] (0.90, 2.45) circle (2.5pt);
    \fill[black] (4.10, 2.45) circle (2.5pt);
    \node[font=\scriptsize\bfseries, fill=white, fill opacity=0.92, text opacity=1, inner sep=1pt, anchor=north]
      at (0.90, 2.22) {$0$};
    \node[font=\scriptsize\bfseries, fill=white, fill opacity=0.92, text opacity=1, inner sep=1pt, anchor=north]
      at (4.10, 2.22) {$1$};

    \fill[chDark] (1.55, 3.45) circle (2.1pt);
    \fill[chDark] (2.50, 3.80) circle (2.1pt);
    \fill[chDark] (3.45, 3.45) circle (2.1pt);
    \node[font=\tiny\bfseries, text=chDark, anchor=south east]
      at (1.48, 3.52) {$\tilde{s}_p$};
    \node[font=\tiny\bfseries, text=chDark, anchor=south]
      at (2.50, 3.92) {$\cdots$};
    \node[font=\tiny\bfseries, text=chDark, anchor=south west]
      at (3.52, 3.52) {$\tilde{s}_1$};

    \fill[exclFill] (2.55, 2.82) circle (0.30);
    \fill[poleCol] (2.55, 2.82) circle (2.6pt);
    \node[font=\tiny\bfseries, text=poleCol, anchor=west]
      at (4.22, 3.12) {$1/\gamma(1)$ (separated)};
    \draw[poleCol, line width=0.65pt, ->] (4.20, 3.08) -- (2.90, 2.85);

    \node[font=\tiny, text=black!85, fill=white, fill opacity=0.94, text opacity=1,
          draw=black!35, rounded corners=2pt, inner sep=2.4pt, align=center]
      at (3.48, 0.72)
      {Side integrals obey $|S_j(\delta)| \le C\delta I_j(\delta)$;\\
       $\int_0^{\delta_0}\!\delta^{-1}\,d\delta = +\infty \;\Longrightarrow\; \liminf_{\delta\downarrow 0}\sum_j |S_j(\delta)| = 0$};
  \end{scope}

  \node[font=\scriptsize] at (8.10, 0.28)
    {Injective ambient isotopy preserves boundary faces ($0, 1, s_j = s_{j-1}$) and lifts rational powers semialgebraically};
\end{tikzpicture}
\caption{Geometric constructions for parametric integrals and analytic continuations. Panel~(a): the smooth affine circle-collapse suspension $R_\lambda \to X_\lambda$ (Proposition~\ref{prop:suspension}), lifting each real open chamber $\widetilde{G}(\mathbf{a})$ outside the excised sum-of-squares polar locus $Y_\lambda$ to a closed $r$-cycle $\widetilde{\Gamma}(\mathbf{a})$ whose $(S^1)^{c'}$ fibers pinch smoothly to codimension $\ge 2$ at the SNC walls $D_{\lambda,j}$. Panel~(b): the piecewise-in-time $C^2$ semialgebraic cutoff isotopy of Propositions~\ref{prop:hypergeom}--\ref{prop:polylog}, with cutoff disks strictly disjoint from $\{0, 1\}$, smoothly deforming the ordered simplex $\Delta_p$ around the moving pole $1/\gamma(t)$.}
\label{fig:suspension-isotopy}
\end{figure}

\begin{proposition}[Smooth affine suspension and closed cycle identity]\label{prop:suspension}
The morphism $g_\lambda \colon R_\lambda \to S_\lambda$ is smooth affine of relative dimension $r := r_0 + c'$. The meromorphic relative top $r$-form
\begin{equation}\label{eq:omega-lambda}
\Omega_\lambda \;:=\; p_\lambda^* \widetilde{\omega}_\lambda \wedge \bigwedge_{j=1}^{c'} \frac{du_j}{u_j}
\end{equation}
extends to an everywhere-regular global algebraic relative $r$-form on $R_\lambda / S_\lambda$. Defining the strictly positive real-algebraic fiber norm $\|v_j\|_j := \bigl(\sum_{\nu=1}^{L_j} |\langle w_{j, \nu}, v_j \rangle|^2\bigr)^{1/2}$ on $\mathcal{M}_j$, the compact semialgebraic closure
\begin{equation}\label{eq:gamma-tilde}
\widetilde{\Gamma}(\mathbf{a}) \;:=\; \overline{\bigl\{(x, u, v) \in R_{\lambda, \mathbf{a}}(\CC) : x \in \widetilde{G}(\mathbf{a}),\; |u_j|^2 = \|s_j(x)\|_j,\; v_j = u_j^{-1} s_j(x) \text{ for } 1 \le j \le c'\bigr\}}
\end{equation}
defines for every $\mathbf{a} \in S_\lambda^{\mathrm{conv}}$ a closed oriented semialgebraic $r$-cycle $[\widetilde{\Gamma}(\mathbf{a})] \in H_r(R_{\lambda, \mathbf{a}}(\CC), \ZZ)$ satisfying
\begin{equation}\label{eq:period-vol}
\int_{\widetilde{\Gamma}(\mathbf{a})} \Omega_{\lambda, \mathbf{a}} \;=\; \theta^{c'} \Vol_{r_0}(G(\mathbf{a})).
\end{equation}
\end{proposition}

\begin{proof}
Since $X_\lambda \to S_\lambda$ is affine, the total space of the vector bundle $\bigoplus_{j=1}^{c'} (\OO_{X_\lambda} \oplus \mathcal{M}_j)$ is affine over $S_\lambda$, so its closed subscheme $R_\lambda$ is affine over $S_\lambda$. Working locally in a trivialization of $\mathcal{M}_1, \dots, \mathcal{M}_{c'}$ where $s_j$ are local defining functions of $D_{\lambda, j}$, the differential of $u_j v_j - s_j = 0$ is $v_j\,du_j + u_j\,dv_j - ds_j$. Every index $j$ with $(u_j, v_j) \neq (0, 0)$ contributes a nonzero derivative in a dedicated fiber coordinate $u_j$ or $v_j$, while for the indices $j$ with $u_j = v_j = 0$ we have $x \in \bigcap D_{\lambda, j}$ where the $ds_j$ are linearly independent over $S_\lambda$ by relative SNC transversality. Hence $g_\lambda \colon R_\lambda \to S_\lambda$ is smooth of relative dimension $r_0 + c' = r$.

Since each $u_j$ is a global coordinate on $\AAsp^1$, the form $\Omega_\lambda$ in \eqref{eq:omega-lambda} is globally defined on $\{u_1 \cdots u_{c'} \neq 0\}$. Near a point where $u_{j_1} = \dots = u_{j_q} = 0$ (and the remaining $u_j$ are nonzero), relative SNC transversality of $D_\lambda$ allows extending local equations $s_{j_1}, \dots, s_{j_q}$ to local relative coordinates on $X_\lambda / S_\lambda$, so $\widetilde{\omega}_\lambda = ds_{j_1} \wedge \dots \wedge ds_{j_q} \wedge \eta$ for a regular $(r_0 - q)$-form $\eta$. Differentiating $u_{j_a} v_{j_a} = s_{j_a}$ yields $ds_{j_a} \wedge \frac{du_{j_a}}{u_{j_a}} = dv_{j_a} \wedge du_{j_a}$, so up to a constant permutation sign, $\Omega_\lambda$ coincides near the point with $\bigwedge_{a=1}^q (dv_{j_a} \wedge du_{j_a}) \wedge \eta \wedge \bigwedge_{j \notin \{j_1, \dots, j_q\}} \frac{du_j}{u_j}$, which is regular. Thus $\Omega_\lambda$ extends to a globally regular algebraic $r$-form on $R_\lambda / S_\lambda$.

Now fix $\mathbf{a} \in S_\lambda^{\mathrm{conv}}$ and let $\widetilde{\Gamma}^\circ(\mathbf{a})$ be the open torus bundle over $\widetilde{G}(\mathbf{a})$ inside \eqref{eq:gamma-tilde}. Orient $\widetilde{G}(\mathbf{a})$ by transporting the standard Euclidean orientation of $G(\mathbf{a}) \setminus \mathcal{B}_\lambda(\mathbf{a}) \subset \RR^{r_0}$ through the diffeomorphism $\pi_{\lambda, \mathbf{a}}$, and orient $\widetilde{\Gamma}^\circ(\mathbf{a})$ as the product of $\widetilde{G}(\mathbf{a})$ with the positively oriented $(S^1)^{c'}$-fibers (parametrized by $\vartheta_j \in [0, 2\pi)$ via $u_j = \|s_j(x)\|_j^{1/2} e^{i\vartheta_j}$). As $x \in \widetilde{G}(\mathbf{a})$ approaches a $q$-fold boundary intersection $\bigcap_{a=1}^q D_{\lambda, j_a, \mathbf{a}}$ ($q \ge 1$), we have $|u_{j_a}| = \|v_{j_a}\|_{j_a} = \|s_{j_a}(x)\|_{j_a}^{1/2} \to 0$, while $|u_j|$ and $\|v_j\|_j$ remain bounded on the compact set $\overline{\widetilde{G}(\mathbf{a})} \subset X_{\lambda, \mathbf{a}}(\RR)$. Hence $\widetilde{\Gamma}(\mathbf{a})$ is compact in $R_{\lambda, \mathbf{a}}(\CC)$, and the frontier $\widetilde{\Gamma}(\mathbf{a}) \setminus \widetilde{\Gamma}^\circ(\mathbf{a})$ is a finite union of semialgebraic strata over $q$-fold faces of $\partial \widetilde{G}(\mathbf{a})$ ($q \ge 1$), each having real dimension at most $(r_0 - q) + (c' - q) = r - 2q \le r - 2$. Choose a semialgebraic triangulation of $\widetilde{\Gamma}(\mathbf{a})$ compatible with the closed frontier $\widetilde{\Gamma}(\mathbf{a}) \setminus \widetilde{\Gamma}^\circ(\mathbf{a})$ \cite[Theorem~9.2.1]{BCR98}. Because the frontier has dimension at most $r - 2$, every $(r-1)$-simplex in the boundary of an oriented $r$-simplex has interior inside the smooth oriented $r$-manifold $\widetilde{\Gamma}^\circ(\mathbf{a})$, where the two adjacent $r$-simplices induce opposite orientations; hence $\partial \widetilde{\Gamma}(\mathbf{a}) = 0$ and $[\widetilde{\Gamma}(\mathbf{a})] \in H_r(R_{\lambda, \mathbf{a}}(\CC), \ZZ)$.

To justify integration cleanly across the boundary collapse, examine any single open orthant chamber of $\widetilde{G}(\mathbf{a})$ near a $q$-fold boundary point $x_0 \in \bigcap_{a=1}^q D_{\lambda, j_a, \mathbf{a}}(\RR)$. In a local real-algebraic trivialization of $\mathcal{M}_{j_1}, \dots, \mathcal{M}_{j_q}$ where $s_{j_1}, \dots, s_{j_q}$ extend to local real coordinates $(s_{j_1}, \dots, s_{j_q}, y')$ on $X_{\lambda, \mathbf{a}}(\RR)$, the norm satisfies $\|s_{j_a}(x)\|_{j_a} = \rho_a(x) |s_{j_a}|$ for a strictly positive real-analytic unit $\rho_a(x) > 0$. On the chosen orthant where $s_{j_a}$ has constant sign $\varepsilon_a \in \{+1, -1\}$, the defining equations $|u_{j_a}|^2 = \rho_a(x) \varepsilon_a s_{j_a}$ and $u_{j_a} v_{j_a} = s_{j_a}$ solve smoothly via the implicit function theorem for $s_{j_a} = \varepsilon_a \tilde{\rho}_a(|u_{j_1}|^2, \dots, |u_{j_q}|^2, y') |u_{j_a}|^2$ and $v_{j_a} = \varepsilon_a \tilde{\rho}_a \overline{u_{j_a}}$ as smooth real-analytic functions of the unconstrained complex polar-disk coordinates $(u_{j_1}, \dots, u_{j_q}) \in \CC^q$ and $y'$. Thus each chamber sheet of $\widetilde{\Gamma}(\mathbf{a})$ closes smoothly as a boundaryless real-analytic manifold across $u_{j_a} = 0$, and distinct sheets intersect only along strata of dimension at most $r - 2$, which have $r$-dimensional measure zero. On the $r_0$-dimensional real chamber $\widetilde{G}(\mathbf{a})$, writing $u_j = \|s_j(x)\|_j^{1/2} e^{i\vartheta_j}$ gives $\frac{du_j}{u_j} = \frac{1}{2} d\log \|s_j(x)\|_j + i\,d\vartheta_j$; because $d\log \|s_j(x)\|_j$ is a real $1$-form on the $r_0$-dimensional real manifold $\widetilde{G}(\mathbf{a})$ and $p_\lambda^* \widetilde{\omega}_{\lambda, \mathbf{a}}$ is already a top $r_0$-form on $\widetilde{G}(\mathbf{a})$, every $\frac{1}{2} d\log \|s_j(x)\|_j$ term wedges to zero on $\widetilde{\Gamma}^\circ(\mathbf{a})$. Integrating over $(S^1)^{c'}$ therefore yields
\[
\int_{\widetilde{\Gamma}(\mathbf{a})} \Omega_{\lambda, \mathbf{a}}
\;=\; \int_{\widetilde{\Gamma}^\circ(\mathbf{a})} p_\lambda^* \widetilde{\omega}_{\lambda, \mathbf{a}} \wedge \bigwedge_{j=1}^{c'} (i\,d\vartheta_j)
\;=\; (2\pi i)^{c'} \int_{\widetilde{G}(\mathbf{a})} \widetilde{\omega}_{\lambda, \mathbf{a}}
\;=\; \theta^{c'} \Vol_{r_0}(G(\mathbf{a})),
\]
proving \eqref{eq:period-vol}.
\end{proof}

\subsubsection*{Effective construction of finite records and unipotent charts}

While the uniform decidability of $\RR_{\SSfam}$ takes finite records of arbitrary additional PG systems as valid input (Section~\ref{sec:precision-problem}), the effective first-order translation of an arbitrary parametric integral template $\Phi$ requires the algorithm itself to construct the finite records \cite[\S\S6.3, 7.3]{ZP}, level-$4$ unipotent covers, canonical logarithmic extensions, and regularized chart data for each smooth affine family $R_\lambda \to S_\lambda$.

\begin{proposition}[Effective PG record and unipotent chart construction for $R_\lambda \to S_\lambda$]\label{prop:pg-record}
For each smooth affine family $g_\lambda \colon R_\lambda \to S_\lambda$ of Proposition~\ref{prop:suspension} over $k_0$, after effectively partitioning $S_\lambda$ into finitely many smooth affine locally closed $k_0$-subvarieties (recursing on closed complements), one can effectively compute:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item A smooth projective compactification $\overline{R}_\lambda \to S_\lambda$ with relative SNC boundary $\partial R_\lambda$ over $S_\lambda$, an explicit finite record \cite[\S\S6.3, 7.3]{ZP} for the untwisted PG system $\VV_\lambda := H^r(R_\lambda / S_\lambda, \QQ)$ of rank $r_\lambda := \rank \VV_\lambda$ (including logarithmic de~Rham frame $e_1^{\mathrm{old}}, \dots, e_{r_\lambda}^{\mathrm{old}}$, Hodge filtration, Gauss--Manin connection, algebraic affine top representatives with exact primitives, torsion-free integral Betti lattice marking via compatible semialgebraic triangulations, weight filtration and graded polarizations from the SNC weight spectral sequence and Hard Lefschetz primitive decomposition, and arithmetic degree/stability bounds), and regular rational functions $q_1, \dots, q_{r_\lambda} \in k_0(S_\lambda)$ expressing $[\Omega_\lambda] = \sum_{a=1}^{r_\lambda} q_a(\mathbf{a}) e_a^{\mathrm{old}}(\mathbf{a})$.
\item A connected finite \'etale level-$4$ cover $\pi_{\mathrm{cov}} \colon \widetilde{S}_\lambda \to S_\lambda$ over $k$, a smooth projective compactification $\overline{\widetilde{S}}_\lambda$ with SNC boundary $\partial \widetilde{S}_\lambda$, a finite covering by \'etale charts $\varphi_\kappa \colon U_\kappa \to \AAsp^d$ with rational radii $\sqrt{2}\,r_j < \rho_j < R_j$ and recorded angular margins whose boxes $B_\kappa$ cover $\overline{\widetilde{S}}_\lambda(\CC)$ by their interiors, the canonical logarithmic extension frames $e_1^{\mathrm{can}}, \dots, e_{r_\lambda}^{\mathrm{can}}$ with nilpotent residues $A_j|_{z_j=0}$ and commuting rational nilpotent logarithms $N_j$, and the algebraic transition matrices $T_\kappa(z) \in \GL_{r_\lambda}(\OO(U_\kappa \setminus \partial \widetilde{S}_\lambda))$ satisfying $e^{\mathrm{old}} = e^{\mathrm{can}} T_\kappa(z)$.
\end{enumerate}
\end{proposition}

The complete constructive proof of Proposition~\ref{prop:pg-record}---covering logarithmic hypercohomology, compatible simplicial triangulations, weight spectral sequences and Lefschetz polarizations, Riemann-existence level-$4$ covers, Deligne canonical extensions, arithmetic mod-$4$ stability bounds, and quantifier-elimination chart certification---is given in Appendix~\ref{app:pg-record}.

\subsubsection*{Hardt triviality, rotated sector logarithms, and first-order definability}\label{sec:hardt}

\begin{theorem}[Effective first-order translation of parametric semialgebraic integrals]\label{thm:translation}
For every parametric semialgebraic integral template $\Phi$, one can effectively construct a first-order formula $\psi_\Phi(\mathbf{a}, y)$ in the language of $\RR_{\mathrm{per}, \exp}$ such that for all $(\mathbf{a}, y) \in \RR^m \times \RR$,
\[
\RR_{\mathrm{per}, \exp} \models \psi_\Phi(\mathbf{a}, y) \quad\Longleftrightarrow\quad I_\Phi(\mathbf{a}, y).
\]
\end{theorem}

\begin{proof}
By Section~\ref{sec:global-kz}, Lemma~\ref{lem:snc-strat}, and Propositions~\ref{prop:suspension}--\ref{prop:pg-record}, it suffices to define the volume graph $\{(\mathbf{a}, y) : \mathbf{a} \in S_\lambda^{\mathrm{conv}},\; y = \Vol_{r_0}(G(\mathbf{a}))\}$ on each smooth affine stratum $S_\lambda$ carrying the untwisted PG system $\VV_\lambda = H^r(R_\lambda / S_\lambda, \QQ)$ and its computed finite covering of unipotent regularized charts $(U_\kappa, B_\kappa)$. If $r_\lambda = \rank \VV_\lambda = 0$, then $[\Omega_{\lambda, \mathbf{a}}] = 0$ and $\Vol_{r_0}(G(\mathbf{a})) = 0$ identically on $S_\lambda^{\mathrm{conv}}$ (interpreting the empty sum below as $0$); assume henceforth $r_\lambda \ge 1$.

Identifying $\CC^d \cong \RR^{2d}$ via $z_j = u_j + i v_j$, every lift of $\mathbf{a} \in S_\lambda^{\mathrm{conv}}$ along $\pi_{\mathrm{cov}} \colon \widetilde{S}_\lambda(\CC) \to S_\lambda(\CC)$ lies in $\widetilde{S}_\lambda(\CC) = \overline{\widetilde{S}}_\lambda(\CC) \setminus \partial \widetilde{S}_\lambda(\CC)$ (note that the lift need not be real even though $\mathbf{a}$ is real). For each chart $U_\kappa$, the punctured box $B_\kappa \cap \{z_1 \cdots z_s \neq 0\}$ is covered completely (all the way down to $z_j \to 0$) by the $4^s$ open half-plane product sectors $V_{\kappa, \sigma} \subset B_\kappa \cap \{z_1 \cdots z_s \neq 0\}$ indexed by $\sigma = (\sigma_1, \dots, \sigma_s) \in \{0, 1, 2, 3\}^s$, where for each $1 \le j \le s$ the rotated coordinate
\[
\tilde{z}_j \;=\; \tilde{u}_j + i \tilde{v}_j \;:=\; i^{-\sigma_j} z_j
\]
satisfies $\tilde{u}_j > 0$ (corresponding respectively to $u_j > 0$, $v_j > 0$, $u_j < 0$, $v_j < 0$; Figure~\ref{fig:transversality-cauchy}(b)). Each $V_{\kappa, \sigma}$ sits with positive angular margin inside the larger open slit sector $\{\arg(\tilde{z}_j) \in (-3\pi/4, 3\pi/4)\}$, on which the logarithm $\log z_j$ has a single holomorphic branch (matching the recorded branch of the chart up to a fixed integer multiple $2\pi i \ell_{\kappa, \sigma, j}$).

Apply Hardt's effective semialgebraic triviality theorem (\cite{Har80}, \cite[Theorem~9.3.2]{BCR98}) simultaneously to the $k_0$-semialgebraic tuple consisting of the compactification $\overline{R}_{\lambda, \mathbf{a}}(\CC)$, its boundary $\partial R_{\lambda, \mathbf{a}}(\CC)$, the closed cycle $\widetilde{\Gamma}(\mathbf{a})$, its open torus part $\widetilde{\Gamma}^\circ(\mathbf{a})$, its closed frontier $\widetilde{\Gamma}(\mathbf{a}) \setminus \widetilde{\Gamma}^\circ(\mathbf{a})$, and the finite covering $\pi_{\mathrm{cov}}$ together with all finitely many chart-sector subsets $\varphi_\kappa^{-1}(V_{\kappa, \sigma}) \subset \widetilde{S}_\lambda(\CC)$ over $S_\lambda^{\mathrm{conv}}$ (equivalently, selecting from the disjoint union of admissible lifts labeled by $(\kappa, \sigma)$ and subdividing into connected cells of continuity with constant chart and sector labels). Refine the resulting finite cell decomposition by the orientation signs of the top $r$-simplices of the compatible triangulation (read on smooth full-rank interiors of $\widetilde{\Gamma}^\circ(\mathbf{a})$ by real quantifier elimination, since topological triviality of the underlying sets alone need not preserve orientation). This effectively partitions $S_\lambda^{\mathrm{conv}}$ into finitely many connected $k_0$-semialgebraic cells $W_{\lambda, \tau}$ such that on each cell $W_{\lambda, \tau}$:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item There is an effectively computable $k_0$-semialgebraic continuous section $\mathbf{a} \mapsto (u(\mathbf{a}), v(\mathbf{a})) \in V_{\kappa, \sigma} \subset B_\kappa$ lifting $\mathbf{a}$ into one fixed chart $U_\kappa$ and one fixed rotated half-plane sector $V_{\kappa, \sigma}$.
\item Because the homology bundle $H_r(R_{\lambda, \mathbf{a}}(\CC), \ZZ)_{\mathrm{tf}}$ is trivial over the connected cell $W_{\lambda, \tau}$ and the oriented cycle family $[\widetilde{\Gamma}(\mathbf{a})]$ varies continuously with fixed top-simplex orientations over $W_{\lambda, \tau}$, its class in the torsion-free quotient $H_r(R_{\lambda, \mathbf{a}}(\CC), \ZZ)_{\mathrm{tf}}$ has constant integer coordinates $(m_1, \dots, m_{r_\lambda}) \in \ZZ^{r_\lambda}$ in the marked Betti homology basis $(\gamma_1, \dots, \gamma_{r_\lambda})$ on $V_{\kappa, \sigma}$ (transported from the basepoint $\mathbf{a}_0$ along the same recorded marking path into $V_{\kappa, \sigma}$ and a path inside $V_{\kappa, \sigma}$ that fixes the branch winding integers $\ell_{\kappa, \sigma, j}$). Picking one real algebraic sample point $\mathbf{a}_* \in W_{\lambda, \tau}(k_0)$ via real quantifier elimination, the exact integers $m_1, \dots, m_{r_\lambda}$ are computed in this transported basis by finite simplicial homology over $\ZZ$ and semialgebraic path-transport triangulation (Proposition~\ref{prop:pg-record}).
\end{enumerate}

In the canonical-extension frame $e^{\mathrm{can}}$ on $U_\kappa$, the global de~Rham coordinates $q(\mathbf{a}) = (q_1(\mathbf{a}), \dots, q_{r_\lambda}(\mathbf{a}))^T$ in $e^{\mathrm{old}}$ transform via $e^{\mathrm{old}} = e^{\mathrm{can}} T_\kappa(z)$ to the canonical-frame coordinate vector
\[
q^{\mathrm{can}}(z) \;:=\; T_\kappa(z)\, q(\mathbf{a}) \;=\; \bigl(q_1^{\mathrm{can}}(z), \dots, q_{r_\lambda}^{\mathrm{can}}(z)\bigr)^T,
\]
which is algebraic on the lifted interior $U_\kappa \setminus \partial \widetilde{S}_\lambda$ and hence semialgebraic as a function of $(u(\mathbf{a}), v(\mathbf{a}))$. In our marking, if $(\beta_1, \dots, \beta_{r_\lambda})$ is the Betti cohomology basis dual to $(\gamma_1, \dots, \gamma_{r_\lambda})$ and $c(z)$ is the Betti-to-de~Rham comparison matrix in the canonical frame satisfying $\beta_b = \sum_{a=1}^{r_\lambda} c_{a, b}(z)\, e_a^{\mathrm{can}}$, then $e_a^{\mathrm{can}} = \sum_{b=1}^{r_\lambda} (c(z)^{-1})_{b, a}\, \beta_b$ and therefore $\int_{\gamma_b} e_a^{\mathrm{can}} = (c(z)^{-1})_{b, a}$. Inverting \eqref{eq:creg} gives
\begin{equation}\label{eq:cinv}
c(z)^{-1} \;=\; \exp\!\left( - \sum_{j=1}^s \frac{\log z_j}{\theta} N_j \right) C_{\mathrm{reg}}(z)^{-1},
\end{equation}
where the entries of $C_{\mathrm{reg}}(z)^{-1}$ belong to $\SSfam_{\mathrm{per}}$ on $B_\kappa$ (or are rational functions of the entries of $C_{\mathrm{reg}}(z)$ with $\det C_{\mathrm{reg}}(z) \neq 0$ on $B_\kappa$), and the exponential factor is a finite polynomial of total degree at most $r_\lambda - 1$ in the ratios $(\log z_j)/\theta$.

On the rotated half-plane sector $V_{\kappa, \sigma}$, write $\tilde{z}_j = i^{-\sigma_j} z_j = \tilde{u}_j + i \tilde{v}_j$ with $\tilde{u}_j > 0$. The recorded branch of $\log z_j$ decomposes into real and imaginary parts as
\[
\log z_j \;=\; \frac{1}{2} \log(u_j^2 + v_j^2) \;+\; i\left(\arg_+(\tilde{u}_j, \tilde{v}_j) + \sigma_j \frac{\pi}{2} + 2\pi \ell_{\kappa, \sigma, j}\right),
\]
where for $\tilde{u}_j > 0$ the principal right-half-plane argument $\arg_+(\tilde{u}_j, \tilde{v}_j) \in (-\pi/2, \pi/2)$ is given piecewise by
\[
\arg_+(\tilde{u}_j, \tilde{v}_j) \;=\;
\begin{cases}
\arctan(\tilde{v}_j / \tilde{u}_j), & |\tilde{v}_j| \le \tilde{u}_j, \\
\frac{\pi}{2} - \arctan(\tilde{u}_j / \tilde{v}_j), & \tilde{v}_j > \tilde{u}_j, \\
-\frac{\pi}{2} - \arctan(\tilde{u}_j / \tilde{v}_j), & -\tilde{v}_j > \tilde{u}_j.
\end{cases}
\]
Every argument passed to $\arctan$ lies in $[-1, 1]$, where restricted $\arctan|_{[-1, 1]}$ is a Kummer period entry in $\SSfam_{\mathrm{per}}$, $\pi = 4\arctan(1)$ is $0$-definable in $\RR_{\mathrm{per}}$, and $\log(u_j^2 + v_j^2)$ is $0$-definable in $\RR_{\mathrm{per}, \exp}$ via the global exponential function $\exp$.

Substituting \eqref{eq:cinv} and the canonical-frame coordinates $q^{\mathrm{can}}(z(\mathbf{a}))$ into the untwisted identity \eqref{eq:period-vol} yields, for every $\mathbf{a} \in W_{\lambda, \tau}$,
\begin{equation}\label{eq:vol-def}
\Vol_{r_0}(G(\mathbf{a})) \;=\; \Re\!\left( \theta^{-c'} \sum_{a, b = 1}^{r_\lambda} q_a^{\mathrm{can}}(z(\mathbf{a}))\, \bigl(c(z(\mathbf{a}))^{-1}\bigr)_{b, a}\, m_b \right).
\end{equation}
The right-hand side of \eqref{eq:vol-def} is an explicitly constructed real expression (encoded by an existential formula using the graphs of $\log$, $\arctan|_{[-1, 1]}$, the semialgebraic section $(u(\mathbf{a}), v(\mathbf{a}))$, the algebraic transition $T_\kappa$, and the restricted entries of $\SSfam_{\mathrm{per}}$ on $B_\kappa$) in the language of $\RR_{\mathrm{per}, \exp}$. Taking the finite disjunction over all strata $\lambda = 1, \dots, \Lambda$ and orientation-refined Hardt cells $W_{\lambda, \tau}$, and combining the positive and negative hypographs $\mathcal{H}_\pm(\mathbf{a})$ with the semialgebraic function-graph predicate $\chi_{\mathrm{fn}}(\mathbf{a})$, produces the desired computable first-order formula $\psi_\Phi(\mathbf{a}, y)$ in $\RR_{\mathrm{per}, \exp}$. Together with Theorem~\ref{thm:exp}, this proves Theorem~\ref{thm:kz}.
\end{proof}

\subsection{Effective model completeness in the integral and finite-volume languages \texorpdfstring{(proof of Theorem~\ref{thm:mc})}{(proof of Theorem 1.6)}}\label{sec:mc}

We now prove Theorem~\ref{thm:mc}, showing that every first-order formula in $\LL_{\mathrm{KZ}}$, $\LL_{\mathrm{KZ}, \exp}$, or $\LL_{\mathrm{Vol}}$ is effectively equivalent to an existential formula in the same language.

\begin{proof}[Proof of Theorem~\ref{thm:mc}]
Work in the ordered field language $\LL_{\mathrm{KZ}}$ with the integral relations $I_\Phi$. Fix an $\LL_{\mathrm{KZ}}$-formula $\varphi(\mathbf{x})$ and let $\SSfam \subset \SSfam_{\mathrm{per}}$ be the finite subcollection consisting of all ordinary untwisted affine cohomology charts (with their regularizations) appearing in the Theorem~\ref{thm:translation} translation of $\varphi$, together with the elementary Kummer logarithm and arctangent charts (Definition~\ref{def:charts}).

First, we prove that the graphs of all restricted functions in $\Delta(\SSfam)$---including their partial derivatives of every order---have existential $\LL_{\mathrm{KZ}}$-definitions. This is immediate for the elementary Kummer logarithm and arctangent charts by integration and differentiation. On an affine cohomology chart $B_\kappa$, consider the holomorphic inverse matrix $D_{\mathrm{reg}}(z) := C_{\mathrm{reg}}(z)^{-1}$, which satisfies on the distinguished boundary torus $\TT_{\boldsymbol{\rho}}$ (inverting \eqref{eq:creg})
\[
D_{\mathrm{reg}}(\zeta) \;=\; \exp\!\left(\sum_{j=1}^s \frac{\log \zeta_j}{\theta} N_j\right) c(\zeta)^{-1}.
\]
By Cauchy's integral formula \eqref{eq:cauchy} applied to $D_{\mathrm{reg}}(z)$ on a polydisk $\Delta(\mathbf{0}, \boldsymbol{\rho})$ containing $B_\kappa$ (with rational radii strictly inside the margins), every partial derivative $\partial_z^\beta D_{\mathrm{reg}}(z)$ on $B_\kappa$ is expressed by integrating entries of $c(\zeta)^{-1}$ against rational Cauchy kernels, polynomials in the continued logarithms $\log \zeta_j$, and powers of $\theta^{-1}$ over finitely many semialgebraic products of circle arcs. On the smooth interior $\widetilde{S}(\CC)$, all coefficients of the canonical de~Rham frame $e^{\mathrm{can}}$ in the chosen basis of regular affine top forms on $R_\lambda$ are algebraic functions; hence every entry of $c(\zeta)^{-1}$ is an algebraic linear combination of integrals of those regular forms along marked compact $r$-cycles.

We show how to represent each such Cauchy integral by single semialgebraic integral templates (even though its integrand displays fiber periods). Near any point on the compact contour $\TT_{\boldsymbol{\rho}}$, choose representatives for the marked cycles by finite chains of Nash simplices smooth through their closed domains, with matching faces, as in \cite[Lemma~10.3]{ZP}. They continue on a neighborhood of the parameter as semialgebraic chains with bounded derivatives: embed the smooth affine family in a trivial affine space over the chart and project each point of the compact chains onto the nearby fiber by the local nearest-point projection. On a compact neighborhood of the original chains, this projection exists and varies smoothly by the implicit function theorem for the normal bundle (after shrinking the parameter patch) and is semialgebraic by the nearest-point characterization. Applying the same projection on common faces keeps the chains matching, and the resulting homology classes are flat by continuity in a local trivialization. Approximating each Nash chain by a sufficiently fine Euclidean piecewise-linear simplicial chain in the ambient tubular neighborhood and perturbing its finitely many vertices to real algebraic points before projecting onto nearby fibers preserves the homology classes by straight-line homotopy followed by projection, using only real algebraic constants. Compactness of $\TT_{\boldsymbol{\rho}}$ yields a finite semialgebraic partition subordinate to these neighborhoods, refined so that the marking continues jointly with the logarithms.

In these parametrizations, the pullbacks of the regular forms have semialgebraic coefficients and are bounded. On each circle arc, each logarithm is a constant logarithm at an algebraic center plus the integral of $du/u$ along the arc from that center (using a piecewise semialgebraic path over $k_0$ from $1$ to the center in $\CC \setminus \{0\}$ with the specified winding). For a product of logarithms, use separate integration variables. By Fubini's theorem, the integral over the contour parameters, simplex variables, and logarithm variables is a finite sum of absolutely convergent parametric semialgebraic integrals with the evaluation point $(u, v) \in B_\kappa$ as parameter (the Cauchy kernels have a uniform positive denominator bound and the circle arcs admit bounded rational parametrizations; $\theta = 2\pi i$ uses the area of the unit disk). Consequently, all real and imaginary parts of $D_{\mathrm{reg}}$ and all of its partial derivatives on $B_\kappa$ have existential $\LL_{\mathrm{KZ}}$-definitions. Matrix inversion $C_{\mathrm{reg}} = D_{\mathrm{reg}}^{-1}$ followed by repeated differentiation of $C_{\mathrm{reg}} D_{\mathrm{reg}} = I_r$ gives existential $\LL_{\mathrm{KZ}}$-definitions for all real and imaginary parts of $C_{\mathrm{reg}}$ and all of its partial derivatives on $B_\kappa$. Extension by zero off $B_\kappa$ requires only a semialgebraic case split, while zero-dimensional bases use ordinary fiber integrals directly.

Because $\SSfam$ is finite, Miller \cite[Theorem~16.2]{Mil10} implies that the restricted derivative expansion $\RR_{\Delta(\SSfam)}$ is model complete; in particular, every parameter-free relation definable in $\RR_{\SSfam}$, together with its complement, has an existential definition in $\RR_{\Delta(\SSfam)}$. By Theorem~\ref{thm:exp}, the full exponential expansion eliminates quantifiers in the definitional language of Section~\ref{sec:exp-transfer} with $\exp$ and $\log$. The extra base relations, their complements, and the graphs of all extra base functions therefore have existential definitions in $\RR_{\Delta(\SSfam)}$. The graphs of global $\log$ and $\exp$ have existential $\LL_{\mathrm{KZ}}$-definitions by the oriented integral of $du/u$ (Section~\ref{sec:elementary}) and inversion. Translating $\varphi(\mathbf{x})$ into $\RR_{\SSfam, \exp}$ via Theorem~\ref{thm:translation}, eliminating quantifiers in the definitional exponential language, pushing negations to atoms, and replacing subterms by existentially quantified variables for their unique values, we substitute the positive existential $\LL_{\mathrm{KZ}}$-definitions of positive and negative base relations and of the graphs of $\exp$ and $\log$ to obtain an equivalent existential $\LL_{\mathrm{KZ}}$-formula in which every atomic integral relation $I_\Phi$ appears only positively (and likewise if $\exp$ is named in $\LL_{\mathrm{KZ}, \exp}$ from the outset).

Finally, every positive integral graph $I_\Phi(\mathbf{a}, y)$ is existentially definable in $\LL_{\mathrm{Vol}}$ using two positive finite-volume relations $\Vol_{\mathcal{H}_+}(\mathbf{a}, y_+)$ and $\Vol_{\mathcal{H}_-}(\mathbf{a}, y_-)$ on its strict positive and negative hypographs ($y = y_+ - y_-$) together with the quantifier-free semialgebraic test $\chi_{\mathrm{fn}}(\mathbf{a})$ (Section~\ref{sec:global-kz}). Moreover, for any negated literal $\neg I_\Phi(\mathbf{a}, y)$, uniqueness of the integral value gives the direct existential rewrite
\[
\neg I_\Phi(\mathbf{a}, y) \;\Longleftrightarrow\; \neg \Conv_\Phi(\mathbf{a}) \;\lor\; \exists v\,\bigl(I_\Phi(\mathbf{a}, v) \land v \neq y\bigr),
\]
where $\neg \Conv_\Phi(\mathbf{a})$ (including failures of single-valued totality) is $k_0$-semialgebraic by Theorem~\ref{thm:kz}, so every $\LL_{\mathrm{Vol}}$-formula is equivalent to an existential $\LL_{\mathrm{Vol}}$-formula. To make the replacement effective in each of $\LL_{\mathrm{KZ}}$, $\LL_{\mathrm{KZ}, \exp}$, and $\LL_{\mathrm{Vol}}$, enumerate existential formulas $\exists \mathbf{w}\,\psi(\mathbf{x}, \mathbf{w})$ and test the universally closed equivalence $\forall \mathbf{x}\,(\varphi(\mathbf{x}) \leftrightarrow \exists \mathbf{w}\,\psi(\mathbf{x}, \mathbf{w}))$ using Theorem~\ref{thm:kz}; the existence proof guarantees termination.
\end{proof}

\section{Applications to Classical Special Functions \texorpdfstring{(Proof of Theorem~\ref{thm:special})}{(Proof of Theorem 1.7)}}\label{sec:special}

In this section we prove Theorem~\ref{thm:special} in two parts: first, every named special function in items~(1)--(4) and the polylogarithmic and Feynman families of item~(5) is effectively parameter-free definable directly in $\RR_{\mathrm{KZ}, \exp}$, so adjoining any computably indexed collection of them preserves decidability by syntactic translation of atomic graph formulas; second, for any additional finite collection $\SSfam$ of valid restricted period charts given as input (item~(5)), joint decidability of $(\RR_{\mathrm{KZ}, \exp}, \SSfam)$ follows by translating all templates in a given sentence via Theorem~\ref{thm:translation}, collecting the finitely many resulting charts together with $\SSfam$ and the elementary Kummer charts, and applying Theorem~\ref{thm:exp} once to their union (without claiming that arbitrary input charts reduce directly to $\LL_{\mathrm{KZ}}$). Figure~\ref{fig:special-domains} illustrates the complex-plane domains treated in Propositions~\ref{prop:modular}--\ref{prop:polylog}.

\begin{figure}[!t]
\centering
\begin{tikzpicture}[x=1cm, y=1cm, >=Stealth, font=\small]
  \colorlet{priorDraw}{blue!55!black}
  \colorlet{newFill}{green!55!black}
  \colorlet{newTint}{green!16}
  \colorlet{newDark}{green!38!black}
  \colorlet{openFill}{black!9}
  \colorlet{exclFill}{red!12}
  \colorlet{exclBold}{red!72!black}
  \colorlet{frameGray}{black!40}
  \colorlet{boxFill}{violet!14}
  \colorlet{boxDraw}{violet!70!black}

  \draw[rounded corners=3.5pt, draw=frameGray, line width=0.55pt]
    (0.0, 0.00) rectangle (16.20, 6.24);

  \node[font=\scriptsize\bfseries, anchor=west] at (0.68, 5.93)
    {(a) Modular \& Weierstrass Strip $D_{B,\epsilon}\subset\HH$ to Cusp};

  \begin{scope}[shift={(4.10, 1.16)}, scale=1.27]
    \clip (-2.68, -0.34) rectangle (2.68, 3.46);
    \fill[openFill] (-2.68, 0) rectangle (2.68, 3.46);
    \fill[exclFill] (-2.68, -0.34) rectangle (2.68, 0);
    \fill[pattern=north east lines, pattern color=exclBold!30] (-2.68, -0.34) rectangle (2.68, 0);
    \fill[newTint] (-1.50, 0.42) rectangle (1.50, 3.46);
    \draw[newDark, line width=0.85pt] (-1.50, 3.46) -- (-1.50, 0.42) -- (1.50, 0.42) -- (1.50, 3.46);
    \fill[newFill!38]
      (-0.5, 3.46) -- (-0.5, 0.8660) arc[start angle=120, end angle=60, radius=1.0] -- (0.5, 3.46) -- cycle;
    \draw[newDark, line width=1.1pt]
      (-0.5, 3.46) -- (-0.5, 0.8660) arc[start angle=120, end angle=60, radius=1.0] -- (0.5, 3.46);
    \draw[dashed, black!45, line width=0.45pt] (1.0, 0) arc[start angle=0, end angle=180, radius=1.0];
    \draw[boxDraw, dashed, line width=0.65pt, fill=boxFill, fill opacity=0.78]
      (-1.44, 0.92) rectangle (-0.64, 1.56);
    \node[font=\tiny, text=boxDraw, align=center] at (-1.04, 1.24) {compact\\[-1pt]interior};
    \draw[exclBold, line width=1.1pt] (-2.65, 0) -- (2.65, 0);
    \draw[black!70, line width=0.55pt, ->] (0, -0.22) -- (0, 3.36);
    \draw[newDark, line width=0.85pt, ->] (-1.02, 2.95) -- (-1.02, 3.35);
    \draw[newDark, line width=0.85pt, ->] ( 1.02, 2.95) -- ( 1.02, 3.35);
    \foreach \tx/\tl in {-1.50/$-B$, -0.5/$-\frac{1}{2}$, 0.5/$\frac{1}{2}$, 1.50/$B$} {
      \draw[black!75, line width=0.45pt] (\tx, -0.05) -- (\tx, 0.05);
      \node[font=\tiny, fill=red!5, fill opacity=0.88, text opacity=1, rounded corners=1pt, inner sep=0.7pt]
        at (\tx, -0.18) {\tl};
    }
    \draw[newDark, line width=0.55pt] (-0.07, 0.42) -- (0.07, 0.42);
    \node[font=\scriptsize\bfseries, text=newDark, fill=white, fill opacity=0.88, text opacity=1, inner sep=0.7pt, anchor=west]
      at (0.10, 0.46) {$\epsilon$};
    \fill[newDark] (0, 1.0) circle (1.3pt);
    \node[font=\scriptsize, fill=white, fill opacity=0.88, text opacity=1, inner sep=0.7pt, anchor=west]
      at (0.08, 1.06) {$i$};
    \node[font=\scriptsize\bfseries, text=newDark, fill=white, fill opacity=0.92, text opacity=1, inner sep=1.2pt]
      at (0.0, 2.92) {$D_{B,\epsilon} \supset \FF_{\SL_2(\ZZ)}$};
    \node[font=\tiny, text=newDark, fill=white, fill opacity=0.92, text opacity=1, inner sep=1.0pt]
      at (0.0, 2.48) {$\Im\tau \to +\infty$ (cusp)};
    \node[font=\tiny, text=newDark, fill=white, fill opacity=0.92, text opacity=1, inner sep=1.2pt, align=center]
      at (0.0, 1.96) {$j,E_2,E_4,E_6,\Delta,\lambda,q$\\[-0.5pt]$\wp_{\Lambda_\tau},\wp'_{\Lambda_\tau},\zeta_{\Lambda_\tau}$};
    \node[font=\tiny, text=exclBold, fill=red!5, fill opacity=0.88, text opacity=1, rounded corners=1pt, inner sep=0.8pt]
      at (2.14, -0.18) {$\Im\tau\le 0$};
    \node[font=\tiny, text=black!85, fill=white, fill opacity=0.90, text opacity=1, inner sep=0.7pt, anchor=east]
      at (-0.08, 3.26) {$\Im\tau$};
  \end{scope}

  \draw[black!75, line width=0.55pt] (0.70, 0.73) rectangle (7.50, 5.56);
  \node[font=\scriptsize] at (4.10, 0.36) {$\Re\tau$ (uniform on $D_{B,\epsilon}$; $B \ge \tfrac{1}{2},\,\epsilon \le \tfrac{1}{2}$)};

  \draw[frameGray, dashed, line width=0.45pt] (8.05, 0.25) -- (8.05, 6.06);

  \node[font=\scriptsize\bfseries, anchor=west] at (8.58, 5.93)
    {(b) Slit Plane $\CC\setminus[1,\infty)$ \& Continuation};

  \begin{scope}[shift={(11.15, 3.15)}, scale=1.24]
    \clip (-2.05, -1.94) rectangle (3.76, 1.94);
    \fill[newTint] (-2.05, -1.94) rectangle (3.76, 1.94);
    \draw[black!35, line width=0.45pt, ->] (-2.00, 0) -- (3.65, 0);
    \draw[black!35, line width=0.45pt, ->] (0, -1.88) -- (0, 1.85);
    \fill[exclFill] (1.0, -0.13) rectangle (3.76, 0.13);
    \draw[exclBold, line width=2.0pt] (1.0, 0) -- (3.76, 0);
    \fill[newFill!42, draw=newDark, line width=0.9pt] (1.58, -1.46) rectangle (2.62, -0.82);
    \node[font=\scriptsize\bfseries, text=newDark, fill=white, fill opacity=0.90, text opacity=1, inner sep=1pt]
      at (2.10, -1.14) {$K$};
    \coordinate (V0) at (0.42, 0.00);
    \coordinate (V1) at (0.85, 0.94);
    \coordinate (V2) at (2.64, 0.94);
    \coordinate (V3) at (3.42, -0.44);
    \coordinate (V4) at (2.10, -0.90);
    \draw[priorDraw, line width=1.15pt, ->] (V0) -- (V1);
    \draw[priorDraw, line width=1.15pt, ->] (V1) -- (V2);
    \draw[priorDraw, line width=1.15pt, ->] (V2) -- (V3);
    \draw[priorDraw, line width=1.15pt, ->] (V3) -- (V4);
    \foreach \v in {V0, V1, V2, V3} {
      \fill[priorDraw] (\v) circle (1.5pt);
    }
    \fill[white, draw=exclBold, line width=0.95pt] (0, 0) circle (2.2pt);
    \fill[exclBold] (1.0, 0) circle (2.2pt);
    \node[font=\tiny, fill=white, fill opacity=0.92, text opacity=1, inner sep=0.9pt, anchor=north east]
      at (-0.08, -0.08) {$0$};
    \node[font=\tiny\bfseries, text=priorDraw, fill=white, fill opacity=0.92, text opacity=1, inner sep=0.9pt, anchor=north]
      at (0.42, -0.11) {$z_0$};
    \node[font=\tiny\bfseries, text=exclBold, fill=white, fill opacity=0.92, text opacity=1, inner sep=0.9pt, anchor=north]
      at (1.00, -0.17) {$1$};
    \node[font=\tiny\bfseries, text=exclBold, fill=white, fill opacity=0.92, text opacity=1, inner sep=1pt]
      at (1.84, 0.28) {Branch cut $[1,\infty)$};
    \node[font=\tiny\bfseries, text=priorDraw, fill=white, fill opacity=0.92, text opacity=1, inner sep=1pt]
      at (1.96, 1.34) {Path $\gamma$ (vertices in $k$)};
    \node[font=\tiny\bfseries, text=newDark, fill=white, fill opacity=0.92, text opacity=1, inner sep=1.2pt, align=center]
      at (-1.08, 1.24) {Principal branch\\[-0.5pt]on $\CC\setminus[1,\infty)$};
    \node[font=\tiny, text=newDark, fill=white, fill opacity=0.92, text opacity=1, inner sep=1.2pt, align=center]
      at (-1.05, -1.16) {All rational ${}_p F_{p-1}$\\[-0.5pt](incl.\ resonances)\\[-0.5pt]\& $\Li_s(z)$};
    \node[font=\tiny, text=black!80, fill=white, fill opacity=0.92, text opacity=1, inner sep=0.9pt, anchor=east]
      at (-0.10, 1.72) {$\Im z$};
  \end{scope}

  \draw[black!75, line width=0.55pt] (8.60, 0.73) rectangle (15.82, 5.56);
  \node[font=\scriptsize] at (12.21, 0.36) {$\Re z$ (principal slit plane + continuations to boxes $K$)};
\end{tikzpicture}
\caption{Complex-plane domains treated in Theorem~\ref{thm:special} (Propositions~\ref{prop:modular}--\ref{prop:polylog}). Panel~(a): the unbounded strip $D_{B,\epsilon}$ (containing the full $\SL_2(\ZZ)$ fundamental domain for $B \ge 1/2$, $\epsilon \le 1/2$) up to the cusp $\Im\tau \to +\infty$, where all modular, quasi-modular, and multivariable Weierstrass functions are jointly decidable with $\exp$. Panel~(b): the principal slit plane $\CC \setminus [1, \infty)$ for all rational nonconfluent hypergeometric functions ${}_p F_{p-1}$ and polylogarithms $\Li_s$, together with polygonal continuations with vertices in $k$ onto compact rational target boxes $K$.}
\label{fig:special-domains}
\end{figure}

\subsection{Restricted elementary functions (item~1)}\label{sec:elementary}

Using oriented integration intervals, the global logarithm on $(0, \infty)$ is parameter-free definable in $\RR_{\mathrm{KZ}, \exp}$ by $\log(t) = \int_1^t \frac{du}{u}$ for $t \ge 1$ and $\log(t) = -\int_t^1 \frac{du}{u}$ for $0 < t < 1$, and the global inverse tangent on $\RR$ is parameter-free definable by $\arctan(x) = \int_0^x \frac{du}{1+u^2}$ for $x \ge 0$ and $\arctan(x) = -\int_x^0 \frac{du}{1+u^2}$ for $x < 0$. The constant $\pi = 4\arctan(1)$ (equivalently the area of the unit disk $\int_{x^2+y^2 \le 1} dx\,dy$) is $0$-definable. Since $\arctan \colon \RR \to (-\pi/2, \pi/2)$ is a strictly increasing bijection, its inverse $\tan|_{(-\pi/2, \pi/2)}$ is $0$-definable, hence
\[
\sin(x) \;=\; \frac{2\tan(x/2)}{1 + \tan^2(x/2)},
\qquad
\cos(x) \;=\; \frac{1 - \tan^2(x/2)}{1 + \tan^2(x/2)}
\qquad \bigl(x \in (-\pi, \pi)\bigr)
\]
are $0$-definable on $(-\pi, \pi)$ (extended by $\sin(\pm\pi) = 0$ and $\cos(\pm\pi) = -1$). For any rational $M > 0$, choose a positive integer $r$ with $M < 2^r \pi$; iterating the polynomial doubling identities $\sin(2u) = 2\sin u \cos u$ and $\cos(2u) = \cos^2 u - \sin^2 u$ exactly $r$ times defines $\sin|_{[-M, M]}$ and $\cos|_{[-M, M]}$ without parameters. Finally, using open endpoints at the integrable poles, $\arcsin(x) = \int_{(0, x)} \frac{dt}{\sqrt{1-t^2}}$ for $x \in (0, 1)$, $\arcsin(x) = -\int_{(x, 0)} \frac{dt}{\sqrt{1-t^2}}$ for $x \in (-1, 0)$, $\arcsin(0) = 0$, $\arcsin(\pm 1) = \pm \pi/2$, and $\arccos(x) = \frac{\pi}{2} - \arcsin(x)$ are parameter-free definable in $\RR_{\mathrm{KZ}, \exp}$. This proves Theorem~\ref{thm:special}(1).

\subsection{Elliptic integrals, uniform Weierstrass functions, and uniform modular functions including the cusp (items~2--3)}\label{sec:elliptic}

\begin{proposition}[Complete and incomplete elliptic integrals]\label{prop:elliptic-int}
Writing $\mu$ for the elliptic modulus (parameter $m = \mu^2$), the complete elliptic integrals $K(\mu)$ on $(-1, 1)$, $E(\mu)$ on $[-1, 1]$, and $\Pi(n, \mu)$ on $(-\infty, 1) \times (-1, 1)$, as well as the incomplete elliptic integrals $F(\phi, \mu)$ and $E(\phi, \mu)$ on $[-\pi/2, \pi/2] \times (-1, 1)$, are effectively parameter-free definable in $\RR_{\mathrm{KZ}, \exp}$.
\end{proposition}

\begin{proof}
Using the open integration interval $(0, 1)$,
\begin{gather*}
K(\mu) \;=\; \int_{(0, 1)} \frac{dx}{\sqrt{(1-x^2)(1-\mu^2 x^2)}},
\qquad
E(\mu) \;=\; \int_{(0, 1)} \sqrt{\frac{1-\mu^2 x^2}{1-x^2}}\,dx, \\
\Pi(n, \mu) \;=\; \int_{(0, 1)} \frac{dx}{(1-nx^2)\sqrt{(1-x^2)(1-\mu^2 x^2)}}
\end{gather*}
are directly parametric semialgebraic integral templates (with integrand graphs given by $t > 0$ and the corresponding polynomial squares), converging absolutely on $(-1, 1)$, $[-1, 1]$, and $(-\infty, 1) \times (-1, 1)$, respectively. For $\phi \in [-\pi/2, \pi/2]$, setting $u = \sin(\phi) \in [-1, 1]$ (Section~\ref{sec:elementary}) and integrating over the oriented open interval $(0, u)$ for $u > 0$ (and minus the integral over $(u, 0)$ for $u < 0$, with $0$ at $u = 0$) defines $F(\phi, \mu)$ and $E(\phi, \mu)$ without parameters by Theorem~\ref{thm:kz}.
\end{proof}

\begin{proposition}[Uniform Weierstrass and classical modular functions on unbounded strips including the cusp]\label{prop:modular}
Fix any rational constants $B, \epsilon \in \QQ_{>0}$, and let
\[
D_{B, \epsilon} \;:=\; \bigl\{\tau \in \HH : |\Re\tau| \le B,\; \Im\tau \ge \epsilon\bigr\},
\qquad
\Lambda_\tau \;:=\; \ZZ + \tau\ZZ.
\]
Then on $D_{B, \epsilon}$ (which for $B \ge 1/2$, $\epsilon \le 1/2$ contains the entire standard fundamental domain of $\SL_2(\ZZ)$ up to the cusp $\Im\tau \to +\infty$), the real and imaginary parts of
\[
g_2(\Lambda_\tau), \quad g_3(\Lambda_\tau), \quad j(\tau), \quad \lambda(\tau), \quad E_2(\tau), \quad E_4(\tau), \quad E_6(\tau), \quad \Delta(\tau), \quad q(\tau) = e^{2\pi i \tau}
\]
are effectively parameter-free definable in $\RR_{\mathrm{KZ}, \exp}$, as are $\wp_{\Lambda_\tau}(z), \wp'_{\Lambda_\tau}(z), \zeta_{\Lambda_\tau}(z)$ uniformly for all $\tau \in D_{B, \epsilon}$ and $z = u + v\tau$ with $|u|, |v| \le B$ and $z \notin \Lambda_\tau$.
\end{proposition}

\begin{proof}
Enlarge $B$ to $B' := \max(B, 1)$ throughout the construction below (so that the $2$-torsion coordinates $1/2, (1+\tau)/2, \tau/2$ always satisfy $|u|, |v| \le 1/2 < B'$), restricting the resulting definitions back to $D_{B, \epsilon}$ and $|u|, |v| \le B$ at the end; we write $B$ for $B'$ in the proof. Consider the family of smooth projective elliptic curves over the discriminant complement $U_\Delta = \{(a, b) \in \CC^2 : a^3 \neq 27 b^2\}$ given by
\[
X_{a, b} : y^2 = 4x^3 - a x - b, \qquad \omega \;:=\; \frac{dx}{y}, \qquad \nu \;:=\; -\frac{x\,dx}{y},
\]
with origin $O$ at infinity. By semialgebraic trivialization (Hardt's theorem) and finite triangulation on finitely many $k_0$-semialgebraic pieces covering $U_\Delta \subset \CC^2 \cong \RR^4$ (four real parameters), we effectively select piecewise a pair of integral homology generators $(\gamma_1(a,b), \gamma_2(a,b))$ of $H_1(X_{a, b}, \ZZ)$ supported in the affine complement $X_{a, b} \setminus \{O\}$ (removing one point preserves first homology); continuity across pieces or across the cusp is not needed to obtain one uniform first-order formula over $D_{B, \epsilon}$. Every path integral below translates into parametric semialgebraic integrals in the language of Theorem~\ref{thm:kz}: cover the compact projective curve $\overline{X}_{a, b} \subset \PP^2(\CC)$ by finitely many compact semialgebraic affine patches on which $\omega$ (and $\nu$ away from $O$) is regular, use semialgebraic paths on closed intervals subdivided into finitely many differentiable coordinate-monotone pieces within these compact patches, and compute derivatives by real quantifier elimination. Each continuous semialgebraic path on a closed interval has finite length by piecewise coordinate monotonicity inside finitely many compact affine charts, so the resulting integrals converge absolutely. The same construction applies with moving endpoints via compatible semialgebraic trivialization with the endpoints marked.

Let $(\omega_1(a,b), \omega_2(a,b))$ denote the periods of $\omega$ along $(\gamma_1, \gamma_2)$. By classical Weierstrass uniformization, the period lattice $\ZZ\omega_1 + \ZZ\omega_2$ determines $(a, b) = (g_2(\Lambda), g_3(\Lambda))$ uniquely in this normalization. For each positive integer $N$, let $\chi_N(\tau, a, b)$ be the $\LL_{\mathrm{KZ}, \exp}$-formula asserting that some integral matrix $U \in \GL_2(\ZZ)$ with entries of absolute value at most $N$ satisfies $U \binom{\omega_1(a,b)}{\omega_2(a,b)} = \binom{1}{\tau}$. Any witness $(a, b)$ gives precisely $(a, b) = (g_2(\Lambda_\tau), g_3(\Lambda_\tau))$.

To prove that a single integer $N$ works uniformly throughout $D_{B, \epsilon}$, we use $\RR_{\mathrm{an}, \exp}$ purely for a finiteness argument. Writing $\tau = s + it$ with $|s| \le B$ and $t \ge \epsilon$, the nome $q(\tau) = e^{-2\pi t}(\cos(2\pi s) + i\sin(2\pi s))$ is definable in both $\RR_{\mathrm{an}, \exp}$ and $\RR_{\mathrm{KZ}, \exp}$ (Section~\ref{sec:elementary}) and ranges in the closed disk $|q| \le e^{-2\pi\epsilon} < 1$. Hence the convergent $q$-expansions of $E_4(\tau), E_6(\tau)$---and therefore the true invariants $a(\tau) = \frac{4}{3}\pi^4 E_4(\tau)$ and $b(\tau) = \frac{8}{27}\pi^6 E_6(\tau)$---are definable in $\RR_{\mathrm{an}, \exp}$ on $D_{B, \epsilon}$. By Theorem~\ref{thm:kz}, the selected periods $(\omega_1(a(\tau), b(\tau)), \omega_2(a(\tau), b(\tau)))$ are also definable in $\RR_{\mathrm{an}, \exp}$ on $D_{B, \epsilon}$. Solving a real $2 \times 2$ linear system for each of $1$ and $\tau$ yields a definable integer-valued basis-change matrix $U \colon D_{B, \epsilon} \to \GL_2(\ZZ) \subset \ZZ^4$, whose image is finite by o-minimality of $\RR_{\mathrm{an}, \exp}$. To compute a sufficient $N$ effectively, test the first-order $\LL_{\mathrm{KZ}, \exp}$-sentence
\[
\forall \tau \in D_{B, \epsilon}\; \exists (a, b) \in U_\Delta\; \chi_N(\tau, a, b)
\]
for $N = 1, 2, \dots$ using Theorem~\ref{thm:kz} until it succeeds. With $(a, b) = (g_2(\Lambda_\tau), g_3(\Lambda_\tau))$ and the unique basis-change matrix $U(\tau)$ thus defined uniformly on $D_{B, \epsilon}$, the classical identities (\cite[\S\S23.2, 23.3, 23.6, 23.15]{DLMF}; \cite{Bon22}) yield parameter-free definitions on $D_{B, \epsilon}$ of
\[
E_4(\tau) \;=\; \frac{3}{4\pi^4}\,a, \qquad E_6(\tau) \;=\; \frac{27}{8\pi^6}\,b, \qquad \Delta(\tau) \;=\; \frac{E_4(\tau)^3 - E_6(\tau)^2}{1728}, \qquad j(\tau) \;=\; \frac{E_4(\tau)^3}{\Delta(\tau)}.
\]
Applying the same basis-change matrix $U(\tau)$ to the periods of $\nu = -x\,dx/y$ along $(\gamma_1, \gamma_2)$ gives the increments $(\eta_1(\tau), \eta_\tau(\tau))$ of $\zeta_{\Lambda_\tau}$ under the full periods $(1, \tau)$ (since $\zeta' = -\wp$), and in particular $E_2(\tau) = \frac{3}{\pi^2}\eta_1(\tau)$ uniformly on $D_{B, \epsilon}$.

For the Abel inversion yielding $\wp_{\Lambda_\tau}(z)$ and $\wp'_{\Lambda_\tau}(z)$ uniformly on $D_{B, \epsilon}$ and $|u|, |v| \le B$, equip the model of each compact fiber $X_{a, b}$ under Hardt triviality with a finite closed triangulation having $O$ as a vertex. In each closed simplex, take a fixed edge path from $O$ to one vertex followed by the straight segment to the moving endpoint $P$ (selecting the first applicable simplex, and setting $L_{\mathrm{Ab}}(O) := 0$), and let $L_{\mathrm{Ab}}(P) := \int_{O}^{P} \omega$ along this semialgebraically selected path. On each fixed fiber $X_{a, b}$, on each closed simplex the candidate integral (before any choice among overlapping simplices) is a continuous lift of the Abel map, so the selected integral $L_{\mathrm{Ab}}(P)$ is bounded on $X_{a, b}$ by the largest of finitely many bounds. Write $L_{\mathrm{Ab}}(P) = U_1(P) + \tau V_1(P)$ and set $A(P) := (U_1(P), V_1(P)) \in \RR^2$. By the Abel group isomorphism $X_{a, b}(\CC) \cong \CC/\Lambda_\tau$, the additive defect
\[
\delta(P, Q) \;:=\; A(P + Q) - A(P) - A(Q)
\]
is integer-valued and definable in $\RR_{\mathrm{KZ}, \exp}$ uniformly across $(\tau, P, Q)$. By o-minimality, $\delta$ is uniformly bounded in $\|\cdot\|_\infty$ by an integer $C \ge 1$ across all fibers, computable by testing successive integers $C = 1, 2, \dots$ via Theorem~\ref{thm:kz}. On any fixed fiber let $m_0 := \sup_{P \in X_{a, b}} \|A(P)\|_\infty < \infty$; taking $Q = P$ yields $2m_0 \le m_0 + C$, hence $m_0 \le C$ uniformly across all $\tau \in D_{B, \epsilon}$. Consequently, for every $z = u + v\tau$ with $|u|, |v| \le B$, the unique point $P \in X_{a, b}$ corresponding to $z \bmod \Lambda_\tau$ is characterized by the finite disjunction
\[
A(P) - (u, v) \in \ZZ^2 \quad\text{and}\quad \|A(P) - (u, v)\|_\infty \le C + B.
\]
Its affine coordinates for $P \neq O$ are precisely $(x, y) = (\wp_{\Lambda_\tau}(z), \wp'_{\Lambda_\tau}(z))$. Evaluating $\wp_{\Lambda_\tau}$ at the $2$-torsion points $1/2, (1+\tau)/2, \tau/2$ yields $e_1, e_2, e_3$, and hence $\lambda(\tau) = (e_2 - e_3)/(e_1 - e_3)$ uniformly on $D_{B, \epsilon}$.

Finally, using the barycentric subdivision of the Hardt triangulation of $\overline{X}_{a, b}$ to form a compact connected subcomplex of $X_{a, b} \setminus \{O\}$, connect $P_{1/2} = (e_1, 0)$ to $P \neq O$ uniformly by a fixed $1$-skeleton edge path in $X_{a, b} \setminus \{O\}$ plus at most two straight simplex segments (passing both $P_{1/2}$ and $P$ as endpoint parameters), and let $I_\omega(P)$ and $I_\nu(P)$ be the integrals of $\omega$ and $\nu$ along them. Write $z - 1/2 - I_\omega(P) = m + n\tau$; solving for the real coordinates $(m, n)$ in the basis $(1, \tau)$ directly defines the integers $m, n$ without any integer search, and oddness together with quasi-periodicity gives
\[
\zeta_{\Lambda_\tau}(z) \;=\; \frac{\eta_1(\tau)}{2} \;+\; I_\nu(P) \;+\; m\,\eta_1(\tau) \;+\; n\,\eta_\tau(\tau),
\]
which is effectively parameter-free definable in $\RR_{\mathrm{KZ}, \exp}$.
\end{proof}

\subsection{All rational nonconfluent hypergeometric functions, polylogarithms, and valid period charts (items~4--5)}\label{sec:hypergeom}

\begin{proposition}[All rational nonconfluent ${}_p F_{p-1}$ including resonances on the slit plane and polygonal continuations]\label{prop:hypergeom}
For every $p \ge 1$ and every tuple of rational parameters $a_1, \dots, a_p \in \QQ$ and $b_1, \dots, b_{p-1} \in \QQ \setminus \ZZ_{\le 0}$ (with arbitrary resonances permitted), the real and imaginary parts of the principal branch of ${}_p F_{p-1}(a_1, \dots, a_p; b_1, \dots, b_{p-1}; z)$ on the entire slit plane $\CC \setminus [1, \infty)$, as well as every analytic continuation along a prescribed polygonal path in $\CC \setminus \{0, 1\}$ onto any compact rational target box in its regular locus, are effectively parameter-free definable in $\RR_{\mathrm{KZ}, \exp}$.
\end{proposition}

\begin{proof}
Append $b_p := 1$ to the denominator parameters so that the Maclaurin coefficient of $z^n$ is $c_n = \prod_{j=1}^p (a_j)_n / (b_j)_n$, where $(x)_n = x(x+1)\cdots(x+n-1)$ is the rising factorial. If any $a_j \in \ZZ_{\le 0}$, the series terminates as a polynomial over $\QQ$ and is trivially definable. Otherwise, choose an integer $m \ge 0$ such that $A_j := a_j + m > 0$ for every $1 \le j \le p$, and then choose integers $L_j \ge 0$ such that $B_j := b_j + m + L_j > A_j$ for every $1 \le j \le p$. Writing $\vartheta_z := z\,\frac{d}{dz}$, we have for all $z \in \CC \setminus [1, \infty)$,
\begin{equation}\label{eq:hypergeom-shift}
\begin{aligned}
{}_p F_{p-1}(\mathbf{a}; \mathbf{b}; z) &\;=\; \sum_{n=0}^{m-1} c_n z^n \\
&\quad +\; \frac{c_m z^m}{\prod_{j=1}^p \Bfun(A_j, B_j - A_j)} \prod_{j=1}^p \frac{(b_j + m + \vartheta_z)_{L_j}}{(b_j + m)_{L_j}} \Biggl[\int_{(0, 1)^p} \frac{\prod_{j=1}^p t_j^{A_j - 1}(1 - t_j)^{B_j - A_j - 1}\,dt_j}{1 - z\prod_{j=1}^p t_j}\Biggr].
\end{aligned}
\end{equation}
Indeed, for $|z| < 1$, expanding $(1 - z \prod_j t_j)^{-1} = \sum_{l \ge 0} z^l \prod_j t_j^l$ and evaluating the Beta moments term by term yields the power series $\sum_{l \ge 0} z^l \prod_j (A_j)_l / (B_j)_l$. Applying the operator $(b_j + m + \vartheta_z)_{L_j} / (b_j + m)_{L_j}$ multiplies $z^l$ by $(b_j + m + l)_{L_j} / (b_j + m)_{L_j} = (B_j)_l / (b_j + m)_l$, restoring the shifted denominators coefficient by coefficient, while $c_m \prod_j (a_j + m)_l / (b_j + m)_l = c_{m+l}$. Because $A_j > 0$ and $B_j - A_j > 0$, the integral in \eqref{eq:hypergeom-shift} and every $\vartheta_z$-derivative obtained by differentiating the rational kernel $(1 - z \prod_j t_j)^{-1}$ under the integral sign converge absolutely and locally uniformly on $\CC \setminus [1, \infty)$, so \eqref{eq:hypergeom-shift} continues to the entire slit plane $\CC \setminus [1, \infty)$. Separating real and imaginary parts expresses all terms, including the Beta normalizers $\Bfun(A_j, B_j - A_j)$, using only parametric semialgebraic integrals and field operations, which are $0$-definable in $\RR_{\mathrm{KZ}, \exp}$ by Theorem~\ref{thm:kz}.

For a branch given by analytic continuation along a prescribed polygonal path $\gamma$ with vertices in $k$ in $\CC \setminus \{0, 1\}$ starting at a small positive rational point $z_0 \in (0, 1)$ to a compact rational target box $K \subset \CC \setminus \{0, 1\}$ (named by a separate function symbol for each branch), change variables by $s_j := t_1 \cdots t_j$ ($1 \le j \le p$, $s_0 := 1$). This gives the $p$-simplex $\Delta_p := \{1 > s_1 > \dots > s_p > 0\}$ with integrand a normalized product of rational powers of $s_j$ and $s_{j-1} - s_j$ multiplied by $(1 - z s_p)^{-1}$ (and its $\vartheta_z$-derivatives, which are linear combinations of powers $(1 - z s_p)^{-\nu}$). Transport the interval $[0, 1]$ by an effective piecewise-in-time $C^2$ semialgebraic ambient isotopy of $\CC$ fixing $0$ and $1$ and moving the initial pole $1/z_0$ along the reciprocal of $\gamma$: subdivide the pole path into short pieces in disks disjoint from $\{0, 1\}$, and on each disk add the displacement multiplied by a $C^2$ semialgebraic radial cutoff equal to $1$ near the current pole and $0$ near the disk boundary, choosing step length times derivative bound strictly less than $1/2$ (Figure~\ref{fig:suspension-isotopy}(b)). Transport each $s_j$ by the same injective planar isotopy fixing $0$ and $1$: distinct points remain distinct, the boundary faces $s_j = s_{j-1}$, $s_p = 0$, and $s_1 = 1$ are preserved, and only the coordinate $s_p$ interacts with the moving pole $1/z$. The continued branches of the rational powers are given semialgebraically by lifting along finite root covers, since in each cutoff step the ratio of new and old differences stays inside the disk $|w - 1| < 1/2$.

These deformations compute the analytic continuation. Near any fixed time, the old and nearby contours give the same germ for fixed nearby $z$ by integrating the closed holomorphic top form over the swept $(p+1)$-simplex. To justify this with improper faces, truncate $\Delta_p$ by requiring every adjacent gap (including $1 - s_1$ and $s_p$) to be at least $\delta > 0$. On each swept face where one gap equals $\delta$, subtract neighboring differential rows in the pullback Jacobian determinant; the difference is $O(\delta)$ since the gap is fixed there and the derivatives are Lipschitz (and similarly at either fixed endpoint $0, 1$). Because the isotopy maps are uniformly bi-Lipschitz and the pole stays separated, each side integral $S_j(\delta)$ satisfies $|S_j(\delta)| \le C\,\delta\,I_j(\delta)$, where $I_j(\delta)$ is the corresponding positive scalar Beta-simplex density integral on that gap-$\delta$ face (omitting the rational kernel). By Fubini's theorem and absolute convergence of the Beta integral on $\Delta_p$, the quotient $\delta^{-1} \sum_j |S_j(\delta)| \le C \sum_j I_j(\delta)$ is integrable on $(0, \delta_0)$; since $\int_0^{\delta_0} \delta^{-1}\,d\delta = +\infty$, it follows that $\liminf_{\delta \downarrow 0} \sum_j |S_j(\delta)| = 0$, yielding a single sequence $\delta_\ell \downarrow 0$ along which all side integrals simultaneously tend to zero. To extend uniformly to the variable parameter $z \in K$, first subdivide the compact rational target box $K = \bigcup_a K_a$ into finitely many sufficiently small rational subboxes $K_a$ (with rational centers $z_a \in K_a$) such that the image $\{1/z : z \in K_a\}$ lies strictly inside a disk $D_a \subset \CC \setminus \{0, 1\}$ around $1/z_a$ whose distance from the deformed contour at $z_a$ exceeds its radius. Connect the center of $K$ to each $z_a$ by a finite polygonal path inside $K$ using the same cutoff steps; then on each subbox $K_a$ the fixed deformed contour constructed for $z_a$ remains uniformly separated from $\{1/z : z \in K_a\}$ (equivalently, one small cutoff step inside $D_a$ moves $1/z_a$ to $1/z$), yielding a finite piecewise family of parametric semialgebraic integrals defining the continued branch on $K$ in $\RR_{\mathrm{KZ}, \exp}$.
\end{proof}

\begin{proposition}[Polylogarithms, convergent Feynman templates, and valid path-geometric charts]\label{prop:polylog}
All classical polylogarithms $\Li_s(z)$ ($s \ge 1$) on $\CC \setminus [1, \infty)$ and along polygonal continuations with vertices in $k$ in $\CC \setminus \{0, 1\}$ onto compact rational boxes, all multiple polylogarithms $\Li_{s_1, \dots, s_r}(z_1, \dots, z_r) := \sum_{0 < n_1 < \dots < n_r} \prod_{j=1}^r z_j^{n_j} / n_j^{s_j}$ ($s_j \ge 1$) on the unit polydisk $|z_j| < 1$ and along regular polygonal continuations with vertices in $k$ avoiding colliding or degenerate punctures onto compact rational boxes, and all convergent parametric semialgebraic Feynman integral templates (with specified rational exponents and branches) are effectively parameter-free definable in $\RR_{\mathrm{KZ}, \exp}$. Moreover, for any finite collection $\SSfam$ of valid restricted period charts (Definition~\ref{def:charts}) supplied with valid \cite[\S\S6.3, 7.3]{ZP} records, the joint first-order theory of $(\RR_{\mathrm{KZ}, \exp}, \SSfam)$ is decidable.
\end{proposition}

\begin{proof}
Every classical polylogarithm ($s \ge 1$) satisfies $\Li_s(z) = z\,{}_{s+1} F_s(1, \dots, 1; 2, \dots, 2; z)$ on $\CC \setminus [1, \infty)$, so both its principal branch and every polygonal continuation in $\CC \setminus \{0, 1\}$ follow immediately from Proposition~\ref{prop:hypergeom}. For a multiple polylogarithm $\Li_{s_1, \dots, s_r}(z_1, \dots, z_r)$ ($s_j \ge 1$) of weight $M = s_1 + \dots + s_r$ on the open unit polydisk $|z_j| < 1$, put $w_j := z_j z_{j+1} \cdots z_r$ ($1 \le j \le r$). In increasing simplex order $0 < t_1 < \dots < t_M < 1$, concatenate for $j = 1, \dots, r$ the factor $\frac{w_j\,dt}{1 - w_j t}$ followed by $s_j - 1$ copies of $\frac{dt}{t}$; expanding each geometric series $(1 - w_j t)^{-1}$ yields positive index increments $n_j - n_{j-1}$ and reproduces $\sum_{0 < n_1 < \dots < n_r} \prod_{j=1}^r z_j^{n_j} / n_j^{s_j}$ identically (handling $w_j = 0$ and collisions $w_j = w_{j'}$ inside the polydisk automatically), directly a parametric semialgebraic integral definable in $\RR_{\mathrm{KZ}, \exp}$ by Theorem~\ref{thm:kz}. For regular analytic continuation along a prescribed polygonal path with vertices in $k$ starting at a point in the open unit polydisk $|z_j| < 1$ with pairwise distinct nonzero partial products $w_j$ (so the initial punctures $1/w_j$ lie outside $[0, 1]$ and are pairwise distinct) onto a compact rational target box where the moving punctures $1/w_j$ remain pairwise distinct and disjoint from $\{0, 1\}$ throughout both the path and the target box, apply the same piecewise-in-time $C^2$ semialgebraic ambient isotopy as in Proposition~\ref{prop:hypergeom} using disjoint small cutoff disks around each puncture at each time step (fixing $0$ and $1$, with the same $\delta^{-1}$-integrability check verifying that all side integrals vanish along a common sequence $\delta_\ell \downarrow 0$); to handle variable $(z_1, \dots, z_r) \in K$ without colliding punctures or hitting $\{0, 1\}$, first subdivide $K = \bigcup_a K_a$ into sufficiently small rational subboxes around rational centers $\mathbf{z}_a$, continue along a polygonal path in $K$ to each $\mathbf{z}_a$, and keep the resulting deformed contour fixed on $K_a$ (where all images $\{1/w_j(\mathbf{z}) : \mathbf{z} \in K_a\}$ lie in pairwise disjoint small disks bounded strictly away from $\{0, 1\}$ and from the deformed contour). Convergent parametric Feynman integrals $\int_{\Delta_n} \mathcal{U}(\alpha)^a \mathcal{F}(p, m; \alpha)^{-b}\,d\alpha$---written in the $(n-1)$ affine coordinates $(\alpha_1, \dots, \alpha_{n-1}) \in \RR^{n-1}$ with $\alpha_i > 0$, $\sum_{i=1}^{n-1} \alpha_i < 1$, and $\alpha_n := 1 - \sum_{i=1}^{n-1} \alpha_i$ so integration is against full-dimensional Lebesgue measure as in Definition~\ref{def:template}---with $k_0$-polynomial Symanzik forms, specified rational exponents $a, b$, and single-valued $k_0$-semialgebraic branches (splitting real and imaginary parts and excising any measure-zero undefined set as needed under Definition~\ref{def:template}) are directly parametric semialgebraic integral templates definable globally on their convergence regions in $\RR_{\mathrm{KZ}, \exp}$ by Theorem~\ref{thm:kz}. Finally, for any first-order sentence combining parametric integral templates and a finite collection $\SSfam$ of valid restricted period charts given as input, translating all templates appearing in the sentence via Theorem~\ref{thm:translation} yields finitely many charts in $\SSfam_{\mathrm{per}}$; applying Theorem~\ref{thm:exp} once to the finite union of those charts, $\SSfam$, and the elementary Kummer charts decides the sentence.
\end{proof}

Combining Section~\ref{sec:elementary} and Propositions~\ref{prop:elliptic-int}--\ref{prop:polylog} completes the proof of Theorem~\ref{thm:special}.

\section{Discussion}\label{sec:discussion}

Theorems~\ref{thm:restricted}--\ref{thm:special} resolve the first-order decidability and effective model completeness of the real exponential field expanded simultaneously by all absolutely convergent parametric Kontsevich--Zagier semialgebraic integrals, finite semialgebraic volumes in all dimensions, valid restricted period charts, uniform elliptic and classical modular functions up to the cusp, all rational nonconfluent hypergeometric functions (including resonances), polylogarithms, and convergent parametric Feynman integrals. Three natural directions remain open (see the grey frontier of Figure~\ref{fig:overview}):

\begin{openquestion}[Effective complexity bounds for $\mathrm{Th}(\RR_{\mathrm{KZ}, \exp})$]\label{oq:complexity}
Our decision procedures establish Turing decidability via proof search (\cite[Lemma~7.1]{ZP} and Section~\ref{sec:exp-transfer}) and finite witness enumeration (Section~\ref{sec:witness}). Can the decision problem for $\mathrm{Th}(\RR_{\mathrm{KZ}, \exp})$---or even for its quantifier-free constant-period fragment---be given an explicit primitive-recursive or elementary upper complexity bound?
\end{openquestion}

\begin{openquestion}[Irregular singular and confluent transcendental expansions]\label{oq:confluent}
Does first-order decidability extend past regular singular period maps and global exponentiation to irregular singular ODEs, exponential periods, and differentially transcendental special functions---in particular, confluent hypergeometric functions ${}_1 F_1$, Bessel functions ${}_0 F_1$, Euler's Gamma function $\Gamma(x)$ on $(0, \infty)$, and the Riemann zeta function $\zeta(s)$ on $(1, \infty)$?
\end{openquestion}

\begin{openquestion}[Model completeness of proper reducts and scaling-invariant Picard--Fuchs ratios]\label{oq:reducts}
Theorem~\ref{thm:mc} establishes effective model completeness in the full integral, exponential-integral, and finite-volume languages $\LL_{\mathrm{KZ}}$, $\LL_{\mathrm{KZ}, \exp}$, and $\LL_{\mathrm{Vol}}$. Which natural proper reducts (such as $\RR_{\exp}$ expanded solely by elliptic integrals or solely by classical modular functions on $D_{B,\epsilon}$) are already model complete in their own native languages, and can decidability be extended to scaling-invariant projective or logarithmic-derivative ratios (or boundary-normalized solutions) of unmarked Picard--Fuchs equations?
\end{openquestion}

\appendix

\section{Effective Construction of Finite Records and Unipotent Charts\texorpdfstring{\\ (Proof of Proposition~\ref{prop:pg-record})}{ (Proof of Proposition 6.3)}}\label{app:pg-record}

In this appendix we give the complete constructive proof of Proposition~\ref{prop:pg-record}, producing for each smooth affine suspension family $g_\lambda \colon R_\lambda \to S_\lambda$ of Proposition~\ref{prop:suspension} its finite PG record \cite[\S\S6.3, 7.3]{ZP}, level-$4$ unipotent cover, Deligne canonical extension, and quantifier-elimination certified unipotent charts.

\begin{proof}[Proof of Proposition~\ref{prop:pg-record}]
Work over the function field $K = k_0(S_\lambda)$ (passing over $k$ to individual geometric components and spreading to a nonempty affine open of $S_\lambda$, recursing on the closed complement). Projectively close $R_{\lambda, K}$ and apply algorithmic embedded resolution \cite{BM97,Vil89} to obtain a smooth projective compactification $\overline{R}_{\lambda, K}$ with SNC boundary $\partial R_{\lambda, K} = \bigcup D_i$, spreading to $\overline{R}_\lambda \to S_\lambda$. We use the unit anchor; \cite[Proposition~10.1]{ZP} supplies the three realizations for untwisted $H^r(R_\lambda / S_\lambda)$ with Hodge indices in $[0, r]$ alongside a separate Tate line.

\emph{Algebraic frames and connection.} Over $K$, form the logarithmic de~Rham complex $\Omega^\bullet_{\overline{R}_{\lambda, K} / K}(\log \partial R_{\lambda, K})$ relative to $K$, filtered by form degree. Pushing into projective space and resolving by finite sums of twists (truncating past the ambient cohomological dimension) computes the coherent cohomology of each term and yields generators with explicit \v{C}ech representatives on the standard affine cover by finite coboundary witness searches. Totalizing one form degree at a time via exact sequences of truncated complexes computes the hypercohomology basis $e_1^{\mathrm{old}}, \dots, e_{r_\lambda}^{\mathrm{old}}$ and its Hodge filtration; repeating with absolute log forms modulo forms of base degree at least $2$ computes the Gauss--Manin connection in this frame \cite[Proposition~10.1]{ZP}. Because the inclusion of the logarithmic complex $\Omega^\bullet_{\overline{R}_{\lambda, K}}(\log \partial R_{\lambda, K})$ into the meromorphic complex with arbitrary finite poles along $\partial R_{\lambda, K}$ is a quasi-isomorphism \cite[\S10.1]{ZP} and affine de~Rham cohomology is computed by global regular forms, enumerating regular top $r$-forms on $R_{\lambda, K}$ and finite meromorphic \v{C}ech witnesses expresses a full-rank basis of regular $r$-forms and computes exact coordinate functions $q_1, \dots, q_{r_\lambda} \in K$ together with an explicit regular primitive witness for $\Omega_\lambda - \sum_{a=1}^{r_\lambda} q_a e_a^{\mathrm{old}}$. Clearing denominators spreads all identities to a nonempty affine open of $S_\lambda$.

\emph{Betti lattice, weight filtration, and graded polarizations.} At an algebraic sample point $\mathbf{a}_0 \in S_\lambda(k)$, enumerate finite semialgebraic triangulations of $(\overline{R}_{\lambda, \mathbf{a}_0}(\CC), \partial R_{\lambda, \mathbf{a}_0}(\CC))$ compatible with all boundary intersections $D_I = \bigcap_{i \in I} D_i$ ($D_\emptyset = \overline{R}_\lambda$) together with semialgebraic cell trivializations over $S_\lambda(\CC)$, certifying homeomorphism and incidence conditions via real quantifier elimination (termination is guaranteed by Hardt triviality and triangulation \cite[\S9.2]{BCR98}). Passing to the barycentric subdivision yields a finite deformation retract of the open complement $R_{\lambda, \mathbf{a}_0}(\CC)$ onto the full subcomplex of barycenters outside $\partial R_{\lambda, \mathbf{a}_0}(\CC)$, from which integral simplicial linear algebra computes a basis of $H^r(R_{\lambda, \mathbf{a}_0}(\CC), \ZZ)_{\mathrm{tf}}$ and dual compact $r$-cycles $(\gamma_1, \dots, \gamma_{r_\lambda})$. Path transport along semialgebraic segments is computed by triangulating the pullback pair over $[0, 1]$ and comparing restrictions to endpoint fibers, yielding all overlap transitions and monodromy matrices on generating loops.

The weight filtration is computed by compactly supported duality: the double complex of rational simplicial cochains on $D_I$ placed in column $|I|$ with alternating restriction maps computes $H^*_c(R_{\lambda, \mathbf{a}_0}(\CC), \QQ)$, and its column filtration yields Deligne's weight spectral sequence with $E_1^{p, q} = \bigoplus_{|I|=p} H^q(D_I, \QQ)$ pure of weight $q$, degenerating at $E_2$; dualizing via the triangulated Poincar\'e pairing (with Tate twist) yields the weight filtration on $H^r(R_{\lambda, \mathbf{a}_0}(\CC), \QQ)$. On each smooth projective stratum $D_I$, the relative hyperplane class (computed by a transverse linear section) and its primitive Lefschetz decomposition compute the rational Hodge--Riemann polarizations on $E_1$. Inside each kernel of $d_1$, taking the orthogonal complement of the incoming image (a pure Hodge substructure, on which the form is nondegenerate) induces the required graded polarizations after Poincar\'e duality and twist. Because all ingredients are relative, the weight data at $\mathbf{a}_0$ extend flatly across the recorded markings.

\emph{Level-$4$ cover, canonical extension, arithmetic bounds, and chart enumeration.} Compute a finite generating set of loops for $\pi_1(S_\lambda(\CC), \mathbf{a}_0)$ from a barycentric retract of a compatible finite semialgebraic triangulation of a projective closure of $S_\lambda(\CC)$ (using a spanning tree of its $1$-skeleton), and compute their left-multiplication permutation action on the finite mod-$4$ monodromy image in $\GL\bigl(H^r(R_{\lambda, \mathbf{a}_0}(\CC), \ZZ)_{\mathrm{tf}} \otimes_{\ZZ} \ZZ/4\ZZ\bigr)$. A connected finite \'etale cover $\pi_{\mathrm{cov}} \colon \widetilde{S}_\lambda \to S_\lambda$ over $k$ inducing these permutations exists by Riemann existence \cite[\S6.1]{ZP}; we compute it by enumerating finite locally free algebras with nondegenerate trace pairing and gluing data equipped with an algebraic lift of $\mathbf{a}_0$, comparing the induced monodromy permutations on the generating loops via semialgebraic path lifting up to simultaneous relabeling of the fiber points. Compute a smooth projective compactification $\overline{\widetilde{S}}_\lambda$ with SNC boundary $\partial \widetilde{S}_\lambda$ by algorithmic embedded resolution over $k$. To compute the Deligne canonical extension on $\overline{\widetilde{S}}_\lambda$, enumerate algebraic vector bundles with logarithmic connection on an affine SNC cover, interior identifications $T_\kappa \in \GL_{r_\lambda}(\OO(U_\kappa \setminus \partial \widetilde{S}_\lambda))$ with the pullback connection, and nilpotent residues $(A_j|_{z_j=0})^{r_\lambda} = 0$ on every boundary component, saturating the Hodge filtration subbundles inside the extended bundle; existence and uniqueness follow from unipotence and \cite[Lemma~10.2]{ZP}. The commuting rational nilpotent logarithms $N_j$ are computed directly from the unipotent monodromy matrices $T_{\mathrm{mon}, j} \in \GL_{r_\lambda}(\ZZ)$ along small semialgebraic loops around $z_j = 0$ via $N_j = \sum_{p=1}^{r_\lambda - 1} \frac{(-1)^{p-1}}{p} (T_{\mathrm{mon}, j} - I_{r_\lambda})^p$.

All algebraic data are defined over a computable number field $K_0$; the integral dyadic lattice modulo torsion is stable by \cite[Proposition~10.1]{ZP}, and on geometric level $4$ the remaining mod-$4$ Galois action factors through $\Gal(\overline{\QQ}/K_0)$, so for joint rank $N$ the degree bound $[K_0 : \QQ]\, 4^{N^2}$ suffices for arithmetic mod-$4$ stability, completing \cite[\S\S6.3, 7.3]{ZP}. Finally, enumerate finite collections of \'etale coordinate charts $\varphi_\kappa \colon U_\kappa \to \AAsp^d$ over $k$, rational radii $\sqrt{2}\,r_j < \rho_j < R_j < R'_j$, recorded angular margins, semialgebraic marking paths, and explicit candidate $k_0$-semialgebraic graphs $\Gamma_\kappa^{\mathrm{inv}}$ for the chosen inverse sheets $\varphi_\kappa^{-1}$ over $\overline{\Delta}(\mathbf{0}, \mathbf{R}')$, verifying via real quantifier elimination (identifying $\CC^d \cong \RR^{2d}$) that: \textup{(i)} each candidate graph $\Gamma_\kappa^{\mathrm{inv}}$ defines a total, single-valued, continuous section of $\varphi_\kappa$ over $\overline{\Delta}(\mathbf{0}, \mathbf{R}')$ with nonvanishing Jacobian determinant (whence analyticity follows from the \'etale implicit function theorem), \textup{(ii)} the images $\varphi_\kappa^{-1}(\interior(B_\kappa))$ of the compact boxes $B_\kappa = \prod_{j=1}^d [-r_j, r_j]^2$ cover all of $\overline{\widetilde{S}}_\lambda(\CC)$, and \textup{(iii)} the recorded angular sectors and margins cover each punctured box $B_\kappa \cap \{z_1 \cdots z_s \neq 0\}$. Local existence of semialgebraic inverse branches and compactness guarantee termination.
\end{proof}

\section*{Acknowledgments}

This work was done overwhelmingly by AI models, steered by the author, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result and claim in this paper and assumes full responsibility for its correctness.

\FloatBarrier
{\raggedright

}

\end{document}